\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable,tabularx}
\usepackage{fancyhdr,needspace}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Cubic covers and congruences for Ap\'ery-like sequences},pdfauthor={Matija Kazalicki},pdfsubject={Cubic covers, weight-three modular forms, and Galois representations}}
\allowdisplaybreaks[2]
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}\newcommand{\C}{\mathbb C}
\newcommand{\eps}{\varepsilon}
\newcommand{\semisimple}{\mathrm{ss}}\newcommand{\et}{\mathrm{\acute et}}
\DeclareMathOperator{\Tr}{Tr}\DeclareMathOperator{\Gal}{Gal}\DeclareMathOperator{\NS}{NS}
\DeclareMathOperator{\Ind}{Ind}\DeclareMathOperator{\Fr}{Fr}
\DeclareMathOperator{\rank}{rank}\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\GL}{GL}\DeclareMathOperator{\SL}{SL}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\title{Cubic covers and congruences\\for Ap\'ery-like sequences}
\author{Matija Kazalicki}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Let $b(n)=\sum_{k=0}^n\binom nk^2\binom{n+k}{k}$ be the Ap\'ery
numbers associated with $\zeta(2)$. Stienstra and Beukers proved
that, for primes $p>3$, $b((p-1)/2)$ is congruent modulo $p$ to
the $p$th Fourier coefficient of $\eta(4\tau)^6$. For primes
$p\equiv1\pmod3$ we prove the cubic analogue
\[
 b\!\left(\frac{p-1}{3}\right)\equiv a_p(h_{27})\pmod p,
 \qquad h_{27}(\tau)=\eta(3\tau)^5\eta(9\tau)-3i\eta(3\tau)\eta(9\tau)^5.
\]
Here $a_p(h_{27})$ denotes the $p$th Fourier coefficient of the
newform $h_{27}$ of weight three, level $27$ and character $\chi_{-3}$.

We obtain analogous congruences for the other five sporadic sequences
in Zagier's list. For each of the six sequences $u(n)$, the generating
function $\sum_{n\geq0}u(n)t^n$ satisfies the Picard--Fuchs equation
of an elliptic surface. The cubic base change $t=s^3$ allows us to
express $u((p-1)/3)$ modulo~$p$ as the $p$th Fourier coefficient of
a weight-three cusp form. In four of the six cases, including
Ap\'ery's, these are noncongruence modular forms. We relate their
Fourier coefficients to those of classical newforms by means of
Atkin--Swinnerton-Dyer~congruences.
\end{abstract}

\section{Introduction}\label{sec:intro-focused}\label{sec:introduction}
Ap\'ery's proof of the irrationality of $\zeta(2)$ \cite{Apery} uses the integers
\[
 b(n)=\sum_{k=0}^{n}\binom nk^{\!2}\binom{n+k}{k},
 \qquad b(0)=1,\quad b(1)=3,
\]
which satisfy the recurrence
\[
 (n+1)^2b(n+1)-(11n^2+11n+3)b(n)-n^2b(n-1)=0.
\]
The integrality of $b(n)$ is clear from the sum but far less so
from the recurrence, which requires division by $(n+1)^2$ at each step.
Zagier \cite{Zagier} searched for similar recurrences with integral
solutions. Besides the infinite hypergeometric and Legendre-type
families, he found six sporadic examples, including Ap\'ery's.
All six generating functions are periods of elliptic surfaces.

Using the formal Brauer groups of elliptic K3 surfaces,
Stienstra and Beukers \cite{SB} proved
\begin{equation}\label{eq:focused-half}
 b\!\left(\frac{p-1}{2}\right)\equiv a_p(f_{16})\pmod p
 \qquad(p>3),
 \qquad f_{16}(\tau)=\eta(4\tau)^6.
\end{equation}
Here $a_p(f)$ denotes the coefficient of $q^p$ in $f$, where
$q=e^{2\pi i\tau}$. The form $f_{16}$ is a normalized newform in
$S_3(\Gamma_0(16),\chi_{-4})$, and $\chi_d$ denotes the quadratic
character of fundamental discriminant $d$. Stienstra and Beukers,
Osburn and Straub, and Kazalicki \cite{SB,OS,Kazalicki} obtained
analogous congruences for the other five sporadic sequences.

We prove congruences for all six sequences at the index $(p-1)/3$.
For the Ap\'ery numbers the role of $f_{16}$ is now played by
the newform
\begin{equation}\label{eq:focused-newform}
 h_{27}(\tau)=\eta(3\tau)^5\eta(9\tau)
       -3i\eta(3\tau)\eta(9\tau)^5
 \in S_3(\Gamma_0(27),\chi_{-3}).
\end{equation}
\begin{theorem}[Ap\'ery numbers at the cubic index]\label{thm:focused-apery}
For every prime $p>3$ with $p\equiv1\pmod3$,
\begin{equation}\label{eq:focused-cubic}
 b\!\left(\frac{p-1}{3}\right)\equiv a_p(h_{27})\pmod p.
\end{equation}
\end{theorem}
Only the first eta product in \eqref{eq:focused-newform} contributes
to $a_p(h_{27})$ at these primes, so this coefficient is an integer.

To see how the two indices arise, write $F(t)=\sum_{n\ge0}b(n)t^n$
and consider the differential
\[
 F(s^d)\,ds=\sum_{n\ge0}b(n)s^{dn+1}\frac{ds}{s}.
\]
For $d=2$ or $3$ and $p\equiv1\pmod d$, the coefficient of
$s^p\,ds/s$ is $b((p-1)/d)$. Working with a differential
allows us to change parameters. If $s=Q+O(Q^2)$ is $p$-integral,
the coefficient of $Q^p\,dQ/Q$ is still $b((p-1)/d)$ modulo $p$
(Lemma~\ref{lem:coordinate}).

For $d=3$ we obtain a Fourier parameter from the rational elliptic surface
\begin{equation}\label{eq:focused-surface}
 \mathcal E_t:\quad y^2+(1+t)xy+ty=x^3+tx^2,
 \qquad \omega_t=\frac{dx}{2y+(1+t)x+t}.
\end{equation}
The Picard--Fuchs equation for the periods of $\omega_t$,
\begin{equation}\label{eq:focused-pf}
 \frac{d}{dt}\left(t(1-11t-t^2)\frac{dF}{dt}\right)-(3+t)F=0,
\end{equation}
is equivalent to the recurrence for $b(n)$. The period $F$ normalized
by $F(0)=1$ admits the modular parametrization \cite{Zagier,LLY}
\begin{equation}\label{eq:focused-parameter}
 t(\tau)=q\prod_{n\geq1}(1-q^n)^{5(\frac n5)},
 \qquad
 \Phi(\tau)=F(t(\tau)),\qquad
 t\Phi^2=\frac{\eta(5\tau)^5}{\eta(\tau)},
\end{equation}
where $t$ is a modular function for $\Gamma_1(5)$ and
$\Phi\in M_1(\Gamma_1(5))$.

Put $Q=e^{2\pi i\tau/3}$ and choose $s=t^{1/3}=Q+O(Q^4)$.
On the smooth projective model of the cubic base change $t=s^3$,
the holomorphic two-forms have basis $ds\wedge\omega_{s^3}$ and
$s\,ds\wedge\omega_{s^3}$. Taking periods along the fibres gives
the two differentials
\begin{equation}\label{eq:focused-differentials}
 s^{j-1}F(s^3)\,ds=H_j\frac{dQ}{Q},
 \qquad H_j=\sum_{n\geq1}\beta_j(n)Q^n,\qquad j=1,2.
\end{equation}
The stabilizer $\Gamma$ of $s$ in $\Gamma_1(5)$ is a noncongruence
subgroup of index three \cite{LLY}. The functions
$H_j=s^j\Phi^3(1-11t-t^2)$ form a basis of $S_3(\Gamma)$.
Since $s$ is integral away from $3$ by \eqref{eq:focused-parameter},
Beukers's change-of-parameter argument applied to $H_1$ gives
\begin{equation}\label{eq:focused-extraction}
 b\!\left(\frac{p-1}{3}\right)\equiv\beta_1(p)\pmod p
 \qquad(p\equiv1\pmod3).
\end{equation}

How does a newform of level $27$ enter a calculation on a cubic
cover of $X_1(5)$? The answer comes from a theorem of Li, Long
and Yang \cite[Theorem~1.2]{LLY}. In \S\ref{sec:D} we identify
$H_1\pm iH_2$ with their two noncongruence forms. These satisfy
Atkin--Swinnerton-Dyer congruences with $h_{27}$ and $\overline h_{27}$,
respectively. For $p\equiv1\pmod3$ the two newforms have the same
Hecke polynomial $X^2-a_p(h_{27})X+p^2$. Adding the congruences
and dividing by two gives
\begin{equation}\label{eq:focused-asd}
 \beta_1(mp^r)-a_p(h_{27})\beta_1(mp^{r-1})
       +p^2\beta_1(mp^{r-2})\equiv0\pmod{p^{2r}}
\end{equation}
for $m,r\geq1$ with $p\nmid m$. A coefficient with nonintegral index
is understood to be zero. Taking $m=r=1$ and using $\beta_1(1)=1$ gives
$\beta_1(p)\equiv a_p(h_{27})\pmod{p^2}$. Together with
\eqref{eq:focused-extraction}, this proves Theorem~\ref{thm:focused-apery}.

The distinction between the two moduli is already visible at $p=7$.
The Fourier coefficients $\beta_1(7)=-4/9$ and $a_7(h_{27})=5$ agree
modulo $7^2$, but $b(2)$ agrees with them only modulo $7$. In general,
Beukers's theorem (Proposition~\ref{prop:beukers}) transfers
\eqref{eq:focused-asd} to the coefficients of $F(s^3)\,ds$ modulo $p^r$.
In particular, for $B_r=b((p^r-1)/3)$ we obtain
\[
 B_r-a_p(h_{27})B_{r-1}+p^2B_{r-2}\equiv0\pmod{p^r}
 \qquad(r\ge2).
\]

\medskip
We label Zagier's six sporadic sequences A through F, with D denoting
the Ap\'ery numbers. Theorems~\ref{thm:main} and~\ref{thm:primepowers}
give the cubic-index congruences and their prime-power extensions
for all six. The change of parameter in \eqref{eq:focused-extraction}
works in each case. In A and B a linear combination of the two forms on
the cover is a Hecke eigenform. The two Fourier expansions have
disjoint supports modulo $3$, so each satisfies the exact Hecke
recurrence at primes $p\equiv1\pmod3$. The other four
cases give noncongruence forms.\footnote{%
In C, D, E and F the parameter $t=q+cq^2+\cdots$ has
$c=-4,-5,-4,5$, respectively, using $t=-t_F$ in F.
By \eqref{eq:universal-H}, $H_j^3$ has integral coefficients
but the coefficient of $Q^{j+3}$ in $H_j$ belongs to $jc/3+\Z$.
If $a>0$ were minimal with $3^aH_j\in\Z_3[[Q]]$, reduction modulo
$3$ would give a nonzero series whose cube is zero. Thus the
denominators are unbounded, which is impossible for a congruence
cusp form with rational coefficients.}

The noncongruence forms in C, E and F appeared in the computations
of Fang, Hoffman, Linowitz, Rupinski and Verrill \cite{FHLRV}.
They proposed classical partners of levels $243$, $432$ and $486$,
respectively. Their tables also suggest that even at a prime
$p\equiv1\pmod3$ the two forms on a cover can give different
multiples of the same Hecke eigenvalue.

In C, for instance, let $\kappa\in\Z_p$ be the unique cube root
of unity congruent to $3^{(p-1)/3}$ modulo $p$. We show that the
multipliers for the first and second differentials are $\kappa$
and $\kappa^2$, respectively. The order matters. In the expansion
with respect to $ds/s$, the coefficient of $s^p$ in the first
differential is $u_C((p-1)/3)$ and that of $s^{2p}$ in the second
is $u_C(2(p-1)/3)$. Interchanging the multipliers leaves
the product of the two Frobenius polynomials unchanged, yet it can
change both congruences. We determine the polynomial for each
differential in the coordinate of the original sequence.

The cubic cover in C admits a degree-three isogeny correspondence.
The involution of the base over which it lies lifts over $\Q$ in the
coordinate $r=\sqrt[3]{3}\,s$. Passing back to $s$ introduces the
cubic character responsible for the two multipliers. A
Faltings--Serre--Livn\'e comparison identifies the newform of
level $243$. The same change of scale occurs in F, where a
degree-six isogeny gives quaternion multiplication. We apply the
modularity theorem of Atkin, Li, Liu and Long \cite{ALLL} and
determine the level and the newform from the local conductors and
the trace at $7$.

In E, Hoffman, Long and Verrill \cite{HLV} compared a constituent
over $\Q(i)$ with a twist of the level-$432$ newform. For the model
and newform in their Theorem~3 (arXiv version~3), the trace at $13$
requires a different quartic character. We prove the corrected
comparison in Appendix~\ref{sup:E} and descend it to the two
eigenspaces of the cubic deck transformation over $\Q(\sqrt{-3})$
in \S\ref{sec:Emodel}.

There are two ways to pass from these Galois representations to
congruences. For the assertions modulo $p$ in C, E and F, a sum over
the fibres with a cubic character selects a single coefficient
of the Hasse polynomial. This gives a direct proof in
Appendix~\ref{app:direct}. For the prime-power results we use the
integral comparison theorem of Kazalicki and
Slijep\v{c}evi\'{c} \cite{KSl}. It gives the Fourier congruences
modulo $p^{2r}$, of which only the reduction modulo $p^r$ is needed
for the sequences. Already at $r=1$ the extra power of $p$ has a
useful consequence. In C, removing the cubic multiplier determines
$a_p(h_C)$ modulo $p^2$, and the bound $|a_p(h_C)|\le 2p<p^2/2$
then determines the integer itself. We return to this observation
for all six sequences in \S\ref{sec:conclusion}.

The author presented an early version of the conjecture in
Case F in Dubrovnik in 2019. At the Warsaw Number Theory
Seminar in November 2020, he formulated conjectural congruences
for all six sequences and outlined the approach via cubic covers
and Atkin--Swinnerton-Dyer congruences pursued here. In particular,
the description of the Galois representation in Case F in terms
of cubic twists of the representation attached to a level-$486$
newform was already conjectured there.

\section{The six sequences and their congruences}\label{sec:intro}\label{sec:sequences}

All six sequences satisfy a recurrence of the same form. We give
the parameters and binomial sums first, so that the congruences
can be read independently of the modular parametrizations used
in their proofs. For a formal series $G(z)$ we write $[z^n]G$
for the coefficient of $z^n$.

For $X\in\{A,B,C,D,E,F\}$, define $u_X(-1)=0$, $u_X(0)=1$, and
\begin{equation}\label{eq:rec-common}
 (n+1)^2u_X(n+1)-(a_Xn^2+a_Xn+\lambda_X)u_X(n)
       +b_Xn^2u_X(n-1)=0.
\end{equation}
The parameters and initial values are as follows. In our notation
$u_D(n)=b(n)$.
\begin{center}
\begin{tabular}{c r r r l}
\toprule
Case&$a_X$&$b_X$&$\lambda_X$&$u_X(0),u_X(1),u_X(2),u_X(3)$\\
\midrule
A&7&$-8$&2&$1,2,10,56$\\
B&9&27&3&$1,3,9,21$\\
C&10&9&3&$1,3,15,93$\\
D&11&$-1$&3&$1,3,19,147$\\
E&12&32&4&$1,4,20,112$\\
F&17&72&6&$1,6,42,312$\\
\bottomrule
\end{tabular}
\end{center}
The binomial sums \cite[\S4]{Zagier} are
\begin{align}
 u_A(n)&=\sum_{k=0}^n\binom nk^3,\label{eq:seqA}\\
 u_B(n)&=\sum_{k=0}^{\lfloor n/3\rfloor}(-1)^k3^{n-3k}
       \binom n{3k}\binom{3k}{k}\binom{2k}{k},\label{eq:seqB}\\
 u_C(n)&=\sum_{k=0}^n\binom nk^2\binom{2k}{k},\label{eq:seqC}\\
 u_D(n)&=\sum_{k=0}^n\binom nk^2\binom{n+k}{k},\label{eq:seqD}\\
 u_E(n)&=\sum_{k=0}^{\lfloor n/2\rfloor}4^{n-2k}
               \binom n{2k}\binom{2k}{k}^2,\label{eq:seqE}\\
 u_F(n)&=\sum_{k=0}^n(-1)^k8^{n-k}\binom nk\,u_A(k).\label{eq:seqF}
\end{align}

Put $F_X(t)=\sum_{n\geq0}u_X(n)t^n$ and $\theta=t\,d/dt$. Equation \eqref{eq:rec-common} is equivalent to
\begin{equation}\label{eq:ODE-common}
 L_XF_X=0,\qquad
 L_X=\theta^2-t(a_X\theta^2+a_X\theta+\lambda_X)
                   +b_Xt^2(\theta+1)^2.
\end{equation}
The solution in $\Q[[t]]$ with constant term one is unique.

\subsection{The weight-three newforms}

For A, C, D and F the newforms have character $\chi_{-3}$, and
their $p$th coefficients are integers for every $p\equiv1\pmod3$.
In B and E we specify below which integers to extract from the
Fourier coefficients.

Write $q=e^{2\pi i\tau}$ and $\eta_m=\eta(m\tau)$. Fix
$\alpha=\sqrt{-2}$ and put
\[
\zeta_3=\frac{-1+\sqrt{-3}}{2}.
\]
Define
\begin{align}
 g_A&=\frac{\eta_3^2\eta_6^3\eta_9^2}{\eta_{18}}
       +\alpha\frac{\eta_3^3\eta_6^2\eta_{18}^2}{\eta_9},\label{eq:formsA}\\
 h_D&=\eta_3^5\eta_9-3i\eta_3\eta_9^5.
 \label{eq:formD}
\end{align}
These are normalized newforms of levels $18$ and $27$, respectively,
both with character $\chi_{-3}$. Thus $h_D=h_{27}$ in the notation of
the introduction.

For C and F we use the newforms $h_C$ and $h_F$ of levels $243$
and $486$ constructed in \S\S\ref{sec:C} and~\ref{sec:Fidentification}.
The following expansions fix the choice of conjugate in each case.
\begin{align}
 h_C&=q+3iq^2-5q^4+6iq^5+11q^7-3iq^8+\cdots,
 \label{eq:formC}\\
 h_F&=q-\alpha q^2-2q^4+3\alpha q^5-7q^7
       +2\alpha q^8+\cdots .\label{eq:formF}
\end{align}

The coefficient fields of $h_C$ and $h_D$ are $\Q(i)$, while those of
$g_A$ and $h_F$ are $\Q(\alpha)$. In Cases A, C, D, and F,
conjugation of Fourier coefficients is given by twisting with $\chi_{-3}$.
Thus $\chi_{-3}(p)=1$ implies that $a_p$ is fixed by conjugation.
As an algebraic integer in a quadratic field, it belongs to $\Z$.
We prove the assertions about the forms in the respective sections.

For B put
\[
 a=1+\zeta_3=\frac{1+\sqrt{-3}}{2},
\]
and let $\epsilon_B$ be the character modulo $9$ with
$\epsilon_B(2)=a$. The space $S_3(\Gamma_0(9),\epsilon_B)$
contains a unique normalized newform $h_B$, with coefficient
field $\Q(\zeta_3)$ (\S\ref{sec:Bnewform}). For $p>3$ with $p\equiv1\pmod3$, let
\begin{equation}\label{eq:Btracefactor}
 b_{B,p}=
 \begin{cases}
  \dfrac12\Tr_{\Q(\zeta_3)/\Q}a_p(h_B),
       &p\equiv1\pmod9,\\[2mm]
  -\Tr_{\Q(\zeta_3)/\Q}a_p(h_B),
       &p\equiv4,7\pmod9.
 \end{cases}
\end{equation}
By Corollary~\ref{cor:Btrace}, $b_{B,p}$ is a rational integer. In fact,
$b_{B,p}=a_p(h_B\otimes\xi)$, where $\xi$ is the cubic character
modulo $9$ with $\xi(2)=-a$.

For E let
\[
 h_E=\sum_{r\geq1}c_rq^r
\]
be the normalized newform of level $432$ and character $\chi_{-4}$ defined in
\eqref{eq:Enewform}. Its initial coefficients are
\[
 h_E=q+6\sqrt2\,q^5+\sqrt{-3}\,q^7
      +6\sqrt2\,\sqrt{-3}\,q^{11}+13q^{13}
      -6\sqrt2\,q^{17}+11\sqrt{-3}\,q^{19}+\cdots.
\]
For primes $p>3$ with $p\equiv1\pmod3$, put
\begin{equation}\label{eq:Ebp}
 b_{E,p}=
 \begin{cases}
  c_p,&p\equiv1\pmod{12},\\
  c_p/\sqrt{-3},&p\equiv7\pmod{12}.
 \end{cases}
\end{equation}
The eta decomposition in \eqref{eq:Enewform} shows that
$b_{E,p}\in\Z$ in both cases. For these primes put
\begin{equation}\label{eq:Esignfactor}
 \varepsilon_E(p)=
 \begin{cases}
  (-3)^{(p-1)/4},&p\equiv1\pmod{12},\\
  -(-3)^{(p+1)/4},&p\equiv7\pmod{12}.
 \end{cases}
\end{equation}

\Needspace{20\baselineskip}
\subsection{The cubic-index congruences}

\begin{theorem}\label{thm:main}
Let $p>3$ be a prime with $p\equiv1\pmod3$ and put $m=(p-1)/3$.
Then
\begin{equation}\label{eq:main-congruences}
\begin{aligned}
u_A(m)&\equiv a_p(g_A)\pmod p,\\
u_B(m)&\equiv b_{B,p}\pmod p,\\
u_C(m)&\equiv 3^m a_p(h_C)\pmod p,\\
u_D(m)&\equiv a_p(h_D)\pmod p,\\
u_E(m)&\equiv 2^m\varepsilon_E(p)b_{E,p}\pmod p,\\
u_F(m)&\equiv 3^m a_p(h_F)\pmod p.
\end{aligned}
\end{equation}
No further splitting condition on $p$ is required.
\end{theorem}

For primes $p\equiv2\pmod3$ the coefficient of $s^{p-1}\,ds$
occurs in $sF_X(s^3)\,ds$ at the sequence index $n=(p-2)/3$.
In A, B and D we obtain the following companion congruences for
$p>3$.
\begin{equation}\label{eq:companion-main}
\begin{aligned}
 u_A(n)&\equiv a_p(g_A)/\alpha\pmod p,\\
 u_B(n)&\equiv -\xi(p)a_p(h_B)/\sqrt{-3}\pmod p,\\
 u_D(n)&\equiv -3[q^p]\bigl(\eta_3\eta_9^5\bigr)\pmod p,
\end{aligned}
\end{equation}
where $\xi$ is the cubic character modulo $9$ with $\xi(2)=-a$. The first two right-hand
sides are reductions of rational integers by \S\ref{sec:A} and
Corollary~\ref{cor:Btrace}.

For $p,m$ as in Theorem~\ref{thm:main}, the two indices $m$ and
$2m$ add up to $p-1$. Sun's reflection congruence therefore
relates the two corresponding terms of each sequence,
\begin{equation}\label{eq:second-main}
 u_X(2m)\equiv
 \begin{cases}
 u_X(m),&X=A,B,D,\\
 3^m u_X(m),&X=C,F,\\
 \chi_{-4}(p)2^m u_E(m),&X=E
 \end{cases}
 \pmod p.
\end{equation}
Indeed, Sun's reflection theorem
\cite[Theorem~3.1 and Corollary~3.1]{Sun} gives
\[
 u_X(n)\equiv u_X(p-1)b_X^n u_X(p-1-n)\pmod p
 \qquad(0\le n<p).
\]
For A and D the binomial sums give $u_X(p-1)\equiv1\pmod p$.
For B and F the same conclusion follows from Sun's formulas for
$W_n=(-1)^nu_B(n)$ and $Q_n=(-1)^nu_F(n)$.
For C and E put $e=(p-1)/2$. Since
$\binom{2k}{k}\equiv(-4)^k\binom ek\pmod p$ for $0\le k<p$,
\[
 u_C(p-1)\equiv(1-4)^e\equiv1,\qquad
 u_E(p-1)\equiv\sum_{k=0}^e\binom ek^2
       =\binom{p-1}{e}\equiv\chi_{-4}(p)\pmod p.
\]
Taking $n=2m$ gives \eqref{eq:second-main}. Below, the same
factors will arise from the two characters of the cubic cover.

\subsection{The prime-power theorem}\label{sec:primepowers}

The two indices $m$ and $2m$ in \eqref{eq:second-main} arise
naturally from the exponents in
\[
 s^{j-1}F_X(s^3)\,ds=\sum_{n\ge0}u_X(n)s^{3n+j}\frac{ds}{s},
 \qquad j=1,2.
\]
Multiplication of the exponent $3n+j$ by $p$ carries the sequence
index $n$ to $pn+j(p-1)/3$. Starting with $n=0$ and iterating $r$
times gives $j(p^r-1)/3$. To write the congruences for arbitrary
starting indices we index the coefficients by the exponent of $s$,
\begin{equation}\label{eq:encoded-sequences}
 B_{X,j}(n)=
 \begin{cases}
  u_X((n-j)/3),&n\in j+3\Z_{\ge0},\\
  0,&\text{otherwise}.
 \end{cases}
\end{equation}
In particular $B_{X,j}(n)=0$ for nonintegral $n$.
We have $B_{X,j}(j)=1$ and $B_{X,j}(jp^r)=u_X(j(p^r-1)/3)$.

The factors $2^{(p-1)/3}$ and $3^{(p-1)/3}$ in
Theorem~\ref{thm:main} are cube roots of unity modulo $p$. For congruences
modulo higher powers of $p$ we use their unique lifts to cube roots of unity
in $\Z_p$. Let $K=\Q(\zeta_3)$, write $G_K=\Gal(\overline\Q/K)$, and put
$d=\sqrt{-3}$. For $c\in\Q^\times$, define the Kummer characters
\begin{equation}\label{eq:main-kummer-characters}
 \kappa_c(g)=\frac{g(\sqrt[3]{c})}{\sqrt[3]{c}},
 \qquad
 \theta_d(g)=\frac{g(\sqrt d)}{\sqrt d},
 \qquad g\in G_K.
\end{equation}

\Needspace{21\baselineskip}
\begin{theorem}[Prime-power congruences]\label{thm:primepowers}
Let $p>3$ be prime with $p\equiv1\pmod3$, and fix a prime
$\mathfrak p\mid p$ of $K$. In the following table, characters
are evaluated at arithmetic Frobenius $\Fr_{\mathfrak p}$ and
their values are viewed in $K_{\mathfrak p}=\Q_p$. For $j=1,2$ put
\begin{equation}\label{eq:primepower-polynomials}
\begin{array}{c c c}
\toprule
 X&\mathcal A_{X,j}&\mathcal B_{X,j}\\
\midrule
 A&a_p(g_A)&p^2\\
 B&b_{B,p}&p^2\\
 C&\kappa_3^j a_p(h_C)&\kappa_3^{2j}p^2\\
 D&a_p(h_D)&p^2\\
 E&\chi_{-4}(p)^j\theta_d\kappa_2^j c_p
          &\chi_{-4}(p)\kappa_2^{2j}p^2\\
 F&\kappa_3^j a_p(h_F)&\kappa_3^{2j}p^2\\
\bottomrule
\end{array}
\end{equation}
Then, for every $m,r\geq1$ with $p\nmid m$,
\begin{equation}\label{eq:primepowers-sequences}
 B_{X,j}(mp^r)
 -\mathcal A_{X,j}B_{X,j}(mp^{r-1})
 +\mathcal B_{X,j}B_{X,j}(mp^{r-2})
 \equiv0\pmod{p^r}.
\end{equation}
\end{theorem}

Taking $m=j$ and $r=1$ gives the congruences at the two indices
$(p-1)/3$ and $2(p-1)/3$. In particular, $X=D$ and $m=j=r=1$
give Theorem~\ref{thm:focused-apery}.

The character values in \eqref{eq:primepower-polynomials} matter
already at $r=2$. For instance, at $p=7$ we have
$\kappa_3\equiv3^2\equiv2\pmod7$, but the cube root of unity
lifting $2$ is $30$ modulo $49$.

Corollary~\ref{cor:fourier-primepowers} gives the same three-term
relation for the Fourier coefficients $\beta_{X,j}(n)$ of the forms
on the cover, with modulus $p^{2r}$. We next explain how the
congruences for $B_{X,j}(n)$ follow from those for $\beta_{X,j}(n)$.

\section{Changes of parameter and modular periods}\label{sec:formal}

For $p\equiv1\pmod3$, the Ap\'ery number
$b((p-1)/3)$ and the Fourier coefficient $\beta_1(p)$ are the
coefficients of $s^{p-1}\,ds$ and $Q^{p-1}\,dQ$ in the first
differential of \eqref{eq:focused-differentials}. Their congruence depends only on the integrality
of $s(Q)$ at $p$ and the normalization $s'(0)=1$.

For a general period $F(t)=\sum_{n\ge0}u(n)t^n$ we first compute
the Fourier expansions of $F(s^3)\,ds$ and $sF(s^3)\,ds$ from a
modular parametrization of $F$. We then show which congruences
survive the change of parameter.

\subsection{From a modular period to the cubic-cover forms}

Let $F$ be the normalized solution of \eqref{eq:ODE-common} for
parameters $a,b,\lambda$. Put $\mathcal P(t)=1-at+bt^2$ and
$D_q=q\,d/dq$. Suppose we are given a modular function
$t=q+O(q^2)$ and a modular form $\Phi=1+O(q)$ of weight one.
To prove $\Phi=F(t)$ it suffices to check that
\begin{equation}\label{eq:modular-identities}
 D_qt=t\Phi^2\mathcal P(t),\qquad
 2(D_q\Phi)^2-\Phi D_q^2\Phi
      =(bt-\lambda)(D_qt)\Phi^4.
\end{equation}
Indeed, we may use $t$ as a local parameter since $t=q+O(q^2)$.
Substituting $D_q=t\mathcal P(t)\Phi^2\,d/dt$ in the second identity
cancels the terms quadratic in $d\Phi/dt$ and gives
\[
 \frac{d}{dt}
 \left(t\mathcal P(t)\frac{d\Phi}{dt}\right)
 +(bt-\lambda)\Phi=0.
\]
This is \eqref{eq:ODE-common} after division by $t$. The equality
$\Phi=F(t)$ follows from the normalization at $t=0$.

Now put
\[
 Q=q^{1/3},\qquad s=t^{1/3}=Q+O(Q^4).
\]
Since $D_Q=3D_q$ and $t=s^3$, the first identity in
\eqref{eq:modular-identities} gives
\[
 D_Qs=s\Phi^2\mathcal P(t).
\]
It follows that
\begin{equation}\label{eq:universal-H}
 H_j(Q)\frac{dQ}{Q}
     =s^{j-1}F(s^3)\,ds,
 \qquad
 H_j=s^j\Phi^3\mathcal P(t),
 \qquad j=1,2.
\end{equation}
Only the factor $s^j$ changes under $s\mapsto\zeta_3s$. Thus the
two forms have deck eigenvalues $\zeta_3$ and $\zeta_3^2$, and the
exponents in $H_j$ are congruent to $j$ modulo $3$. Each form has
weight three on the subgroup fixing $s$. We check cuspidality in
the individual cases.

In all six parametrizations $t/q\in1+q\Z[[q]]$. For $p\ne3$ the
binomial expansion therefore gives
\[
 s(Q)=Q(t/q)^{1/3}\in Q+Q^4\Z_p[[Q]].
\]

\subsection{Coefficient extraction under a change of parameter}

We recall Beukers's argument \cite[Proposition~3]{Beukers}.

\begin{lemma}[Beukers's change-of-parameter lemma]\label{lem:coordinate}
Let $R$ be a $\Z_{(p)}$-algebra contained in a finite extension of
$\Q_p$, and suppose
\[
 s(Q)\in Q+Q^2R[[Q]].
\]
If
\[
 \sum_{n\geq1}b_ns^{n-1}\,ds
   =\sum_{n\geq1}a_nQ^{n-1}\,dQ,
 \qquad a_n,b_n\in R,
\]
then
\[
 a_p\equiv b_p\pmod{pR}.
\]
\end{lemma}

\begin{proof}
Taking the coefficient of $Q^{p-1}dQ$ gives
\[
 a_p=\sum_{n=1}^{p}
 b_n[Q^{p-1}]s^{n-1}\frac{ds}{dQ}.
\]
For $1\leq n<p$,
\[
 [Q^{p-1}]s^{n-1}\frac{ds}{dQ}
   =\frac1n[Q^{p-1}]\frac{d}{dQ}(s^n)
   =\frac pn[Q^p]s^n
   \in pR.
\]
For $n=p$ the coefficient is $1$, since $s=Q+O(Q^2)$. This gives
$a_p\equiv b_p\pmod{pR}$.
\end{proof}

\begin{corollary}[Cubic extraction]\label{cor:cubic}
Let $R$ and $s(Q)$ be as in Lemma~\ref{lem:coordinate}. For
$F(t)=\sum_{n\ge0}u(n)t^n\in R[[t]]$ define $H_j$ by
$H_j(Q)\,dQ/Q=s^{j-1}F(s^3)\,ds$, where $j=1,2$.
For $p\equiv1\pmod3$ we have
\[
 [Q^{jp}]H_j\equiv u\!\left(\frac{j(p-1)}3\right)\pmod{pR},
 \qquad j=1,2.
\]
For $p\equiv2\pmod3$ we have
\[
 [Q^p]H_2\equiv u\!\left(\frac{p-2}3\right)\pmod{pR}.
\]
\end{corollary}

\begin{proof}
The assertion at $Q^p$ in either residue class follows from
Lemma~\ref{lem:coordinate}, since the exponents in
$s^{j-1}F(s^3)\,ds$ are $3n+j-1$. For $Q^{2p}$ and $j=2$,
a term of index $k=3n+2<2p$ contributes a multiple of
\[
 [Q^{2p-1}]s^{k-1}s'=\frac{2p}{k}[Q^{2p}]s^k.
\]
The only possible multiple of $p$ among the lower indices is $p$
itself, and $p\equiv1\pmod3$ excludes it. Thus the lower terms
vanish modulo $pR$. The term $k=2p$ contributes
$u(2(p-1)/3)$ since $s'(0)=1$.
\end{proof}

\subsection{Prime-power congruences under a change of parameter}

Even a change of parameter with integral coefficients and linear
term $Q$ can change the coefficient at index $p$ by exactly $p$.
For example, taking $s=Q+Q^p$ gives $ds=(1+pQ^{p-1})\,dQ$.
At higher powers of $p$ Beukers's theorem allows us to transfer a
three-term congruence along the entire sequence of indices
$m,mp,mp^2,\ldots$ \cite[Proposition~3]{Beukers},
\cite[Proposition~1]{Kazalicki}.

\begin{proposition}[Beukers]\label{prop:beukers}
Let $s(Q)\in Q\Z_p[[Q]]$ have unit linear coefficient, and suppose
\[
 \sum_{n\geq1}b_ns^{n-1}\,ds
   =\sum_{n\geq1}c_nQ^{n-1}\,dQ,
 \qquad b_n,c_n\in\Z_p.
\]
Fix $A\in\Z_p$ and $B\in p\Z_p$. Then
\[
 b_{mp^r}-A b_{mp^{r-1}}+B b_{mp^{r-2}}
       \equiv0\pmod{p^r}
\]
for every $m,r\geq1$ with $p\nmid m$ if and only if the same congruences
hold with $b_n$ replaced by $c_n$. A coefficient whose index is not a
positive integer is interpreted as zero.
\end{proposition}

The unit condition ensures that the inverse series is integral.
The restriction $p\nmid m$ is immaterial. If $m=m_0p^a$ with
$p\nmid m_0$, the congruence for $m_0$ at $r+a$ gives the one for
$m$ at $r$, even modulo $p^{r+a}$.

\subsection{Eta quotients and finite coefficient checks}

To verify identities such as \eqref{eq:modular-identities} we use
the transformation law and cusp orders of eta quotients. Let
\[
 f(\tau)=\prod_{\delta\mid N}\eta(\delta\tau)^{r_\delta},
 \qquad r_\delta\in\Z,\qquad
 k=\frac12\sum_{\delta\mid N}r_\delta\in\Z.
\]
If
\[
 \sum_{\delta\mid N}\delta r_\delta\equiv0\pmod{24},
 \qquad
 \sum_{\delta\mid N}\frac{N}{\delta}r_\delta\equiv0\pmod{24},
\]
then $f$ transforms in weight $k$ on $\Gamma_0(N)$ with character
\[
 \chi_f(n)=
 \left(
 \frac{(-1)^k\prod_{\delta\mid N}\delta^{r_\delta}}{n}
 \right).
\]
For $(n,N)=1$ the numerator of the Kronecker symbol is understood
up to a square supported on primes dividing $N$, so negative exponents
cause no ambiguity. At a cusp with denominator $c\mid N$ the order is
\begin{equation}\label{eq:cusp-order}
 v_c(f)=
 \frac{N}{24c\gcd(c,N/c)}
 \sum_{\delta\mid N}
 \frac{\gcd(c,\delta)^2r_\delta}{\delta}.
\end{equation}
See \cite[Theorems 1.64--1.65]{Ono} and
\cite[\S1]{RouseWebb}.

Since $\eta$ has no zeros in the upper half-plane, the cusp orders
detect all poles. After clearing any poles, we compare holomorphic
forms of the same weight and character through the Sturm or valence
bound \cite{Sturm,CE}.

\section{Cohomological realizations and Galois comparison}
\label{sec:geometry-common}

For a newform $h$ the polynomial $X^2-a_p(h)X+\chi_h(p)p^2$
determines the Hecke recurrence at a good prime $p$. In C, E and F
we seek a polynomial that plays the same role in the congruence
for the Fourier coefficients of $H_j$. It is the characteristic
polynomial of Frobenius on a two-dimensional summand of parabolic
cohomology.

We realize this summand in the second cohomology of an elliptic
surface. Point counts then give traces of Frobenius, isogenies
give endomorphisms of the representation, and the singular fibres
of a model at a bad prime can be used to bound the conductor.

The period equation alone does not determine the arithmetic of
the surface. A constant quadratic twist preserves the complex period equation
but can change the sign of a Frobenius trace. In Case E we detect
just such a twist by comparing the tangents at a nodal fibre with
the split Tate normalization of the modular family.

\subsection{The geometric representation}

Start with a semistable rational elliptic surface over $\Q$ with
four singular fibres, two of them over $t=0,\infty$. Let $S$ be
the smooth relatively minimal model after the geometrically cyclic
base change $t=s^3$. To remove the divisor classes from the middle
cohomology, put
\[
 T_\ell=
 \bigl(\NS(S_{\overline\Q})\otimes\Q_\ell(-1)\bigr)^\perp
 \subset H^2_{\et}(S_{\overline\Q},\Q_\ell),
\]
using the cycle-class map and the cup-product pairing. The Tate twist
$(-1)$ makes the cycle-class map Galois-equivariant.

Under the base change a fibre of type $I_n$ over $0$ or $\infty$
becomes $I_{3n}$, while each of the other two singular fibres gives
three fibres of the original type. Thus $S$ has eight singular
fibres, of types $I_{n_v}$ with $\sum_v n_v=36$. The base is
$\mathbf P^1$, so the elliptic surface formulas \cite{SS} give
\[
 \chi(\mathcal O_S)=3,\qquad p_g=2,\qquad b_2=34,\qquad h^{1,1}=30.
\]
The fibre, zero section and components disjoint from the zero section
already span a lattice of rank
$2+\sum_v(n_v-1)=2+36-8=30$. This accounts for all of $H^{1,1}$
and leaves $\dim T_\ell=4$. The calculation applies to C, D, E
and F, and to the Tate family in A. The argument in B uses only
the modular parametrization of \S\ref{sec:B}.

For a number field $L$, write $G_L=\Gal(\overline\Q/L)$.
Let $\delta$ be the deck transformation $s\mapsto\zeta_3s$. Over $G_K$, with
$K=\Q(\zeta_3)$, and after extending coefficients to include $\zeta_3$,
\[
 T_\ell=T_\ell(1)\oplus T_\ell(2),
 \qquad
 T_\ell(j)=\{v:\delta^*v=\zeta_3^jv\}.
\]
The quotient is birational to the original rational surface. The
invariant part of $T_\ell$ therefore vanishes, since resolving the
quotient adds only algebraic classes.
Any element of $G_\Q$ outside $G_K$ exchanges the two summands.
Both therefore have dimension two.

To compare with the representations of newforms we take the dual
\begin{equation}\label{eq:realization}
 R_\ell=T_\ell^\vee.
\end{equation}
We keep the label of the original eigenspace,
\begin{equation}\label{eq:deck-convention}
 R_\ell(j)=T_\ell(j)^\vee,\qquad j=1,2.
\end{equation}
Thus $j$ in parentheses denotes a deck index throughout these
formulas. The eigenvalue on $R_\ell(j)$ is $\zeta_3^{-j}$.

Write $\Fr_p$ for arithmetic Frobenius. At a good prime $p\ne\ell$
its characteristic polynomial on $R_\ell$ is that of geometric
Frobenius on $T_\ell$. The cyclotomic character $\eps_\ell$ satisfies
$\eps_\ell(\Fr_p)=p$ and has Hodge--Tate weight one in our convention.
The cup product induces a nondegenerate symmetric pairing on
$R_\ell$ with multiplier $\eps_\ell^2$.

For a normalized newform $h$ of weight three, level $N_h$,
character $\chi_h$ and coefficient field $E_h$, let
$\rho_{h,\lambda}:G_\Q\to\GL_2((E_h)_\lambda)$ be Deligne's
representation at $\lambda\mid\ell$ \cite{Deligne}. With this choice
of Frobenius,
\[
 \det\bigl(X-\rho_{h,\lambda}(\Fr_p)\bigr)
 =X^2-a_p(h)X+\chi_h(p)p^2
 \qquad(p\nmid N_h\ell).
\]

\begin{remark}[Point counts]\label{rem:point-count-NS}
To compute the trace on $R_\ell$ at a good prime $p$, we subtract
$1+p^2$ from $\#S(\F_p)$ and then subtract the trace on the
specialization of the characteristic-zero N\'eron--Severi space,
with its Tate twist. A Frobenius orbit of
nonidentity components contributes $p$ if it has length one and
zero otherwise. If the Picard rank increases on reduction, the extra
classes still contribute to the trace we seek.
\end{remark}

\subsection{Parabolic and modular realizations}
\label{sec:rational-comparison}

Let $\pi:S\to X$ be the elliptic fibration, $U\subset X$ its
smooth-fibre locus, and $\iota:U\hookrightarrow X$. Write
$\pi_U:\pi^{-1}U\to U$ and
$\mathcal V_\ell=R^1(\pi_U)_*\Q_\ell$. With geometric base change
understood, its parabolic cohomology is
\[
 H^1_{\mathrm{par}}(U,\mathcal V_\ell)
 :=\operatorname{im}\bigl(H_c^1(U,\mathcal V_\ell)
          \longrightarrow H^1(U,\mathcal V_\ell)\bigr)
 \simeq H^1(X,\iota_*\mathcal V_\ell).
\]
Let $\operatorname{Triv}(S)$ be the subgroup of the N\'eron--Severi
group generated by the fibre, zero section, and nonidentity fibre
components.

For the Betti realization, Doran--Kostiuk
\cite[\S4.2, Proposition~2 and Remark~9 of the preprint]{DoranKostiuk}
identify parabolic cohomology with the orthogonal complement of this
lattice. The same description in \'etale cohomology is
$G_\Q$-equivariant. Indeed the middle graded piece of the Leray
filtration on $H^2$ is $H^1(X,\iota_*\mathcal V_\ell)$. Taking
the orthogonal complement of the fibre, section and nonidentity
components realizes this graded piece as a subspace, giving
\[
 H^1_{\mathrm{par}}(U,\mathcal V_\ell)
 \simeq\bigl(\operatorname{Triv}(S)\otimes\Q_\ell(-1)\bigr)^\perp
 =T_\ell.
\]
The last equality uses the rank calculation above. The identification
commutes with deck maps and fibrewise isogeny correspondences by
functoriality over the smooth locus. Resolving a correspondence at
singular fibres adds only algebraic classes, whose projections to
$T_\ell$ vanish.

For a modular family the corresponding Betti space is Scholl's
cohomology for weight three. On the de Rham side, the Hodge
filtration on the parabolic Gauss--Manin cohomology gives
\[
 0\longrightarrow S_3(\Gamma)
 \longrightarrow\operatorname{DR}_{\mathrm{par}}(X,3)
 \longrightarrow S_3(\Gamma)^\vee\longrightarrow0.
\]
Here $\Gamma$ is the group of the cover. The first map identifies
cusp forms with holomorphic two-forms via Kodaira--Spencer.
At a good prime $p$ the characteristic polynomial of crystalline
Frobenius agrees with that of geometric Frobenius on $T_\ell$ for
$\ell\ne p$, compatibly with deck maps and correspondences defined
over the residue field \cite{Scholl,KS}. These rational
identifications suffice to compute the Frobenius polynomials.
For the congruences we use the integral lattice in the modular
realization constructed in \cite{KSl}. No identification of this
lattice with an integral orthogonal complement on the surface
is needed.

\subsection{From Frobenius to coefficient congruences}
\label{sec:kummer-comparison}

To apply the integral comparison theorem of
Kazalicki--Slijep\v{c}evi\'{c} \cite{KSl}, write the differential in
\eqref{eq:universal-H} as a Kummer twist of the period differential,
\[
 H_j\frac{dq}{q}=F(t)t^{j/3}\frac{dt}{t}.
\]
The factors of three in $dq/q=3\,dQ/Q$ and $dt/t=3\,ds/s$ cancel.
Thus the Fourier coefficients in the theorem are precisely those
of $H_j$. To apply it we must specify both the arithmetic model of
the modular family and the deck character on which Frobenius acts.

Let $\Gamma$ be a genus-zero congruence subgroup with a width-one cusp
at infinity, $t=q+O(q^2)$ a Hauptmodul, and $f=F(t)=1+O(q)$ a
meromorphic weight-one form with multiplier in $\{\pm1\}$. Choose
$M,N$ such that
\[
 t\in q+q^2\Z[1/M][[q]],\qquad F\in1+t\Z[1/M][[t]],
\]
$\Gamma(N)\subset\Gamma$, and the multiplier is trivial on
$\Gamma(N)$. Suppose that the scalar period equation has order two
and exactly four singular points, all cusps, including $0,\infty$.
At each we require nontrivial unipotent local monodromy, excluding
apparent singularities. Suppose also that $H_1,H_2$ as defined in
\eqref{eq:universal-H} are cusp forms on the cover $s^3=t$.
Let $\Sigma$ consist of the primes dividing $6MN$ and those at
which two singular parameters coincide on reduction.

We normalize the underlying modular local system at $t=0$ by
the split Tate curve with parameter $q=q(t)$ \cite[Lemma~6.3]{KSl}.
After pullback to $s^3=t$, denote the $\zeta_3^j$-eigenspace of
parabolic cohomology by $T^{\mathrm{mod}}_\ell(j)$ and its dual by
$R^{\mathrm{mod}}_\ell(j)$. The differential defining $H_j$ has
character $\zeta_3^j$. The coefficient congruence uses Frobenius
on the opposite cohomological eigenspace, indexed by $3-j$.

\begin{proposition}[Kummer coefficient congruences]
\label{prop:kummer-asd}
Under these hypotheses, write
$H_j(Q)=\sum_{n\geq1}\beta_j(n)Q^n$. Let $\mathfrak p$ be a
degree-one prime of $K$ above $p\notin\Sigma$. For $\ell\ne p$,
write
\[
 \det\bigl(X-R^{\mathrm{mod}}_\ell(3-j)(\Fr_{\mathfrak p})\bigr)
 =X^2-A_{j,\mathfrak p}X+B_{j,\mathfrak p}.
\]
The coefficients lie in $K$, are independent of $\ell$, and in
$K_{\mathfrak p}=\Q_p$ satisfy
$A_{j,\mathfrak p}\in\Z_p$ and
$B_{j,\mathfrak p}\in p^2\Z_p^\times$. For $m,r\geq1$ with
$p\nmid m$,
\begin{equation}\label{eq:kummer-asd}
 \beta_j(mp^r)-A_{j,\mathfrak p}\beta_j(mp^{r-1})
       +B_{j,\mathfrak p}\beta_j(mp^{r-2})
 \equiv0\pmod{p^{2r}},
\end{equation}
with a nonintegral index interpreted as zero. In particular,
$[Q^{jp}]H_j\equiv A_{j,\mathfrak p}\pmod{p^2}$ for $j=1,2$.
\end{proposition}
\begin{proof}
Consider the weight-three datum of \cite{KSl} given by
$(\Gamma,t,f,j/3,1)$. Its field of definition is $K$, since the
multiplier is real and the matrices of $\Gamma$ have determinant one.
The cubic twist removes the invariant lines at $0,\infty$ and leaves
one at each of the other punctures. Geometric monodromy is a scalar
twist of a finite-index subgroup of $\SL_2(\Z)$ and is irreducible.
The parabolic Euler characteristic therefore gives
\[
 \dim H^1_{\mathrm{par}}=2(4-2)-(0+0+1+1)=2.
\]
The twisted differentials for $j/3$ and $1-j/3$ are square
integrable by cuspidality, and each has leading coefficient one.
This verifies conditions (R) and (F) of \cite{KSl}. By
\cite[Proposition~2.9]{KSl}, the Hodge types are $(2,0)$ and
$(0,2)$, each with multiplicity one. The datum is thus admissible.

The assertion is now the weight-three case of
\cite[Theorem~6.10]{KSl}. We recall the step in its proof that
accounts for both the exponent $2r$ and the index $3-j$.
Let $\varphi$ be crystalline Frobenius on the rank-two lattice for
$j/3$ at $\mathfrak p$. Write
\[
 T=\Tr\varphi,\qquad \det\varphi=p^2\delta,\qquad
 \delta\in\Z_p^\times
\]
as in \cite[Theorem~4.1 and Proposition~4.8]{KSl}.
For the holomorphic class $x$, the class $y=p^{-2}\varphi x$ is
integral. Cayley--Hamilton on the lattice gives
\[
 \delta x-Ty+\varphi y=0.
\]
Put $VH(Q)=H(Q^p)$. In the cusp expansion modulo second logarithmic
derivatives, $x,y,\varphi y$ are represented, up to a common unit
from the cusp parameter, by $H_j,VH_j,p^2V^2H_j$, respectively.
The assertion for $y$ is the integral statement of
\cite[Lemma~4.3(2)]{KSl}. It is essential here, since the quotient
by second logarithmic derivatives can have $p$-torsion. Returning
to $Q$ as in the proof of \cite[Theorem~4.1]{KSl} gives
\[
 H_j-\frac{T}{\delta}VH_j+\frac{p^2}{\delta}V^2H_j
       \in D_Q^2\Z_p[[Q]],\qquad D_Q=Q\,\frac{d}{dQ}.
\]
Every coefficient of index $mp^r$ on the right is divisible by
$p^{2r}$.

The two constants $T/\delta$ and $p^2/\delta$ are the trace and
determinant of $p^2\varphi^{-1}$. By the pairing of the two
character spaces and \cite[Proposition~5.6]{KSl}, its polynomial
is that of geometric Frobenius on the inverse character component.
Inversion fixes the real multiplier and replaces $j$ by $3-j$.
Dualizing gives the polynomial of arithmetic Frobenius on
$R^{\mathrm{mod}}_\ell(3-j)$, with coefficients in $K$ independent
of $\ell$ by \cite[Proposition~6.1]{KSl}. This proves
\eqref{eq:kummer-asd}. Taking $m=j$ and $r=1$ gives the last
assertion since $\beta_j(j)=1$.
\end{proof}

\paragraph{Recognizing the arithmetic model.}\label{par:Tate-test}
We describe how we identify the underlying modular local system
in C, E and F. In these cases $t$ and $\Phi$ have rational
expansions. On the upper half-plane take the uniformizing elliptic
curve with differential $\Phi\,\omega_{\rm can}$, where
$\omega_{\rm can}$ is the Tate differential. Under a modular
substitution the weight-one factor cancels the automorphy factor
of the differential, leaving the multiplier of $\Phi$. When the
multiplier is $-1$, composing the identification of fibres with
$[-1]$ preserves the specified differential. Thus the descended
pair realizes precisely the geometric local system with this
multiplier. Its invariants are
\begin{equation}\label{eq:Tate-test}
 c_4=E_4/\Phi^4,\qquad c_6=-E_6/\Phi^6,
\end{equation}
where $E_4,E_6$ are the normalized Eisenstein series. They are
rational functions of the Hauptmodul over $\Q$, by their
$q$-expansions at the rational width-one cusp.

In characteristic zero the two invariants determine an elliptic
curve with specified invariant differential, by the short
Weierstrass equation. In particular \eqref{eq:Tate-test} gives
the split Tate pair over $\Q((t))$ with differential
$\Phi\,\omega_{\rm can}$. To see why this fixes the arithmetic
local system, work before the cubic twist. The geometric system
is absolutely irreducible, so the intertwiners between two
arithmetic realizations form a line on which the constant-field
Galois group acts by a character. This character can be read on
the line of inertia invariants at $t=0$. For the split Tate curve
this line in $H^1$ is trivial as a Galois representation, as it
is for the modular system by \cite[Lemma~6.3]{KSl}. The character
is therefore trivial. If one must first scale the differential
by a quadratic irrationality, its conjugate changes the
identification by $[-1]$ and gives the corresponding quadratic
twist. We apply this test over $K$ in \S\S\ref{sec:Eextraction}
and~\ref{sec:CFperiods}.

\subsection{Polarization and cubic twists}

The cup product pairs the eigenspaces for opposite eigenvalues of
a skew-adjoint operator. A second skew-adjoint operator exchanging
them induces an alternating form on each. Its multiplier gives
the determinant of the corresponding two-dimensional representation.

\begin{lemma}[Determinants from polarization]\label{lem:det}
Let $R$ be four-dimensional with a nondegenerate symmetric pairing of
multiplier $\eps_\ell^2$. Suppose a Galois-equivariant skew-adjoint
operator $C$ has two opposite nonzero eigenvalues with two-dimensional
eigenspaces $W_+,W_-$. If an invertible skew-adjoint operator $B$
exchanges them and $gBg^{-1}=\chi(g)B$ for a quadratic character
$\chi$, then $\det W_+=\det W_-=\chi\eps_\ell^2$.
\end{lemma}
\begin{proof}
The eigenspaces of $C$ are isotropic and paired perfectly with each
other. On either one, $\langle v,Bw\rangle$ is nondegenerate and
alternating, with multiplier $\chi\eps_\ell^2$. In dimension two
this multiplier is the determinant.
\end{proof}

In C, E and F the parameter used to define an isogeny differs from
the one used to expand the period by a constant factor. Taking cube
roots turns this factor into a Galois character.

\begin{lemma}[Cubic scaling]\label{lem:kummer}
Suppose two cubic-cover surfaces $S_s,S_r$ are identified over
$K(\gamma)$ by $r=\gamma s$, with fibre coordinates unchanged and
$\gamma^3=c\in\Q^\times$. For the character $\kappa_c$ of
\eqref{eq:main-kummer-characters},
\[
 T_s(j)\simeq T_r(j)\otimes\kappa_c^j,
 \qquad
 R_s(j)\simeq R_r(j)\otimes\kappa_c^{-j}.
\]
At a degree-one prime $\mathfrak p\mid p$, with $p>3$ and $c$ a
unit, the character is unramified and
$\kappa_c(\Fr_{\mathfrak p})\equiv c^{(p-1)/3}\pmod{\mathfrak p}$.
\end{lemma}
\begin{proof}
Write $\phi:S_s\to S_r$ for the isomorphism and $\delta_u$ for
$r\mapsto ur$. For $g\in G_K$ we have
\[
 g\phi^*g^{-1}=(\delta_{\kappa_c(g)}\circ\phi)^*
   =\phi^*\delta_{\kappa_c(g)}^*.
\]
On $T_r(j)$ the last factor is multiplication by $\kappa_c(g)^j$.
This gives the first isomorphism, and duality gives the second.
At $\mathfrak p$ the polynomial $X^3-c$ has separable reduction.
Arithmetic Frobenius sends the residue of $\gamma$ to its $p$th
power, so the ratio reduces to $\gamma^{p-1}=c^{(p-1)/3}$.
\end{proof}

\section{The two congruence cases}\label{sec:AB}

Suppose $H_1+\lambda H_2$ is a Hecke eigenform, with
$\lambda\ne0$. At a prime $p\equiv1\pmod3$, multiplication by
$p$ preserves each of the two residue classes supporting $H_1$
and $H_2$. Reading the Hecke recurrence in these classes separately
gives the same recurrence for each form. In A we find such a
linear combination by diagonalizing $U_2$. In B it is a cubic
twist of a level-$9$ newform.

\subsection{Case A at level \texorpdfstring{$18$}{18}}\label{sec:A}

Zagier's parametrization \cite[\S5]{Zagier} gives
\begin{equation}\label{eq:Aperiod}
 t_A=\frac{\eta_1^3\eta_6^9}{\eta_2^3\eta_3^9},
 \qquad
 \Phi_A=\frac{\eta_2\eta_3^6}{\eta_1^2\eta_6^3}
       =F_A(t_A),
\end{equation}
with
\[
 D_qt_A=t_A\Phi_A^2(1+t_A)(1-8t_A),\qquad
 (1+t_A)(1-8t_A)
   =\frac{\eta_1^7\eta_2\eta_6^5}{\eta_3^{13}}.
\]
Replace $\tau$ by $3\tau$ so that the cube root has integral
exponents in $q$. We obtain
\begin{equation}\label{eq:Au}
 s_A=\frac{\eta_3\eta_{18}^3}{\eta_6\eta_9^3},
 \qquad
 s_A^3=t_A(3\tau),
 \qquad
 s_A=q+O(q^4).
\end{equation}
With $q$ playing the role of $Q$ in \eqref{eq:universal-H}, the
forms defined by $f_{A,j}\,dq/q=s_A^{j-1}F_A(s_A^3)\,ds_A$ are
\begin{equation}\label{eq:Af12}
 f_{A,1}=\frac{\eta_3^2\eta_6^3\eta_9^2}{\eta_{18}},
 \qquad
 f_{A,2}=\frac{\eta_3^3\eta_6^2\eta_{18}^2}{\eta_9}.
\end{equation}
The eta criterion and the cusp orders in Appendix~\ref{app:Aorders}
show that $s_A$ is a Hauptmodul on $X_0(18)$ and that
$f_{A,1},f_{A,2}$ belong to $S_3(\Gamma_0(18),\chi_{-3})$.

These forms are a basis. Indeed, the valence formula gives total
order $9$ and a cusp form vanishes to order at least one at each of
the eight cusps, since $\chi_{-3}$ is trivial on the positive
parabolic generators. Thus the first two coefficients determine the
form, and $f_{A,j}$ begins with $q^j$. The same argument gives zero
cusp space at each proper level compatible with $\chi_{-3}$. At levels
$3,6,9$ the total orders are $1,3,3$ and the numbers of cusps are
$2,4,4$, respectively. Hence the entire space at level $18$ is new.

Since $U_2$ interchanges the two residue classes modulo $3$ on
Fourier expansions supported away from multiples of $3$, its
matrix in this basis is off-diagonal. Comparison through degree
$9$ gives
\begin{equation}\label{eq:AU2}
 U_2f_{A,1}=-2f_{A,2},
 \qquad
 U_2f_{A,2}=f_{A,1}.
\end{equation}
The two eigenvalues $\pm\alpha$ are distinct, so each eigenline is
stable under all Hecke operators. The normalized newforms are therefore
$g_A=f_{A,1}+\alpha f_{A,2}$ and its conjugate. As $f_{A,j}$ is
supported on exponents congruent to $j$ modulo $3$, we have
$\overline{g_A}=g_A\otimes\chi_{-3}$, and Corollary~\ref{cor:cubic}
gives, for every prime $p>3$,
\[
 u_A\!\left(\frac{p-j}{3}\right)
   \equiv [q^p]f_{A,j}
   =\frac{a_p(g_A)}{\alpha^{j-1}}\pmod p
 \qquad(p\equiv j\!\!\pmod3,\ j=1,2).
\]
For either value of $j$, the quotient is an integer by
\eqref{eq:Af12}. When
$p\equiv1\pmod3$, the two newforms have the same Hecke polynomial
$X^2-a_p(g_A)X+p^2$. Both $f_{A,j}$ therefore satisfy the exact
recurrence in Corollary~\ref{cor:fourier-primepowers}.

One can also express the Case A congruence in terms of the twist
$h_A=g_A\otimes\chi_{-4}$, since
$a_p(g_A)=\chi_{-4}(p)a_p(h_A)$ for $p\nmid6$. To find its level,
observe that at $2$ the local representation of $g_A$ is an unramified
twist of Steinberg, since the conductor exponent is one and the
central character is unramified. Twisting by $\chi_{-4}$ gives two
Weil characters of conductor exponent two and no inertia invariants.
The monodromy correction to the Artin conductor is therefore zero,
and the conductor exponent is four
\cite[Ch.~VI]{Serre}, \cite[Theorem (A)]{Carayol}. The exponent at
$3$ remains two. Thus $h_A$ has level $144$ and character $\chi_{-3}$.

\begin{remark}
The map $X_0(18)\to X_0(6)$ in \eqref{eq:Au} is the degeneracy map
$\tau\mapsto3\tau$. Indeed,
\[
 \begin{pmatrix}3&0\\0&1\end{pmatrix}
 \Gamma_0(18)
 \begin{pmatrix}1/3&0\\0&1\end{pmatrix}
 =
 \Gamma_0(6)\cap\Gamma^0(3).
\]
The forgetful map $\tau\mapsto\tau$ would give different fibre
widths on the pullback of the Tate family.
\end{remark}

\subsection{Case B and the cubic twist at level \texorpdfstring{$9$}{9}}
\label{sec:B}\label{sec:Bnewform}

The substitution $t=-T$ gives a particularly simple parametrization
of the period in B. Put
\begin{equation}\label{eq:Bperiod}
 T=\left(\frac{\eta_9}{\eta_1}\right)^3,\qquad
 \Phi=\frac{\eta_1^3}{\eta_3},\qquad
 D=\frac{\eta_3^{12}}{\eta_1^9\eta_9^3}.
\end{equation}
We claim that $\Phi=F_B(-T)$. The identities to check are
\begin{equation}\label{eq:BD}
 \begin{aligned}
 D&=1+9T+27T^2,\qquad D_qT=T\Phi^2D,\\
 2(D_q\Phi)^2-\Phi D_q^2\Phi&=(27T+3)(D_qT)\Phi^4.
 \end{aligned}
\end{equation}
Indeed, replacing $t$ by $-T$ in the period equation changes
$(a,b,\lambda)$ to $(-9,27,-3)$, so the claim follows from
\eqref{eq:modular-identities} and $\Phi(0)=1$.

By the eta criterion, $T,D$ are modular functions on $\Gamma_0(9)$
and $\Phi$ has weight one and character $\chi_{-3}$.
At the cusp denominators $1,3,9$, their orders are
\[
 \begin{array}{c|rrr}
      &1&3&9\\ \hline
 T    &-1&0&1\\
 \Phi & 1&0&0\\
 D    &-2&1&0
 \end{array}
\]
by \eqref{eq:cusp-order}. Multiplication by $\Phi^2$ and $\Phi$
clears the poles in the first two identities of \eqref{eq:BD},
respectively. The left side of the third is a scalar multiple
of the second Rankin--Cohen bracket of $\Phi$ with itself, and
the orders above give holomorphy on the right. The index is $12$,
so in weights $2,3,6$ it suffices to compare through degrees
$2,3,6$, respectively. Expansion of \eqref{eq:Bperiod} gives
equality in each case.

Take $s=T^{1/3}=\eta_9/\eta_1$ and $Q=q^{1/3}$. Now
\eqref{eq:universal-H} gives
\begin{equation}\label{eq:BH}
 H_{B,j}\frac{dQ}{Q}=s^{j-1}F_B(-s^3)\,ds,
 \qquad
 H_{B,j}=s^j\Phi^3D=\frac{\eta_3^9}{\eta_1^j\eta_9^{3-j}}.
\end{equation}
In particular, for $p>3$ with $p\equiv j\pmod3$,
Corollary~\ref{cor:cubic} gives
\begin{equation}\label{eq:Bintrinsic}
 [Q^p]H_{B,j}\equiv(-1)^{(p-j)/3}
 u_B\!\left(\frac{p-j}{3}\right)\pmod p.
\end{equation}
The sign is positive for $j=1$ and negative for $j=2$.

To identify these two series put $z=\tau/3$, so $Q=e^{2\pi iz}$.
Write $f_{B,j}(z)=H_{B,j}(Q)$.
Recall that $a=1+\zeta_3=(1+\sqrt{-3})/2$ and $\epsilon_B(2)=a$.
The unique normalized newform in $S_3(\Gamma_0(9),\epsilon_B)$
begins
\begin{equation}\label{eq:Bh9}
 h_B(z)=Q-(a+1)Q^2+(3a-3)Q^3-aQ^4+(4-2a)Q^5+\cdots .
\end{equation}
An explicit construction from Eisenstein series is given in
Appendix~\ref{app:Borders}. Let $\xi$ be the primitive cubic
character modulo $9$ with
\begin{equation}\label{eq:Bxi}
 \xi(2)=-a,\qquad \xi(n)=0\quad(3\mid n).
\end{equation}

\begin{proposition}[The cubic twist]\label{prop:Btwist}
The two forms
\begin{equation}\label{eq:Bsimpleeta}
 f_{B,1}(z)=\frac{\eta(9z)^9}{\eta(3z)\eta(27z)^2},
 \qquad
 f_{B,2}(z)=\frac{\eta(9z)^9}{\eta(3z)^2\eta(27z)}
\end{equation}
belong to $S_3(\Gamma_0(81),\chi_{-3})$ and satisfy
\begin{equation}\label{eq:Btwistidentity}
 g_B:=f_{B,1}+\sqrt{-3}\,f_{B,2}=h_B\otimes\xi .
\end{equation}
\end{proposition}
\begin{proof}
The eta criterion gives weight three and character $\chi_{-3}$
at level $81$. The orders at denominators $1,3,9,27,81$ are
$(2,2,3,1,1)$ for $f_{B,1}$ and $(1,1,3,2,2)$ for $f_{B,2}$.

To check the level and character of the twist, write
$T_u=\left(\begin{smallmatrix}1&u/9\\0&1\end{smallmatrix}\right)$.
The Gauss sum for $\xi$ expresses $h_B\otimes\xi$ as a nonzero
constant times $\sum_{u\bmod9}\overline{\xi}(u)\,h_B|_3T_u$.
For $\gamma=\left(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\right)
\in\Gamma_0(81)$ choose $v\equiv D^2u\pmod9$. Then
$T_u\gamma T_v^{-1}\in\Gamma_0(9)$, since its upper-right entry
$B+(uD-Av)/9-uCv/81$ is integral and its lower-left entry is $C$.
The lower-right entry is $D-Cv/9\equiv D\pmod9$. Reindexing the sum
therefore gives the character $\epsilon_B\xi^2$, whose value at the
generator $2$ is $a(-a)^2=-1$. Thus the character is $\chi_{-3}$.
Rational translates preserve vanishing at every cusp, so the twist
belongs to the same cusp space as $g_B$. Its Sturm bound is $27$.
The two expansions agree through this degree by the calculation in
Appendix~\ref{app:Borders}, proving \eqref{eq:Btwistidentity}.
\end{proof}

\begin{corollary}[The level-$9$ trace formula]\label{cor:Btrace}
For every prime $p>3$ with $p\equiv1\pmod3$,
\begin{equation}\label{eq:Bexacttrace}
 [Q^p]H_{B,1}=a_p(g_B)=b_{B,p}.
\end{equation}
For $p>3$ with $p\equiv2\pmod3$,
\begin{equation}\label{eq:Bcompanionnewform}
 u_B\!\left(\frac{p-2}{3}\right)
 \equiv-[Q^p]H_{B,2}
 =-\frac{\xi(p)a_p(h_B)}{\sqrt{-3}}\pmod p.
\end{equation}
Both Fourier coefficients are rational integers.
\end{corollary}

\begin{proof}
Only $f_{B,j}$ contributes at indices congruent to $j$ modulo $3$,
and both eta quotients have integral coefficients. Thus for
$p\equiv1\pmod3$ the eigenvalue $a_p(g_B)$ is an integer and
\[
 \Tr_{\Q(\zeta_3)/\Q}a_p(h_B)
 =\bigl(\xi(p)+\xi(p)^{-1}\bigr)a_p(g_B).
\]
The factor is $2$ for $p\equiv1\pmod9$ and $-1$ for
$p\equiv4,7\pmod9$, giving \eqref{eq:Btracefactor}.
For $p\equiv2\pmod3$ we have
$\sqrt{-3}\,[Q^p]H_{B,2}=\xi(p)a_p(h_B)$.
The asserted congruence follows from \eqref{eq:Bintrinsic}.
\end{proof}

For $p\equiv1\pmod3$ the Hecke polynomial of $g_B$ is therefore
$X^2-b_{B,p}X+p^2$. Restricting its recurrence to the two
residue classes gives the exact recurrence for both $H_{B,j}$.

\section{Case D and the congruences of Li--Long--Yang}
\label{sec:D}

To apply the congruences of Li--Long--Yang we identify their cusp
forms with the two differentials of \eqref{eq:focused-differentials}.
Their Fourier parameter agrees with ours on taking
$\tau_{\mathrm{LLY}}=5\tau$, since $e^{2\pi i(5\tau)/15}=Q$.
Their Hauptmodul on the cubic cover, however, is $1/s$. We
check the normalization of both forms explicitly.

Write \eqref{eq:focused-parameter} as
\begin{equation}\label{eq:Dparam}
 t_D=t(\tau),\qquad P=F_D(t_D),\qquad
 t_DP^2=\frac{\eta(5\tau)^5}{\eta(\tau)}.
\end{equation}
Let $E_1,E_2$ be the weight-three Eisenstein series of
\cite[\S4, (17)--(18)]{LLY}, evaluated at $5\tau$. Then
\begin{equation}\label{eq:DEisenstein}
 t_D=\frac{E_2}{E_1},
 \qquad
 P\,D_q\log t_D=E_1.
\end{equation}
Indeed, the first identity is equivalent to
$E_1\eta(5\tau)^5/\eta(\tau)=E_2P^2$. This is an identity of
holomorphic forms of weight five on $\Gamma_1(5)$. The second has
weight three, since $t_D$ is a modular unit. The effective index is
$12$, so it suffices to compare through degrees $5$ and $3$,
respectively. For these checks one can use
\[
 E_j=\delta_{j1}+\sum_{n\ge1}\left(\sum_{d\mid n}d^2v_j(d\bmod5)\right)q^n,
 \qquad
 \begin{aligned}
 v_1&=(0,-2,-1,1,2),\\
 v_2&=(0,1,-2,2,-1).
 \end{aligned}
\]

Choose $s=t_D^{1/3}=Q+O(Q^4)$. The first identity in
\eqref{eq:DEisenstein} gives
$f_j=(E_1^{3-j}E_2^j)^{1/3}=E_1s^j$ for the forms of
\cite[(19)]{LLY} normalized to begin with $Q^j$. Since
$D_q\log t_D=D_Q\log s$, the second identity gives
\begin{equation}\label{eq:Ddiff}
 f_j\frac{dQ}{Q}=s^{j-1}F_D(s^3)\,ds,\qquad j=1,2.
\end{equation}
In particular their Hauptmodul $f_1/f_2$ is $1/s$. The resulting
isomorphism of elliptic surfaces exchanges the deck labels, as
verified in Appendix~\ref{app:Dmap}.

The eta criterion and comparison through degree $9$ at level $27$
identify $h_D$ and $\overline h_D$ with $g_+$ and $g_-$ of
\cite[Theorem 1.2]{LLY}, respectively. Put $f_\pm=f_1\pm if_2$.
By \cite[Definition 1.1 and Theorem 1.2(3)]{LLY}, for every prime
$p>3$,
\begin{equation}\label{eq:DASD}
 [Q^p]f_+\equiv a_p(h_D)\pmod{p^2},
 \qquad
 [Q^p]f_-\equiv a_p(\overline h_D)\pmod{p^2}.
\end{equation}
For $p\equiv1\pmod3$ this completes the proof in the introduction.
For $p\equiv2\pmod3$ only $if_2$ contributes on the left of the
first congruence, and only $-3i\eta_3\eta_9^5$ on the right.
Cancelling $i$ and applying Corollary~\ref{cor:cubic} gives
\[
 u_D\!\left(\frac{p-2}{3}\right)
 \equiv [Q^p]f_2\equiv-3[q^p]\eta_3\eta_9^5\pmod p.
\]

\begin{remark}\label{rem:Dprimepower}
For $p\equiv1\pmod3$ the two newforms have the same Hecke polynomial.
Adding and subtracting the full three-term congruences of
Li--Long--Yang gives \eqref{eq:focused-asd} for both $f_1$ and
$f_2$, with modulus $p^{2r}$ at $mp^r$. Proposition~\ref{prop:beukers}
then gives the recurrence modulo $p^r$ for both $B_{D,j}$.
\end{remark}

\section{Case E and the quartic character}
\label{sec:E}

In Case E the two-dimensional pieces of the cohomology can be
obtained in two ways. The degree-eight isogeny of
Hoffman--Long--Verrill \cite{HLV} splits the representation over
$\Q(i)$. The cubic deck transformation splits it over
$\Q(\sqrt{-3})$. To compute the Fourier coefficients we need the
second decomposition, but it is the first that we can compare
directly with the level-$432$ newform.

We compare the decompositions over the compositum of these fields.
Two signs must then be determined. The trace at $7$ distinguishes
the two possible descents to $\Q(\sqrt{-3})$, and the tangents at
the node over $t=0$ determine the quadratic twist of the elliptic
family. Write
\[
 d=\sqrt{-3},\qquad K=\Q(d),\qquad I=\Q(i),\qquad J=IK.
\]

\subsection{The period and the classical newform}

Zagier's parametrization \cite[\S5]{Zagier} is
\begin{equation}\label{eq:Eperiod}
 t_E=\frac{\eta_1^4\eta_4^2\eta_8^4}{\eta_2^{10}},
 \qquad
 \Phi_E=\frac{\eta_2^{10}}{\eta_1^4\eta_4^4}=F_E(t_E).
\end{equation}
The eta identities
\[
 1-8t_E=\frac{\eta_1^8\eta_4^4}{\eta_2^{12}},\qquad
 1-4t_E=\frac{\eta_1^4\eta_4^{14}}{\eta_2^{14}\eta_8^4}
\]
give, for $s=t_E^{1/3}$ and $Q=q^{1/3}$,
\begin{equation}\label{eq:EH}
 H_{E,j}=s^j\frac{\eta_2^4\eta_4^6}{\eta_8^4},
 \qquad
 H_{E,j}\frac{dQ}{Q}=s^{j-1}F_E(s^3)\,ds,
 \qquad j=1,2.
\end{equation}
Here $t_E$ has a simple zero at $\infty$ and a simple pole at $1/2$
on $X_0(8)$. The cubic cover has genus zero and eight cusps.
The orders of $H_{E,j}$ are $j$ and $3-j$ at the ramified cusps and
one at each of the other cusps. Thus these forms are a basis of
$S_3(\Gamma_E)$, where $\Gamma_E$ is the subgroup of
$\Gamma_0(8)\cap\Gamma_1(4)$ fixing $s$. In particular,
\begin{equation}\label{eq:Eintrinsic}
 u_E\!\left(\frac{p-1}{3}\right)
 \equiv[Q^p]H_{E,1}\pmod p
 \qquad(p>3,\ p\equiv1\pmod3)
\end{equation}
by Corollary~\ref{cor:cubic}.

The expansions of $H_{E,1}$ and $H_{E,2}$ occur, in the reverse
order, in \cite[\S7.4.3]{FHLRV}. The classical form proposed in
\cite[Table~2 and \S7.4]{FHLRV} and used by Hoffman, Long and
Verrill \cite[(7)]{HLV} is
\begin{equation}\label{eq:Enewform}
 h_E=f_1(12\tau)+6\sqrt2\,f_5(12\tau)
       +d\,f_7(12\tau)+6\sqrt2\,d\,f_{11}(12\tau),
\end{equation}
where
\begin{align*}
 f_1&=\frac{\eta_2^3\eta_3}{\eta_6\eta_1}P_2,
 & f_5&=\frac{\eta_1\eta_2^3\eta_3^3}{\eta_6},\\
 f_7&=\frac{\eta_6^3\eta_1}{\eta_2\eta_3}P_2,
 & f_{11}&=\frac{\eta_3\eta_1^3\eta_6^3}{\eta_2},
\end{align*}
and $P_2=1+12\sum_{n\geq1}(\sigma_1(3n)-3\sigma_1(n))q^n$
is the weight-two form denoted by $E_6$ in \cite{HLV}, with
$\sigma_1(n)=\sum_{e\mid n}e$.
The four components are supported in the residue classes
$1,5,7,11\pmod{12}$, respectively. In particular, $b_{E,p}\in\Z$.
The form $h_E$ is a normalized newform of weight three, level $432$,
character $\chi_{-4}$, and coefficient field $\Q(\sqrt2,d)$.
For an independent verification using $T_5$ and $T_7$, see
Appendix~\ref{app:Eeigen}. Fix a prime $\lambda\mid2$ of this field and let
$\rho_{h_E,2}$ be its associated representation, so that
\[
 \det\rho_{h_E,2}=\chi_{-4}\eps_2^2.
\]

\subsection{The geometric comparison and its characters}
\label{sec:Emodel}\label{sec:Ecomparison-section}

Consider the family
\begin{equation}\label{eq:E8}
 \mathcal E(T):\quad
 y^2+4xy+4T^2y=x^3+T^2x^2,
 \qquad T=a r_a^3-1.
\end{equation}
The auxiliary cover in \cite[Theorem~3]{HLV} has $a=4$.
Our period has $T=8t-1$ (\S\ref{sec:Eextraction}), so $a=8$ and
$r_8=s$ on the sequence cover. The relation
$r_4=\sqrt[3]2\,r_8$ introduces a cubic character when we pass
from one cover to the other.

Let $W_{\ell,a}$ denote the parabolic cohomology of this family and
$W_{\ell,a}^{(k)}$ the eigenspace on which the deck transformation
acts by $\zeta_3^k$. To make the subscript $j$ refer to $H_{E,j}$,
we incorporate the inverse character of
Proposition~\ref{prop:kummer-asd} in the notation and put
\begin{equation}\label{eq:Erealization}
 R_{a,j}=\bigl(W_{2,a}^{(3-j)}\bigr)^\vee,\qquad j=1,2.
\end{equation}
Recall the characters of $G_K$ from \eqref{eq:main-kummer-characters},
\begin{equation}\label{eq:Echaracters}
 \kappa_2(g)=\frac{g(\sqrt[3]2)}{\sqrt[3]2},\qquad
 \theta_d(g)=\frac{g(\sqrt d)}{\sqrt d}.
\end{equation}

\begin{theorem}[The Case E comparison]\label{thm:Ecomparison}
For $j=1,2$, after extending the coefficient field, we have
isomorphisms of $G_K$-representations
\begin{align}
 R_{4,j}&\simeq\rho_{h_E,2}|_{G_K}\otimes\theta_d\chi_{-4}^{j-1},
 \label{eq:Ecomp4}\\
 R_{8,j}&\simeq R_{4,j}\otimes\kappa_2^j.
 \label{eq:Ecomp8}
\end{align}
\end{theorem}

\begin{proof}
Write $\rho=\rho_{h_E,2}$. The degree-eight isogeny above
$T\mapsto(1-T)/(1+T)$ gives an operator $A$ on $W_{2,4}^\vee$
defined over $I$, with $A^2=-8$, which interchanges the deck
eigenspaces. We recall the construction in
Appendix~\ref{app:Eisogeny}. Fix an eigenspace $\Sigma_4$ of $A$.
By Theorem~\ref{thm:gaussian} there is a faithful
character $\xi_E$ of $\Gal(I(\sqrt[4]{12})/I)$ such that
\begin{equation}\label{eq:EoverI}
 \Sigma_4\simeq\rho|_{G_I}\otimes\xi_E.
\end{equation}

For the model $T=4r_4^3-1$ the radicand $12$ in
\eqref{eq:EoverI} replaces the $3$ in \cite[Theorem~3, arXiv
version~3]{HLV}. Indeed, at either prime of $I$ above $13$,
each eigenspace has trace $-13$, whereas $c_{13}=13$.
The quartic characters of $3$ and $12$ take values $1$ and $-1$,
respectively. Appendix~\ref{app:Etraces} gives the point count,
and Appendices~\ref{app:Eresidual} and~\ref{app:Elift} prove the
comparison over $I$.

We now pass to $K$. If $\mu$ is the eigenvalue of $A$ on $\Sigma_4$,
the projection $(1+\mu^{-1}A)/2$ is $G_J$-equivariant. It is injective
on each $R_{4,j}$, since $A$ exchanges the two deck eigenspaces.
Both $R_{4,j}$ and $\Sigma_4$ have dimension two, so the projection
identifies them over $J$. Choose $\gamma^2=2\sqrt3$ with $d=i\sqrt3$. Then
\[
 \gamma^4=12,\qquad
 \left(\frac{(1+i)\gamma}{2}\right)^2=d,
 \qquad \xi_E|_{G_J}=\theta_d|_{G_J}.
\]
The restriction of $\rho$ to $G_J$ is absolutely irreducible.
Indeed, a reducible restriction to a subgroup of index two would
force the trace to vanish on the other coset, since the two lines
would be exchanged. Apply this criterion first to $K/\Q$ using
$c_5=6\sqrt2$, and then to $J/K$ using $c_7=d$.

By Schur's lemma the line of $G_J$-intertwiners carries a character
of $G_K/G_J$. Thus the two possible descents differ by $\chi_{-4}$.
To distinguish them, take $\mathfrak p\mid7$ with $\zeta_3\mapsto2$.
For $T=0,\ldots,6$ the fibre traces are $1,-1,0,0,0,0,-1$,
respectively. The character sum \eqref{eq:Edecktrace} gives
\[
 \Tr R_{4,1}(\Fr_{\mathfrak p})=\zeta_3^2-\zeta_3=-d,\qquad
 \Tr R_{4,2}(\Fr_{\mathfrak p})=d.
\]
Since $\theta_d(\Fr_{\mathfrak p})=\chi_{-4}(7)=-1$, these values
give \eqref{eq:Ecomp4}. Finally $r_4=\sqrt[3]2\,r_8$.
Lemma~\ref{lem:kummer} gives the twist
$\kappa_2^{-(3-j)}=\kappa_2^j$ in \eqref{eq:Ecomp8}.
\end{proof}

\subsection{Arithmetic normalization and coefficient congruences}
\label{sec:Eextraction}

Theorem~\ref{thm:Ecomparison} identifies the deck summands of the
cover $T=8s^3-1$. We now relate the family $T=8t-1$ to the
period $F_E(t)$ and determine its twist relative to the split
Tate curve in Proposition~\ref{prop:kummer-asd}. The period
equation is insensitive to a constant quadratic twist. The two
tangents at the node over $t=0$ distinguish the twists.

Completing the square and putting $u=x+T^2$ gives
\begin{equation}\label{eq:Ecompleted}
 v=y+2x+2T^2,\qquad
 v^2=u\bigl(u^2+(4-2T^2)u+T^4\bigr).
\end{equation}
The $2$-isogeny with kernel generated by $(0,0)$ has coordinates
\[
 x'=u+4-2T^2+T^4/u,\qquad y'=v(1-T^4/u^2).
\]
After $X=x'/4$ and $Z=y'/8$, its target is
\begin{equation}\label{eq:ELegendre}
 Z^2=X(X-1)\bigl(X-(1-T^2)\bigr).
\end{equation}
For $T=8t-1$, the Legendre parameter is $16t(1-4t)$. The pulled-back
Picard--Fuchs equation is \eqref{eq:ODE-common} with
$(a,b,\lambda)=(12,32,4)$. Its normalized period is
\begin{equation}\label{eq:Ehypergeom}
 F_E(t)
 =\frac{1}{1-4t}\,{}_2F_1\!\left(
 \frac12,\frac12;1;\frac{16t^2}{(1-4t)^2}\right)
 ={}_2F_1\!\left(\frac12,\frac12;1;16t(1-4t)\right).
\end{equation}
Summing \eqref{eq:seqE} first over $n$ gives the first expression.
Substituting the Legendre parameter in the hypergeometric equation
and using uniqueness at $t=0$ gives the second.

\begin{lemma}\label{lem:Earithmetic-normalization}
For the modular realization of Proposition~\ref{prop:kummer-asd},
\begin{equation}\label{eq:Emodular-realization}
 R^{\mathrm{mod}}_{\ell,E}(j)
 \simeq(W_{\ell,8}^{(j)})^\vee\otimes\chi_{-4}|_{G_K},
 \qquad j=1,2.
\end{equation}
\end{lemma}
\begin{proof}
We apply \eqref{eq:Tate-test} before the cubic base change.
For the Weierstrass differential $du/(2v)$ in \eqref{eq:Ecompleted},
put $w=T^2$. Direct calculation gives
\[
 c_4/16=w^2-16w+16,\qquad
 c_6/64=-w^3-30w^2+96w-64.
\]
At $T=8t_E-1$ we have
\begin{equation}\label{eq:E-invariants}
 (c_4/16)\Phi_E^4=E_4,\qquad (c_6/64)\Phi_E^6=E_6.
\end{equation}
Indeed, \eqref{eq:cusp-order} gives a simple zero of $\Phi_E$ at
$1/2$, the only pole of $t_E$, and order zero at the other cusps.
The two products are therefore holomorphic of weights four and six
on $\Gamma_0(8)$ with trivial character. Its index is $12$, and
expansion of \eqref{eq:Eperiod} through degrees $4$ and $6$,
respectively, proves \eqref{eq:E-invariants}.

Multiplying the differential by $2i$ divides the invariants by
$16$ and $-64$, giving \eqref{eq:Tate-test}. The pair is thus
identified with the modular pair over $K(i)$. The nontrivial
automorphism over $K$ changes the sign of the differential, so the
descent character is $\chi_{-4}|_{G_K}$. One can see the same sign
on the fibre $v^2=u(u+1)^2$ at $t=0$. The two tangents at the node
are $v=\pm i(u+1)$, whereas the Tate fibre is split. Pullback to
the cubic cover, parabolic cohomology and duality now give
\eqref{eq:Emodular-realization}.
\end{proof}

We check the remaining hypotheses of Proposition~\ref{prop:kummer-asd}
for $\Gamma=\Gamma_0(8)$, $M=1$, $N=8$, and multiplier $\chi_{-4}$.
At $t=0,1/8,1/4,\infty$ the corresponding values of $T$ are
$-1,0,1,\infty$, and the fibres have types $I_1,I_8,I_1,I_2$,
respectively. These are precisely the singularities of the period
equation, and each has nontrivial unipotent monodromy. The two forms
in \eqref{eq:EH} are cuspidal and integral away from $3$. The
singular parameters remain distinct away from $2$, so the exceptional
set is $\{2,3\}$ and the Kummer field is $K$.

Let $p>3$ with $p\equiv1\pmod3$ and choose $\mathfrak p\mid p$.
For $H_{E,j}$, Proposition~\ref{prop:kummer-asd} uses the representation
\[
 R^{\mathrm{mod}}_{2,E}(3-j)
 \simeq R_{8,j}\otimes\chi_{-4}|_{G_K}
 \simeq \rho_{h_E,2}|_{G_K}\otimes
              \chi_{-4}^j\theta_d\kappa_2^j,
\]
by \eqref{eq:Emodular-realization} and Theorem~\ref{thm:Ecomparison}.
Thus the twist at the cusp contributes one further factor of
$\chi_{-4}$ to the trace and leaves the determinant unchanged.
The Frobenius polynomial is
\begin{equation}\label{eq:EASD-polynomial}
 Y^2-\chi_{-4}(p)^j\theta_d\kappa_2^j c_pY
       +\chi_{-4}(p)\kappa_2^{2j}p^2,
\end{equation}
where the Kummer characters are evaluated at $\Fr_{\mathfrak p}$.
In particular,
\begin{equation}\label{eq:EASD-first}
 [Q^p]H_{E,1}\equiv\chi_{-4}(p)\theta_d\kappa_2 c_p\pmod{p^2}
\end{equation}
in $K_{\mathfrak p}=\Q_p$. Put $n=(p-1)/3$. Reducing the character
values and using \eqref{eq:Eintrinsic} gives
\begin{equation}\label{eq:Echaracterformula}
 u_E(n)\equiv\chi_{-4}(p)2^n
          \left(\frac d{\mathfrak p}\right)c_p\pmod{\mathfrak p}.
\end{equation}
If $p\equiv1\pmod{12}$, then $c_p=b_{E,p}$ and
$(d/\mathfrak p)\equiv(-3)^{(p-1)/4}$. If
$p\equiv7\pmod{12}$, then $c_p=db_{E,p}$,
$\chi_{-4}(p)=-1$, and
$(d/\mathfrak p)d\equiv(-3)^{(p+1)/4}$.
Thus in both residue classes
\[
 u_E\!\left(\frac{p-1}{3}\right)
 \equiv2^{(p-1)/3}\varepsilon_E(p)b_{E,p}\pmod p.
\]
Both sides are rational integers, so this expression is independent of
$\mathfrak p$. This proves the E assertion of Theorem~\ref{thm:main}.

\section{The common Tate family and the C--F correspondences}
\label{sec:CFgeometry}

The parameters in A, C and F are three coordinates on the base of
the same rational elliptic surface. All three vanish at the same
cusp, but their poles lie at different cusps. Taking a cube root
thus gives three covers with just one branch point in common. In
C and F an involution interchanges the two branch points. An
isogeny above this involution splits the four-dimensional Galois
representation in each case.

\subsection{The common rational elliptic surface}

Consider the Tate normal form for an elliptic curve with a point $(0,0)$
of order six.
\begin{equation}\label{eq:tate6}
 E_z:\quad y^2+(1+z)xy+(z-z^2)y=x^3+(z-z^2)x^2,
 \qquad \omega_z=\frac{dx}{2y+(1+z)x+z-z^2}.
\end{equation}
Its discriminant is $z^6(z-1)^3(9z-1)$, with fibres of types
$I_6,I_3,I_1,I_2$ at $z=0,1,1/9,\infty$, respectively.
The recurrence coordinates are
\begin{equation}\label{eq:three-coordinates}
 t_A=\frac{1-9z}{8},\qquad
 t_C=\frac{1-9z}{9(1-z)},\qquad
 t_F=\frac{9z-1}{72z}.
\end{equation}
The cubic covers are branched at $z=1/9$ and, respectively, at
$\infty$, $1$, or $0$.

The involutions underlying the isogenies of
\S\S\ref{sec:Cqm}--\ref{sec:Fqm} are $z\mapsto1/(9z)$ in C and
$z\mapsto(1-9z)/(9-9z)$ in F. By \eqref{eq:three-coordinates},
\[
 t_C(z)t_C\!\left(\frac1{9z}\right)=\frac19,\qquad
 t_F(z)t_F\!\left(\frac{1-9z}{9-9z}\right)=\frac1{72}.
\]
If $r^3=u(z)$ and $u(z)u(\iota(z))=c$, the involution $\iota$
lifts by $r\mapsto\sqrt[3]c/r$. For a lift over $\Q$ we therefore
want $c$ to be a cube. Replacing $t_C,t_F$ by $3t_C,-3t_F$ makes
the products $1$ and $1/8$, respectively. The lifts in the
new cubic coordinate $r$ are therefore $r\mapsto1/r$ and
$r\mapsto1/(2r)$. In C we obtain
\begin{equation}\label{eq:Ccover}
 r^3=3t_C=\frac{1-9z}{3(1-z)},
 \qquad z=\frac{1-3r^3}{3(3-r^3)}.
\end{equation}
In F let $S_k$, for $k=24,72$, be the surface
\begin{equation}\label{eq:Fcover}
 z=\frac1{9+kv^3}.
\end{equation}
The coordinate $s$ on $S_{72}$ satisfies $t_F=-s^3$. The coordinate
$r$ on $S_{24}$ is related to it by $r=\sqrt[3]3\,s$.
Thus $r^3$ equals $(1-9z)/(3-3z)$ in C and $(1-9z)/(24z)$
in F. These are the rational models in \cite[Table~10]{FHLRV}.
For the lifts of the involutions and the associated isogenies
see also \cite[Tables~17--18]{FHLRV}. Li, Liu and Long
\cite[\S5.8]{LiLiuLong} discuss the exchange of character spaces
and potential automorphy for cyclic covers of $X_1(6)$.
The singular fibres of our covers are
\[
\begin{array}{c|cccc}
 &0&\infty&\text{first triple}&\text{second triple}\\ \hline
 C&I_3&I_9&3I_6\ (r^3=1/3)&3I_2\ (r^3=3)\\
 F,\ S_k&I_3&I_{18}&3I_2\ (v^3=-9/k)&3I_3\ (v^3=-8/k).
\end{array}
\]
Thus each has Euler number $36$, and its space $T_\ell$ has rank four.
The fibres remain distinct away from $2$ and $3$, and the resolved
surfaces have good reduction at all other primes.

We use integral Weierstrass equations for point counts and local
calculations. For C, put $v=r^3$ and make the substitution
$X=D^2x$, $Y=D^3y$, where $D=3(3-v)$. This gives
\begin{equation}\label{eq:Cglobal}
 Y^2+(10-6v)XY+24(1-3v)(3-v)Y
 =X^3+8(1-3v)X^2.
\end{equation}
For F the same substitution with $D_k=9+kv^3$ gives
\begin{equation}\label{eq:Fglobal}
 \begin{gathered}
 S_k:\quad Y^2+(D_k+1)XY+D_k(D_k-1)Y
 =X^3+(D_k-1)X^2,\\
 \Delta=D_k^2(D_k-1)^3(D_k-9).
 \end{gathered}
\end{equation}
Let $X_C$ and $X_C^{\rm seq}$ denote the smooth projective models of
the covers $r^3=3t_C$ and $s^3=t_C$, and retain $S_k$ for the smooth
projective models in F. With the conventions of
\S\ref{sec:geometry-common}, write
\[
 R_{C,\ell}^{\rm norm}=T_\ell(X_C)^\vee,\qquad
 R_{C,\ell}^{\rm seq}=T_\ell(X_C^{\rm seq})^\vee,\qquad
 R_{k,\ell}=T_\ell(S_k)^\vee.
\]
We suppress $\ell$ when it is fixed. In both cases the coordinate
$r$ used for the correspondence and the coordinate $s$ used for the
period satisfy $r=\sqrt[3]3\,s$. This is the source of the common
factor $3^{(p-1)/3}$ in Theorem~\ref{thm:main}.

\subsection{Modular periods and their arithmetic normalization}
\label{sec:CFperiods}

We begin by expressing the period in C in terms of the one in A.
The change of variable in \eqref{eq:three-coordinates} gives
\begin{equation}\label{eq:Cperiod}
 t_C=\frac{t_A}{1+t_A},\qquad
 \Phi_C=(1+t_A)\Phi_A=F_C(t_C),\qquad
 D_qt_C=t_C\Phi_C^2(1-t_C)(1-9t_C).
\end{equation}
The period identity follows by substituting
$F_C(T)=(1-T)^{-1}F_A(T/(1-T))$ in the Picard--Fuchs equations
and comparing the normalized solutions at $T=0$.
For F, the binomial transform \eqref{eq:seqF} gives
\begin{equation}\label{eq:AF-transform}
 F_F(T)=\frac1{1-8T}F_A\!\left(\frac{-T}{1-8T}\right).
\end{equation}
We use $t=-t_F$, whose Fourier expansion begins with $q$. Put
\[
 t=\frac{t_A}{1-8t_A}=\frac{\eta_2\eta_6^5}{\eta_1^5\eta_3},
 \qquad U=1+8t=\frac{\eta_2^4\eta_3^8}{\eta_1^8\eta_6^4},
 \qquad \Phi_F=\frac{\Phi_A}{U}
 =\frac{\eta_1^6\eta_6}{\eta_2^3\eta_3^2}.
\]
The eta identities follow from their cusp divisors and leading terms;
\eqref{eq:AF-transform} then gives
\begin{equation}\label{eq:Fperiod}
 F_F(-t)=\Phi_F,\qquad D_qt=t\Phi_F^2(1+8t)(1+9t).
\end{equation}
Both $t_C$ and $t$ are Hauptmoduln for $\Gamma_0(6)$ with leading
term $q$, and both periods have weight one and character $\chi_{-3}$.
Taking cube roots with leading term $Q=q^{1/3}$, define
\begin{equation}\label{eq:CFdifferentials}
 \begin{aligned}
 H_{C,j}(Q)\frac{dQ}{Q}&=s^{j-1}F_C(s^3)\,ds, &&s^3=t_C,\\
 H_{F,j}(Q)\frac{dQ}{Q}&=s^{j-1}F_F(-s^3)\,ds, &&s^3=t,
 \end{aligned}
 \qquad j=1,2.
\end{equation}
To identify these forms with the examples of
Fang, Hoffman, Linowitz, Rupinski and Verrill, write
$[a,b,c,d]_\eta=\eta_1^a\eta_2^b\eta_3^c\eta_6^d$.
Substitution in \eqref{eq:universal-H} gives
\[
 \begin{array}{c|cc}
     & H_{X,1}^3 & H_{X,2}^3\\ \hline
 C &[7,4,11,-4]_\eta &[11,-4,7,4]_\eta\\
 F &[-2,13,14,-7]_\eta &[-7,14,13,-2]_\eta .
 \end{array}
\]
For C one uses $1+t_A=\eta_2^5\eta_6/(\eta_1\eta_3^5)$,
as is seen by multiplying by $\Phi_A$ and checking the resulting
holomorphic weight-one identity through degree one.
The initial terms $Q^j$ fix the cube roots, so these are precisely
the pairs in \cite[Examples~3b and~4b, \S\S7.5.2 and~7.6.2]{FHLRV}.
Their coefficients and the changes of parameter are integral away
from $3$. Writing $H_{X,j}=\sum_n\beta_{X,j}(n)Q^n$, we have
$\beta_{X,j}(j)=1$ and support on $n\equiv j\pmod3$.

These period identities determine the complex local systems. The next
proposition fixes their arithmetic normalization, including the possible
constant twist.

\begin{proposition}\label{prop:CFnormalization}
Let $\mathcal E_C$ be \eqref{eq:Cglobal} with $v=3t_C$, and let
$\mathcal E_F$ be \eqref{eq:Fglobal} with $D=9+72t$.
Write $\omega_C,\omega_F$ for their Weierstrass invariant differentials.
Over $K=\Q(\sqrt{-3})$, these families realize the modular elliptic
local systems attached to $(t_C,\Phi_C)$ and $(t,\Phi_F)$ with the
split Tate normalization of \S\ref{sec:kummer-comparison}.
Relative to the differential $2\sqrt{-3}\,\omega_X$, their invariants are
\[
 \frac{E_4}{\Phi_X^4},\qquad -\frac{E_6}{\Phi_X^6},
 \qquad X=C,F,
\]
where $E_4,E_6$ are the normalized Eisenstein series.
Consequently, for $j=1,2$,
\[
 R^{\mathrm{mod}}_{C,\ell}(j)\simeq R_{C,\ell}^{\rm seq}(j),
 \qquad R^{\mathrm{mod}}_{F,\ell}(j)\simeq R_{72,\ell}(j)
 \quad\text{over }G_K.
\]
\end{proposition}
\begin{proof}
The invariants of \eqref{eq:tate6}, with $z=(1-8t_A)/9$, satisfy
\begin{equation}\label{eq:Tate-modular-invariants}
 c_4(E_z)\Phi_A^4=\frac{16}{729}E_4,
 \qquad c_6(E_z)\Phi_A^6=\frac{64}{19683}E_6.
\end{equation}
To verify these identities, note that $\Phi_A$ vanishes simply at the
unique pole of $t_A$ and is nonzero at the other cusps. The left-hand
sides are therefore holomorphic forms of weights four and six on
$\Gamma_0(6)$. The index is $12$, so checking through degrees $4$
and $6$ proves the identities. The invariant polynomials and verification
are recorded in Appendix~\ref{app:normalization}.

The coordinate scalings are $D=9/(1+t_A)$ in C and $D=9U$ in F.
They multiply $c_4,c_6$ by $D^4,D^6$ and the differential by $D^{-1}$.
Thus in both cases
\[
 c_4(\mathcal E_X)\Phi_X^4=144E_4,
 \qquad c_6(\mathcal E_X)\Phi_X^6=1728E_6.
\]
Multiplying the differential by $2\sqrt{-3}$ divides these
invariants by $144$ and $-1728$, giving \eqref{eq:Tate-test}.
Here the scaling factor already belongs to $K$. Thus both
arithmetic local systems have the split Tate normalization
over $K$, with no further twist. The isomorphisms are defined
on the base, so after cubic pullback they respect the deck action
and give the asserted identifications on parabolic cohomology.
\end{proof}

The remaining hypotheses of Proposition~\ref{prop:kummer-asd} can be
read from the four singular parameters:
\[
 \{0,1/9,1,\infty\}\quad(C),\qquad
 \{0,-1/8,-1/9,\infty\}\quad(F).
\]
These are exactly the singularities of the scalar period equations.
All local monodromies are nontrivial unipotents. The period vanishes
simply at the pole of the Hauptmodul. The Fourier orders of the
twisted forms are $j/3$ at the zero, $1-j/3$ at the pole and $1$
at each remaining cusp. On the cover the two ramified orders become
$j$ and $3-j$, and the six other orders are one. The multiplier is trivial on $\Gamma(6)$, and the
singular parameters remain distinct away from $2$ and $3$. Hence the
comparison applies with $M=1$, $N=6$, $\Sigma=\{2,3\}$ and field of
definition $K$, at every $p>3$ with $p\equiv1\pmod3$.

\subsection{The degree-three correspondence in Case C}
\label{sec:Cqm}

The point $2(0,0)=(z^2-z,z^2(1-z))$ has order three on $E_z$.
Its quotient gives the following isogeny.
\begin{proposition}\label{prop:Cisogeny}
Put $Z=1/(9z)$. Over $K$ there is a degree-three isogeny
$\mu_z:E_z\to E_Z$ satisfying
\begin{equation}\label{eq:Cisog}
 \mu_z^*\omega_Z=3z\sqrt{-3}\,\omega_z,
 \qquad \mu_z^c=-\mu_z,
 \qquad \mu_Z\mu_z=[-3],
\end{equation}
where $c$ is the nontrivial element of $\Gal(K/\Q)$.
\end{proposition}
\begin{proof}
V\'elu's formulas \cite{Velu} identify the quotient by $\langle2(0,0)\rangle$
with $E_Z$. The differential multiplier is $3z\sqrt{-3}$ under
the change of variables given in Appendix~\ref{app:isogenies}.
Conjugation negates this multiplier, and its product with the multiplier
at $Z$ is $-3$. The last two assertions follow because a homomorphism
of elliptic curves in characteristic zero is determined by its differential.
\end{proof}

The involution $z\mapsto1/(9z)$ lifts to $r\mapsto1/r$ on
\eqref{eq:Ccover}. Let $A$ be the resulting cohomological operator
and put $B=\delta-\delta^{-1}$, where $\delta$ is the cubic deck map.
Then
\begin{equation}\label{eq:Cqm}
 A^2=B^2=-3,\qquad AB=-BA,
 \qquad gAg^{-1}=\chi_{-3}(g)A,\qquad
 gBg^{-1}=\chi_{-3}(g)B.
\end{equation}
The dual isogeny gives $A^\dagger=-A$, and the identity
$\delta^\dagger=\delta^{-1}$ gives $B^\dagger=-B$.
The operator $C_C=AB/3$ is therefore Galois-equivariant and skew-adjoint,
with $C_C^2=-1$.

On the dual realization, the correspondence acts by $A^\vee$ and the
deck map by $(\delta^{-1})^\vee$. Thus the deck difference is
$-B^\vee$ and the product operator is $C_C^\vee$. The same relations hold. After adjoining $i$, let $W_+,W_-$ be its eigenspaces.
The operator $A$ exchanges them, so both have dimension two, and
Lemma~\ref{lem:det} gives
\begin{equation}\label{eq:Cdet}
 W_-\simeq W_+\otimes\chi_{-3},
 \qquad \det W_\pm=\chi_{-3}\eps_\ell^2.
\end{equation}
We identify this pair in \S\ref{sec:C}.

\subsection{The degree-six correspondence in Case F}
\label{sec:Fqm}

For F we quotient by the full cyclic subgroup generated by $(0,0)$.
Put
\begin{equation}\label{eq:Fiota}
 \iota(z)=\frac{1-9z}{9-9z}.
\end{equation}
\begin{proposition}\label{prop:Fisogeny}
Over $K$, the quotient by $\langle(0,0)\rangle$ is isomorphic to
$E_{\iota(z)}$. The resulting degree-six isogeny satisfies
\[
 \mu_z^*\omega_{\iota(z)}
 =\frac{3\sqrt{-3}}2(z-1)\,\omega_z,
 \qquad \mu_{\iota(z)}\mu_z=[-6].
\]
\end{proposition}
\begin{proof}
V\'elu's formulas give the differential multiplier
$u(z)=3\sqrt{-3}(z-1)/2$. The calculation of the invariants is given in
Appendix~\ref{app:isogenies}. Since $\iota^2=1$ and
$u(z)u(\iota(z))=-6$, the composite is $[-6]$.
\end{proof}

On $S_{24}$ the involution lifts to $r\mapsto1/(2r)$.
Let $J$ be the induced operator and again put $B=\delta-\delta^{-1}$.
As in C,
\begin{equation}\label{eq:Fqm}
 J^2=-6,\qquad B^2=-3,\qquad JB=-BJ,
 \qquad gJg^{-1}=\chi_{-3}(g)J,\qquad
 gBg^{-1}=\chi_{-3}(g)B.
\end{equation}
The product $C_F=JB/3$ is Galois-equivariant and skew-adjoint, with
$C_F^2=-2$. Its action on the holomorphic two-forms
$\Omega_0=dr\wedge\omega$ and $\Omega_1=r\Omega_0$, where $\omega$
is the invariant differential in \eqref{eq:Fglobal}, is
\begin{equation}\label{eq:Fmatrix}
 [C_F]_{\{\Omega_0,\Omega_1\}}
 =\begin{pmatrix}0&1\\-2&0\end{pmatrix}.
\end{equation}
The pullback calculation is included in Appendix~\ref{app:isogenies}.
On the dual realization we use $J^\vee$, $(\delta^{-1})^\vee$, and
$C_F^\vee$, as above. After adjoining $\sqrt{-2}$, the two eigenspaces
are exchanged by $B$. They have dimension two, differ by the twist
$\chi_{-3}$, and have determinant $\chi_{-3}\eps_\ell^2$ by
Lemma~\ref{lem:det}. The anticommuting operators $J,B$ provide the
quaternion multiplication used to prove modularity in
\S\ref{sec:Fidentification}.

\section{Case C and the newform of level \texorpdfstring{$243$}{243}}
\label{sec:C}

The classical partner proposed for Example~3b in
\cite[Table~3]{FHLRV} has level $243$ and $a_7=11$.
The trace $11$ also follows from a point count on $X_C$,
since the two constituents in \eqref{eq:Cdet} have equal traces
at primes split in $K$. We construct the proposed newform and
compare its representation with a constituent of the surface over
their common residual field. Livn\'e's criterion applies there.
On descending to $\Q$ the only ambiguity is the twist by
$\chi_{-3}$ that exchanges the constituents.

\subsection{The newform}

The form $h_C$ is constructed in $S_3(\Gamma_0(243),\chi_{-3})$ by
exact linear algebra on eta quotients. This space has dimension $45$
and Sturm bound $81$. The $96$ eta quotients obtained from the
transformation and positive cusp-order conditions span the space,
since their coefficient vectors through degree $81$ have rank $45$.
The simultaneous eigenspace
\[
 T_2=3i,\qquad T_7=11
\]
is one-dimensional over $\Q(i)$. Its normalized generator is
\begin{equation}\label{eq:Cexpansion}
 \begin{split}
 h_C={}&q+3iq^2-5q^4+6iq^5+11q^7-3iq^8-18q^{10}\\
      &\quad+12iq^{11}+5q^{13}+33iq^{14}-11q^{16}
           -18iq^{17}-19q^{19}+O(q^{20}).
 \end{split}
\end{equation}
The Hecke operators commute, so this line is Hecke-stable.
A newform of lower level giving the same eigenvalues at $2$ and $7$
would contribute at least the two independent forms $f(\tau)$
and $f(3\tau)$ to this eigenspace. Hence $h_C$ is new of level
$243$. Its twist by $\chi_{-3}$ has level dividing $243$, and
comparison through the same bound gives
\begin{equation}\label{eq:Cinnertwist}
 \overline h_C=h_C\otimes\chi_{-3}.
\end{equation}
For the explicit eta expression and the rank calculations, see
Appendices~\ref{app:Cnew} and~\ref{app:Ceta}. Computing $T_7$ through degree $81$
requires expansion through degree $567$.

\subsection{The Galois comparison}

\begin{theorem}[The Case C compatible system]\label{thm:Csystem}
For every auxiliary prime $\ell$,
\[
 (R_{C,\ell}^{\rm norm})^{\semisimple}
 \simeq\rho_{h_C,\lambda}\oplus\rho_{\overline h_C,\lambda},
\]
where $\lambda$ is a place of $\Q(i)$ above $\ell$, after extending
coefficient fields when necessary. The form $h_C$ has exact level
$243$, character $\chi_{-3}$, and
$\overline h_C=h_C\otimes\chi_{-3}$.
\end{theorem}
\begin{proof}
Work first over $E=\Q_2(i)$, with uniformizer $\varpi=1+i$.
Let $W$ be either constituent in \eqref{eq:Cdet}, and put
$\rho=\rho_{h_C,2}$. Both are unramified outside $2$ and $3$ and
have determinant $\chi_{-3}\eps_2^2$.

At primes split in $K$ the two constituents have equal trace.
We obtain their common trace by counting the fibres of
\eqref{eq:Cglobal}, subtracting the contributions of $H^0$, $H^4$
and the characteristic-zero N\'eron--Severi space, and dividing by two. The finite calculation in
Appendix~\ref{app:Cres} shows that the reductions of $W$ and $\rho$
modulo $\varpi$ have the same fixed field
\begin{equation}\label{eq:CM}
 M=\Q(\zeta_3,\sqrt[3]3),\qquad \Gal(M/\Q)\simeq S_3.
\end{equation}
The four traces that determine this field are
\begin{equation}\label{eq:Cresidualtraces}
\begin{array}{c|rrrr}
 p&7&13&19&31\\ \hline
 \Tr W(\Fr_p)=a_p(h_C)&11&5&-19&-13.
\end{array}
\end{equation}
Each odd trace gives a three-cycle modulo $\varpi$.
The trace at $19$ excludes the cyclic cubic field, and the traces
at $7,13$ fix the quadratic resolvent as $K$. Kummer theory leaves radicands
$2,3,6,12$, and the traces at $31,7,13$ exclude all but $3$.
Thus both residual representations are the standard absolutely
irreducible representation of $S_3$, and both become trivial on $G_M$.

On $G_M$ the residual traces vanish and both determinants are
$\eps_2^2$. By Livn\'e's criterion \cite[Theorem~4.3]{Livne},
in the global-field formulation of \cite[Theorem~10.1]{SW},
it suffices to compare traces at primes whose Frobenius elements
form a noncubic subset of the Galois group of the maximal elementary
abelian $2$-extension of $M$ unramified outside the set $S$ of
primes over $2,3$.

Concretely, $M$ has class number one and its group of $S$-units
modulo squares has dimension seven. The Galois group in question
is therefore $\F_2^7$. On this group $x_i^2=x_i$, so the functions
represented by homogeneous cubics have as a basis the squarefree
monomials of degrees one, two, and three. The noncubic condition
means that evaluation on the chosen Frobenius elements is injective
on this space. Appendix~\ref{app:Cprimes} lists $63$ prime ideals for which
the evaluation matrix has rank
\[
 7+\binom72+\binom73=63.
\]
Only fifteen surface counts are needed for these $63$ comparisons.
Each of the underlying rational primes splits completely in $M$.
Since both representations extend to $G_\Q$, their traces at all
the prime ideals above a given $p$ are the respective traces at $p$.
The counts give $\Tr W(\Fr_p)=a_p(h_C)$ at all fifteen primes.
See Appendices~\ref{app:Clivne} and~\ref{app:Cprimes} for the basis of
square classes, the character vectors, and the trace comparisons.
Livn\'e's theorem therefore gives
\begin{equation}\label{eq:CcomparisonM}
 (W|_{G_M})^{\semisimple}\simeq(\rho|_{G_M})^{\semisimple}.
\end{equation}

To descend, we first check that $\rho|_{G_M}$ is absolutely irreducible.
By Clifford theory \cite{Clifford}, a reducible restriction would
be either scalar or a sum of two distinct characters. In the latter
case $\rho$ would be induced from the index-two subgroup containing
$G_M$, namely $G_K$. Its traces at primes inert in $K$ would then
vanish, contrary to $a_5(h_C)=6i$. The scalar alternative is excluded
by the distinct Hodge--Tate weights $0,2$. Thus the restrictions in
\eqref{eq:CcomparisonM} are irreducible and isomorphic. By Schur's
lemma the line of $G_M$-intertwiners carries a character of
$\Gal(M/\Q)\simeq S_3$, so $W$ differs from $\rho$ by a twist by
$1$ or $\chi_{-3}$. Since the two geometric constituents also differ
by $\chi_{-3}$, their unordered pair is precisely the pair attached
to $h_C$ and $\overline h_C$.

This proves the assertion at $\ell=2$ and hence identifies the
Frobenius polynomials at all common good primes. Compatibility,
Chebotarev, and Brauer--Nesbitt give the result for every $\ell$.
\end{proof}

\subsection{The coefficient congruences}\label{sec:Ccongruence}

Over $K$, the degree-three correspondence exchanges the two deck
summands of $R_C^{\rm norm}$, so they are isomorphic. Theorem~\ref{thm:Csystem}
identifies their sum, after semisimplification, with two copies of
$\rho_{h_C,\lambda}|_{G_K}$. Comparing multiplicities of simple
constituents shows that each deck summand has semisimplification
$(\rho_{h_C,\lambda}|_{G_K})^{\semisimple}$.
The scaling $r=\sqrt[3]3\,s$ then gives
\[
 R_{C,\ell}^{\rm seq}(j)^{\semisimple}
 \simeq(\rho_{h_C,\lambda}|_{G_K}\otimes\kappa_3^{-j})^{\semisimple}
 \qquad(j=1,2).
\]
The coefficient comparison for $H_{C,j}$ uses the inverse label $3-j$.
By Proposition~\ref{prop:CFnormalization}, its Frobenius polynomial is
therefore
\begin{equation}\label{eq:CASD-polynomial}
 X^2-\kappa^j a_p(h_C)X+\kappa^{2j}p^2,
 \qquad \kappa=\kappa_3(\Fr_{\mathfrak p})\in\mu_3\subset\Z_p,
\end{equation}
for $p>3$, $p\equiv1\pmod3$, and a chosen prime $\mathfrak p\mid p$
of $K$. Proposition~\ref{prop:kummer-asd} now gives the Fourier
recurrences for C, with the hypotheses verified in
\S\ref{sec:CFperiods}.

\section{Case F and the newform of level \texorpdfstring{$486$}{486}}
\label{sec:Fidentification}

For Example~4b, Fang, Hoffman, Linowitz, Rupinski and Verrill
\cite[Table~4]{FHLRV} proposed a newform of level $486$. Here we
can prove modularity before determining the level. Quaternion
multiplication supplies two odd two-dimensional representations.
The reduction of $S_{24}$ at $2$ and $3$ shows that the levels of
the corresponding forms divide $2\cdot3^5$.
Within this range the trace at $7$ singles out one conjugate
pair and determines both the level and the coefficient field.

\subsection{Modularity of the two constituents}

Fix $\alpha^2=-2$ and extend scalars to split $C_F=JB/3$. The
projectors $e_\pm=(1\pm C_F/\alpha)/2$ on $R_{24,\ell}$ give
two-dimensional representations $V_\pm$ of $G_\Q$. By
\eqref{eq:Fqm} and Lemma~\ref{lem:det},
\[
 V_-\simeq V_+\otimes\chi_{-3},
 \qquad \det V_\pm=\chi_{-3}\eps_\ell^2.
\]
We apply the two-dimensional modularity theorem of Atkin, Li, Liu
and Long to $V_+$ on $S_{24}$, where the base involution lifts
over $\Q$. We pass to $S_{72}$ only when we return to the period.

Choose first an auxiliary prime $\ell>7$. Good reduction makes
$R_{24,\ell}$ crystalline at $\ell$, and its Hodge--Tate weights
are $0,0,2,2$ since divisor classes account for all of $H^{1,1}$.
The two direct summands are crystalline and have the same weights,
as they differ by a finite character. Each thus has weights $0,2$.
They are odd by the determinant formula and unramified outside
$2,3,\ell$. At good primes $p\ne\ell$ the Frobenius eigenvalues are
algebraic numbers of complex absolute value $p$ by purity.
Applying \cite[Corollary~4.1.3]{ALLL} to $V_\pm^\vee$, of weights
$0,-2$, gives absolute irreducibility. On choosing a stable lattice
in $V_+$, we may now apply \cite[Theorem~2.1.4]{ALLL} with $r=2$,
since $2\le\ell-2$ and $\ell+1\nmid4$. The weights and determinant
give a weight-three newform $g$ of character $\chi_{-3}$. The other
summand corresponds to the newform $g'$ associated with the twist by
$\chi_{-3}$.

At almost all primes the characteristic polynomials of $R_{24,\ell}$
are rational and independent of $\ell$. Indeed, one removes the
factor of the geometric N\'eron--Severi space from that of $H^2$.
Compatibility, Chebotarev density and Brauer--Nesbitt therefore give,
for every $\ell$ and compatible coefficient embeddings,
\begin{equation}\label{eq:Funspecified}
 R_{24,\ell}^{\semisimple}
 \simeq\rho_{g,\lambda}\oplus\rho_{g',\lambda}.
\end{equation}
Both representations on the right are absolutely irreducible. Thus
each two-dimensional summand cut out by $e_\pm$ is itself irreducible.
In particular \eqref{eq:Funspecified} holds before semisimplification,
so we can use the local monodromy of the surface to compute the
conductors of the modular representations.

For the conductor at $3$ we shall use the member at $\ell=5$.
Since $C_F$ acts on $R_{24,5}$ over $\Q_5$, the projectors
$e_\pm$ are defined over $\Q_5(\alpha)$, the unramified quadratic
extension of $\Q_5$. Thus each modular summand admits a realization
over a field with residue field $\F_{25}$. This local observation
suffices for the conductor bound. We determine the global
coefficient field in \S\ref{sec:Fhecke}.
\subsection{The local conductor bounds}
\label{sec:Fconductor2}\label{sec:Fconductor3}

For each prime we may now compute the conductor using any member of
the system of different residue characteristic. Good reduction and
local--global compatibility \cite[Theorem~(A)]{Carayol} leave only
$2$ and $3$.

\begin{proposition}\label{prop:Fconductor2}
For $\ell\ne2$, inertia at $2$ acts tamely and unipotently on
$R_{24,\ell}$. Its monodromy operator satisfies $N^2=0$ and
$\rank N=2$. The conductor exponent at $2$ is $1$ on each summand
of \eqref{eq:Funspecified}.
\end{proposition}
\begin{proof}
After a finite unramified extension of $\Z_2$, a blowup of the base
and resolution of the horizontal multiplicative fibres give a strictly
semistable model with two components. A rational elliptic surface with
fibres $4I_3$ and an elliptic K3 surface with fibres $3I_2+I_{18}$
meet along
\begin{equation}\label{eq:Fdouble}
 E_0:\qquad y^2+y=x^3.
\end{equation}
The charts and resolutions are given in Appendix~\ref{sup:F2}.

Both components have vanishing $H^1$ and $H^3$. In the weight spectral
sequence \cite[Satz~2.10]{RZ} the two extreme graded pieces of $H^2$
are therefore $H^1(E_0)(-1)$ and $H^1(E_0)$. Monodromy identifies
them up to a Tate twist. Each has dimension two, giving $N^2=0$ and
$\rank N=2$. Strict semistability makes inertia tame and unipotent.
Its action on the characteristic-zero N\'eron--Severi space is also
finite, hence trivial. The conductor exponent of the primitive part
is thus $2$. Its two summands differ by $\chi_{-3}$, unramified at
$2$, so they contribute equally.
\end{proof}

Since the character is unramified at $2$ and the conductor
exponent is one, the local newform relation gives
$a_2(g)^2=\chi_{-3}(2)\,2=-2$. The unramified twist by
$\chi_{-3}$ changes the sign of $a_2$, so $g$ and $g'$ are
distinct and $\Q(\alpha)\subseteq\Q(g)$.

\begin{proposition}\label{prop:Fconductor3}
The conductor exponent of $\rho_g$ at $3$ is at most $5$. In particular,
the level of $g$ divides $486=2\cdot3^5$.
\end{proposition}
\begin{proof}
At the auxiliary prime $5$, the image of wild inertia at $3$ embeds
in $\SL_2(\F_{25})$. Since $3$ divides the
order of this group only once, a nontrivial wild image has two
distinct eigenlines. The Weil group either preserves them or
exchanges them. In Appendix~\ref{sup:F3} we use this dichotomy to
bound the conductor by $4$ in the first case and by $5$ in the second.
Trivial wild inertia gives a bound of $2$. The assertion on the level
now follows from Proposition~\ref{prop:Fconductor2} and local--global
compatibility \cite[Theorem~(A)]{Carayol}.
\end{proof}

\subsection{The Hecke eigensystem and the compatible system}
\label{sec:Fhecke}

A point count at $7$ determines the eigenvalue of $T_7$. We have
$\#S_{24}(\F_7)=183$, and Frobenius has trace $21\cdot7$ on the
divisor classes (Appendix~\ref{sup:F}). Hence
\[
 \Tr R_{24}(\Fr_7)=183-1-7^2-21\cdot7=-14.
\]
Since $7$ splits in $K$, the two constituents have equal trace,
so
\begin{equation}\label{eq:Fa7}
 a_7(g)=-7.
\end{equation}
A Manin-symbol calculation gives
\begin{equation}\label{eq:Fheckebounds}
 \begin{array}{c|ccc}
 N&162&243&486\\ \hline
 \dim\ker\!\left(T_7+7\mid S_3(\Gamma_0(N),\chi_{-3})\right)
 &0&0&\le2.
 \end{array}
\end{equation}
After the two-term relations are eliminated, the three-term relations
and the equation $T_7=-7$ give integer matrices with $162,162,486$
columns and ranks $162,162,484$ modulo $1009$. These ranks are lower
bounds in characteristic zero, which gives \eqref{eq:Fheckebounds} by
the integration pairing. The matrices and certificates are described
in Appendix~\ref{app:Fmanin}.

Every proper divisor of $486$ divides $162$ or $243$. The
inclusions of forms of lower level commute with $T_7$, so
\eqref{eq:Fheckebounds} forces the level of $g$ and $g'$ to be
$486$. The two forms span the entire $T_7=-7$ eigenspace.
Every conjugate of $g$ belongs to this space, since its character
and its eigenvalue at $7$ are rational. Distinct normalized
newforms are linearly independent. Thus $[\Q(g):\Q]\le2$, and
$a_2(g)^2=-2$ gives
\[
 \Q(g)=\Q(\sqrt{-2}),\qquad \overline g=g'=g\otimes\chi_{-3}.
\]
On this eigenspace $T_5=-3U_2$, $T_{11}=3U_2$ and $T_{13}=5$
by Appendix~\ref{app:Fmanin}. Let $h_F$ be the member of the pair
with $a_2(h_F)=-\alpha$. Its expansion begins
\[
 \begin{split}
 h_F={}&q-\alpha q^2-2q^4+3\alpha q^5-7q^7+2\alpha q^8\\
       &\quad+6q^{10}-3\alpha q^{11}+5q^{13}+O(q^{14}).
 \end{split}
\]

\begin{theorem}[The Case F compatible system]\label{thm:Fsystem}
Let $\kappa_3$ be the cubic Kummer character of $G_K$ associated with
$\sqrt[3]3$. After extending coefficient fields when necessary,
\begin{align}
 R_{24,\ell}^{\semisimple}
 &\simeq\rho_{h_F,\lambda}\oplus\rho_{\overline h_F,\lambda},
 \label{eq:Fsystemnorm}\\
 R_{72,\ell}^{\semisimple}
 &\simeq\rho_{h_F,\lambda}\otimes
          \Ind_{G_K}^{G_\Q}\kappa_3.
 \label{eq:Fsystemoriginal}
\end{align}
The form $h_F$ has exact level $486$, coefficient field $\Q(\sqrt{-2})$
and nebentypus $\chi_{-3}$, with
$\overline h_F=h_F\otimes\chi_{-3}$. Each constituent of the
normalized system has determinant $\chi_{-3}\eps_\ell^2$.
\end{theorem}
\begin{proof}
The preceding identification proves \eqref{eq:Fsystemnorm}.
Over $K$, the correspondence $J$ exchanges the two deck summands of
$R_{24,\ell}$. They are therefore isomorphic. The two newform
representations also become isomorphic over $K$, since the twisting
character is trivial there. Comparing multiplicities of simple
constituents in \eqref{eq:Fsystemnorm} on $G_K$ identifies each deck
summand up to semisimplification.

The scaling $r=\sqrt[3]3\,s$ identifies $S_{72}$ with $S_{24}$ over
the Kummer extension. Lemma~\ref{lem:kummer} gives
\begin{equation}\label{eq:Fdeck-system}
 R_{72,\ell}(j)^{\semisimple}
 \simeq(\rho_{h_F,\lambda}|_{G_K}\otimes\kappa_3^{-j})^{\semisimple},
 \qquad j=1,2.
\end{equation}
The nontrivial element of $\Gal(K/\Q)$ exchanges the two summands.
Inducing either summand and applying the projection formula proves
\eqref{eq:Fsystemoriginal}.
\end{proof}

\subsection{The coefficient congruences}\label{sec:Fcongruence}

In the parameter $t=-t_F$ the period is $F_F(-t)=\Phi_F$ by
\eqref{eq:Fperiod}. Proposition~\ref{prop:CFnormalization} identifies
the arithmetic modular system over $K$ with that of $S_{72}$.
By \eqref{eq:Fdeck-system} the inverse deck summand for $H_{F,j}$
has the Frobenius polynomial
\begin{equation}\label{eq:FASD-polynomial}
 X^2-\kappa^j a_p(h_F)X+\kappa^{2j}p^2,
 \qquad j=1,2,
\end{equation}
where $p>3$, $p\equiv1\pmod3$ and
$\kappa=\kappa_3(\Fr_{\mathfrak p})$ for $\mathfrak p\mid p$ in $K$.
The hypotheses checked in \S\ref{sec:CFperiods} therefore give
the two Fourier recurrences by Proposition~\ref{prop:kummer-asd}.

\section{The two coefficient recurrences}\label{sec:conclusion}

Write $H_{X,j}(Q)=\sum_{n\ge1}\beta_{X,j}(n)Q^n$ for the
forms of \eqref{eq:universal-H}. In A we take $Q$ to be the
parameter $q$ of \eqref{eq:Au}. In B and F we used the periods
$F_B(-T)$ and $F_F(-t)$, respectively.
With these conventions the two expansions of our differential are
\[
 \sum_{n\ge1}\beta_{X,j}(n)Q^n\frac{dQ}{Q}
 =
 \sum_{k\ge0}\sigma_X^k u_X(k)s^{3k+j}\frac{ds}{s},
 \qquad
 \sigma_X=\begin{cases}-1,&X=B,F,\\ 1,&X=A,C,D,E.\end{cases}
\]
We first collect the congruences proved for the coefficients on
the left. The two constants $\mathcal A_{X,j}$ and $\mathcal B_{X,j}$
are those of \eqref{eq:primepower-polynomials}.

\begin{corollary}[Fourier prime-power congruences]
\label{cor:fourier-primepowers}
Let $p>3$ be a prime with $p\equiv1\pmod3$ and fix a prime
$\mathfrak p\mid p$ of $K$. For each of the six sequences and
$j=1,2$ we have
\begin{equation}\label{eq:primepowers-fourier}
 \beta_{X,j}(mp^r)
 -\mathcal A_{X,j}\beta_{X,j}(mp^{r-1})
 +\mathcal B_{X,j}\beta_{X,j}(mp^{r-2})
 \equiv0\pmod{p^{2r}}
\end{equation}
for $m,r\geq1$, $p\nmid m$, with a nonintegral or nonpositive index
interpreted as zero. In A and B the left side is zero.
\end{corollary}

\begin{proof}
In A and B the Hecke recurrences are exact, since multiplication
by $p$ preserves the two residue classes modulo $3$ in the
eigenforms of \S\ref{sec:AB}. In D the assertion follows from the
Li--Long--Yang congruences of \S\ref{sec:D}.

For C, E, and F, Proposition~\ref{prop:kummer-asd} gives the
recurrence modulo $p^{2r}$ with the polynomial of the inverse
deck component. These are precisely the polynomials
\eqref{eq:CASD-polynomial}, \eqref{eq:EASD-polynomial} and
\eqref{eq:FASD-polynomial}. Their coefficients agree with
\eqref{eq:primepower-polynomials}.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:primepowers} and~\ref{thm:main}]
In each case $s(Q)$ is $p$-integral with $s'(0)=1$, and
$\mathcal A_{X,j}\in\Z_p$, $\mathcal B_{X,j}\in p^2\Z_p^\times$.
Reducing \eqref{eq:primepowers-fourier} modulo $p^r$ and applying
Proposition~\ref{prop:beukers} gives the same congruence for the
coefficients of $ds/s$ in the expansion above. In B and F the sign
$(-1)^{(n-j)/3}$ is constant along each chain $m,mp,mp^2,\ldots$
in the support, since $p\equiv1\pmod6$. Cancelling this sign gives
\eqref{eq:primepowers-sequences} in both cases.

For $m=j$ and $r=1$ the last term vanishes
and $B_{X,j}(j)=1$. Thus
\[
 u_X\!\left(\frac{j(p-1)}3\right)\equiv\mathcal A_{X,j}\pmod p.
\]
For $j=1$, the reductions of $\kappa_c$ in Lemma~\ref{lem:kummer}
and the quadratic character calculation in \S\ref{sec:Eextraction}
give Theorem~\ref{thm:main}. Comparing the two values of $j$ gives
\eqref{eq:second-main} directly, even when both terms vanish.
\end{proof}

\subsection*{Recovering the integer coefficient}
The data for Case C at $7$ in \cite[\S7.5.2]{FHLRV} illustrate
what the cubic character tells us. The two residues there are
$36$ and $2$ modulo $49$. In our notation the first is
$\beta_{C,1}(7)=-19/9\equiv36\pmod{49}$, and
\eqref{eq:primepowers-fourier} gives
\[
 36\equiv\kappa_3 a_7(h_C)\pmod{49}.
\]
Of the two primitive cube roots $18$ and $30$ modulo $49$, only
$30$ reduces to $3^2$ modulo $7$. Thus
$a_7(h_C)\equiv36/30\equiv11\pmod{49}$, and the weight-three
bound $|a_7(h_C)|\le 14$ forces $a_7(h_C)=11$. The other residue
is $30^2\cdot11\equiv2\pmod{49}$, as predicted for $H_{C,2}$.

\Needspace{16\baselineskip}
For all six sequences write $\mathcal A_{X,j}=\nu_{X,j}a_{X,p}$ as
in the following table. In E put $\delta_p=1$ for $p\equiv1\pmod{12}$
and $\delta_p=d$ for $p\equiv7\pmod{12}$, so that $c_p=\delta_p b_{E,p}$.
\[
 \begin{array}{c c c}
 \toprule
 X&a_{X,p}&\nu_{X,j}\\
 \midrule
 A&a_p(g_A)&1\\
 B&b_{B,p}&1\\
 C&a_p(h_C)&\kappa_3^j\\
 D&a_p(h_D)&1\\
 E&b_{E,p}&\chi_{-4}(p)^j\theta_d\kappa_2^j\delta_p\\
 F&a_p(h_F)&\kappa_3^j\\
 \bottomrule
 \end{array}
\]
Since $\beta_{X,j}(j)=1$ and $\nu_{X,j}$ is a $p$-adic unit,
\eqref{eq:primepowers-fourier} at $m=j$, $r=1$ gives
\[
 a_{X,p}\equiv\nu_{X,j}^{-1}\beta_{X,j}(jp)\pmod{p^2}.
\]
By the weight-three bound, $|a_{X,p}|\le2p$. In B we use
$b_{B,p}=a_p(g_B)$, and in E we use $|\delta_p|\ge1$.
For a related example in weight four see \cite[\S6.5]{KSl}.
Here $p\ge7$, so the interval $[-2p,2p]$ has length strictly less
than $p^2$. The least absolute residue of
$\nu_{X,j}^{-1}\beta_{X,j}(jp)$ modulo $p^2$ is therefore
$a_{X,p}$ itself.

\Needspace{14\baselineskip}
\section*{Computational material}
The verification archive on Zenodo~\cite{verification} contains the programs used
to verify the finite calculations in
Appendices~\ref{sup:congruence-data}--\ref{sup:F}, together with
the integer matrices and minors used in Appendix~\ref{app:Fmanin}.
Its guide distinguishes the calculations used in the proofs from
numerical tests, including the character sums of
Appendix~\ref{app:direct} and the prime-power congruences at $7$
through $r=4$.

\Needspace{10\baselineskip}
\section*{Acknowledgments}
In completing this work, the author made extensive use of
OpenAI's ChatGPT in developing and checking proofs, writing
the computational verification programs and revising the
exposition. The author takes full responsibility for the
contents of the paper.

\clearpage
\appendix

\section{Modular calculations in Cases A, B, and D}
\label{sup:congruence-data}

We give the cusp orders for A, construct the newform in B from
Eisenstein series and compare the two models of the Ap\'ery surface
in D.

\subsection{Cusp orders in Case A}\label{app:Aorders}

Applying the eta-quotient order formula to the three functions in
\eqref{eq:Au} and \eqref{eq:Af12} gives the following table.
\begin{center}
\begin{tabular}{c r r r r r r}
\toprule
Denominator&1&2&3&6&9&18\\ \midrule
$s_A$&0&0&0&0&$-1$&1\\
$f_{A,1}$&1&1&1&1&2&1\\
$f_{A,2}$&1&1&1&1&1&2\\ \bottomrule
\end{tabular}
\end{center}
Thus the two forms are cuspidal. The only pole of $s_A$ is simple,
at the unique cusp of denominator $9$, so $s_A$ is a Hauptmodul.
To verify \eqref{eq:AU2} through degree $9$ one expands the two
eta quotients through degree $18$ before applying $U_2$.

\subsection{The level-\texorpdfstring{$9$}{9} newform in Case B}\label{app:Borders}
Let $\epsilon=\epsilon_B$ and $a=\epsilon(2)=(1+\sqrt{-3})/2$.
The valence formula gives total order $3$ in weight three on
$\Gamma_0(9)$. The cusps $\infty$ and $0$ each contribute at least
one to the order of a cusp form with character $\epsilon$. The
positive parabolic generators at $1/3$ and $2/3$ have lower-right
entries $4$ and $7$, so the respective orders are at least $1/3$
and $2/3$. Thus the first coefficient determines a cusp form.

We construct a nonzero form in this space. With $Q=e^{2\pi iz}$, set
\[
 \begin{aligned}
 W(z)&=\frac{1+a}{3}+
       \sum_{n\ge1}\Bigl(\sum_{d\mid n}\epsilon(d)\Bigr)Q^n,\\
 P(z)&=W(z)\frac{3E_2(3z)-E_2(z)}2,\qquad
 E_2(z)=1-24\sum_{n\ge1}\sigma_1(n)Q^n .
 \end{aligned}
\]
The weight-one Eisenstein series $W$ has constant term
$L(0,\epsilon)/2=-\sum_{r=1}^9r\epsilon(r)/18=(1+a)/3$.
The second factor in $P$ has weight two on $\Gamma_0(3)$, so
$P\in M_3(\Gamma_0(9),\epsilon)$. Since $\epsilon$ has conductor
$9$, the only pairs of primitive characters giving Eisenstein series
in this space are $(1,\epsilon)$ and $(\epsilon,1)$. Their
$T_2$-eigenvalues are $1+4a$ and $a+4$, respectively
\cite[Ch.~5]{Stein}. Hence
\[
 h_B=\frac{(T_2-1-4a)(T_2-a-4)P}{36(a-2)}
\]
is cuspidal. The first coefficient of the numerator is $36(a-2)$
by the formula
\[
 [Q^n]T_2P=[Q^{2n}]P+4a[Q^{n/2}]P,
\]
with a nonintegral index interpreted as zero. We have therefore
obtained the unique normalized eigenform. It is new since $\epsilon$
is primitive, and its coefficient field is $\Q(a)$ since all
coefficients lie in this field and $a_2(h_B)=-1-a$.

Expanding $P$ through degree $108$ gives $h_B$ through degree $27$.
For each $1\le n\le27$ we multiply the resulting coefficient by
$\xi(n)$ and compare it with the coefficient of
$f_{B,1}+\sqrt{-3}\,f_{B,2}$ in \eqref{eq:Btwistidentity}. The program
\texttt{bproof.py} verifies all these equalities in
$\Q[a]/(a^2-a+1)$.

\subsection{The Ap\'ery surface and its Galois realization}\label{app:Dmap}

The reciprocal relation between the two Hauptmoduln in \S\ref{sec:D}
reverses the deck characters. We give the map on the elliptic
surfaces to make the arithmetic identification explicit.

Write
\begin{equation}\label{eq:Dsurface}
 \mathcal E_t:\quad
 y^2+(1+t)xy+ty=x^3+tx^2,
 \qquad
 \omega_t=\frac{dx}{2y+(1+t)x+t}.
\end{equation}
The discriminant is $t^5(1-11t-t^2)$. After the base change
$t=s^3$ the fibres at $0,\infty$ have type $I_{15}$, and the
remaining six singular fibres have type $I_1$. Write $R_{D,\ell}$
for the dual transcendental realization of the smooth projective
model, as in \S\ref{sec:geometry-common}. The holomorphic two-forms have basis
\[
 \Omega_1=ds\wedge\omega_{s^3},
 \qquad
 \Omega_2=s\,ds\wedge\omega_{s^3}.
\]
The surface used by Li--Long--Yang has equation
\[
 y_L^2+(1-r^3)x_Ly_L-r^3y_L=x_L^3-r^3x_L^2.
\]
Direct substitution gives a birational map $\phi$ over $\Q$ and
the indicated pullback of the relative differential,
\begin{equation}\label{eq:Dmap}
 r=s^{-1},\qquad
 x_L=\frac{x+s^3}{s^6},\qquad
 y_L=\frac{y+x+s^3}{s^9},
 \qquad
 \phi^*\omega_L=s^3\omega_{s^3}.
\end{equation}
In particular
\[
 \phi^*(dr\wedge\omega_L)=-\Omega_2,
 \qquad
 \phi^*(r\,dr\wedge\omega_L)=-\Omega_1.
\]
The same fibre-coordinate formulas with new base coordinate $-1/s$
give a rational self-map $\mathcal A$ of the original model, with
\[
 \mathcal A^*\Omega_1=\Omega_2,\qquad
 \mathcal A^*\Omega_2=-\Omega_1,\qquad
 \mathcal A\delta=\delta^{-1}\mathcal A.
\]
Thus $\mathcal A$ exchanges the two deck summands.

The comparison for the explicit surface at $\ell=2$ is
\cite[Theorem 6.3]{LLY}, with the newforms of
\cite[Theorem 1.2(2)]{LLY}. By \eqref{eq:Dmap} it applies to our
model over $\Q$. Equality of Frobenius polynomials at almost all
primes, compatibility, and the Chebotarev and Brauer--Nesbitt
theorems then give, in the dual convention of \S\ref{sec:geometry-common} and after
extending coefficients,
\[
 R_{D,\ell}^{\semisimple}\simeq
 \rho_{h_D,\lambda}\oplus\rho_{\overline h_D,\lambda}.
\]
Since $\overline h_D=h_D\otimes\chi_{-3}$, the two representations
on the right become isomorphic over $K=\Q(\zeta_3)$. On the left
the two deck summands are isomorphic over $K$ by $\mathcal A$.
Comparing multiplicities of simple constituents gives
\begin{equation}\label{eq:Dsystem}
 R_{D,\ell}(1)^{\semisimple}
 \simeq R_{D,\ell}(2)^{\semisimple}
 \simeq \bigl(\rho_{h_D,\lambda}|_{G_K}\bigr)^{\semisimple}.
\end{equation}
At each prime of $K$ over $p\equiv1\pmod3$, $p>3$, $p\ne\ell$,
the common Frobenius polynomial is $X^2-a_p(h_D)X+p^2$.

\section{The level-\texorpdfstring{$243$}{243} newform and the Livn\'e comparison}
\label{sup:C-common}\label{app:Cdata}

We give the changes of coordinates used in \S\ref{sec:CFgeometry}
and the calculations behind Theorem~\ref{thm:Csystem}. The comparison
over $M=\Q(\zeta_3,\sqrt[3]3)$ uses $63$ prime ideals, but only
fifteen rational primes. The last subsection lists the ideals and the
corresponding point counts.

\subsection{Integral models and arithmetic normalization}\label{app:normalization}

Completing the square in the Case C integral model with
$V=2Y+(10-6v)X+24(1-3v)(3-v)$ gives $V^2=f_C(X,v)$, where
\begin{equation}\label{eq:Cf}
 \begin{split}
 f_C(X,v)=4&(X+9v^2-30v+9)\\[-2pt]
 &\cdot
 (X^2-24Xv+24X+144v^2-480v+144).
 \end{split}
\end{equation}

The invariants of the Tate model \eqref{eq:tate6} are
\[
 \begin{aligned}
 c_4(E_z)&=9z^4-12z^3+30z^2-12z+1,\\
 c_6(E_z)&=27z^6-54z^5-135z^4+180z^3-99z^2+18z-1.
 \end{aligned}
\]
With $z=(1-8t_A)/9$, they satisfy
\begin{equation}
 c_4(E_z)\Phi_A^4=\frac{16}{729}E_4,
 \qquad
 c_6(E_z)\Phi_A^6=\frac{64}{19683}E_6.
\end{equation}
Here is a finite verification of these identities.  The eta-quotient
criterion shows that $\Phi_A$ vanishes simply at the cusp of
denominator $3$ and is nonzero at the other three cusps.  The same
cusp is the unique, simple pole of $t_A$.  Since the displayed
invariants have degrees four and six in $z$, respectively, their
products with $\Phi_A^4$ and $\Phi_A^6$ are holomorphic modular
forms on $\Gamma_0(6)$ of weights four and six and trivial character.
The index is $[\SL_2(\Z):\Gamma_0(6)]=12$, so the respective
coefficient bounds are $4$ and $6$.  Expanding the eta quotients
through these degrees gives \eqref{eq:Tate-modular-invariants}.

In the C model the coordinate scaling is
$D=9/(1+t_A)$, and in the F model it is $D=9U$.
The change $X=D^2x$, $Y=D^3y$ multiplies $c_4,c_6$ by $D^4,D^6$
and the invariant differential by $D^{-1}$.  Using
\eqref{eq:Cperiod} and \eqref{eq:Fperiod}, we obtain in both cases
\[
 c_4(\mathcal E_X)\Phi_X^4=144E_4,
 \qquad
 c_6(\mathcal E_X)\Phi_X^6=1728E_6.
\]
Multiplication of an invariant differential by a scalar $\lambda$
divides its invariants by $\lambda^4$ and $\lambda^6$.  Taking
$\lambda=2\sqrt{-3}$ therefore gives the invariants in Proposition~\ref{prop:CFnormalization}.
They are exactly those of the split Tate curve with differential
$\Phi_X\omega_{\mathrm{can}}$, where
$\omega_{\mathrm{can}}$ is its canonical invariant differential.
In short Weierstrass form the pair of invariants determines the curve
with its differential. As in Proposition~\ref{prop:CFnormalization}, the identification
over $K$ is compatible with cubic pullback and the deck action.

The normalization can also be read at the recurrence cusp.  In either
integral model, completing the square where the parameter vanishes gives
\[
 W^2=4(X+9)(X+12)^2.
\]
The differential $dX/W$ has residue
$\pm(2\sqrt{-3})^{-1}$ at the node; thus
$2\sqrt{-3}\,\omega_X$ has the unit residue of the Tate differential.

\subsection{The degree-three and degree-six isogenies}\label{app:isogenies}

For the degree-three quotient, put
$Q=2(0,0)=(z^2-z,z^2(1-z))$ and $Z=1/(9z)$.
Quotienting $E_z$ by the subgroup generated by $Q$ gives, by
V\'elu's formulas \cite{Velu}, a curve isomorphic to $E_Z$.
More precisely, an isomorphism from $E_Z$ to the quotient is
\[
 X=u^2x+r_0,\qquad
 Y=u^3y+u^2s_0x+w_0,
\]
where
\[
 u=3z\sqrt{-3},\qquad
 r_0=-2z(z+1),
\]
and
\[
 s_0=
 \frac{\sqrt{-3}(9z+1)-3(z+1)}6,\qquad
 w_0=
 \frac z2\bigl(-9\sqrt{-3}\,z+\sqrt{-3}
                 +2z^2+5z+1\bigr).
\]
Composing the normalized quotient map with the inverse of this
isomorphism gives $\mu_z$ with differential multiplier
$3z\sqrt{-3}$.  Conjugation negates this multiplier.  Since a
homomorphism of elliptic curves in characteristic zero is determined by
its differential, $\mu_z^c=-\mu_z$.  The same observation, together with
\[
 (3z\sqrt{-3})(3Z\sqrt{-3})=-3,
\]
gives $\mu_Z\mu_z=[-3]$.

For the degree-six quotient, put $\iota(z)=(1-9z)/(9-9z)$ and
apply V\'elu's formulas \cite{Velu} to the cyclic subgroup
generated by $(0,0)$.  For the resulting quotient curve one finds
\[
 \frac{c_4'}{c_4(E_{\iota(z)})}
   =\frac{729(z-1)^4}{16},
 \qquad
 \frac{c_6'}{c_6(E_{\iota(z)})}
   =-\frac{19683(z-1)^6}{64}.
\]
Thus the required scaling factor is
\[
 u(z)=\frac{3\sqrt{-3}}2(z-1),
\]
which gives the stated pullback of the invariant differential.  Since
$\iota^2=1$ and
\[
 u(z)u(\iota(z))=-6,
\]
the composite has the same differential as $[-6]$, and hence equals
$[-6]$.

The action on holomorphic two-forms gives the matrix of the operator
$C_F=JB/3$ from \S\ref{sec:Fqm}.  With
\[
 \Omega_0=dr\wedge\omega,\qquad
 \Omega_1=r\Omega_0,\qquad
 \omega=\frac{dX}{2Y+(D_{24}+1)X+D_{24}(D_{24}-1)},
\]
where $D_{24}=9+24r^3$ in the integral model \eqref{eq:Fglobal}, one has
\[
 J\Omega_0=2\sqrt{-3}\,\Omega_1,\qquad
 J\Omega_1=\sqrt{-3}\,\Omega_0,
\]
and hence
\begin{equation}
 [C_F]_{\{\Omega_0,\Omega_1\}}
 =
 \begin{pmatrix}
 0&1\\
 -2&0
 \end{pmatrix}.
\end{equation}

\subsection{The level-\texorpdfstring{$243$}{243} newform}\label{app:Cnew}

To construct the form in \eqref{eq:Cexpansion}, we work with eta
quotients of level $243$. For
\[
 r=(r_0,\ldots,r_5)\in\Z^6
\]
put
\[
 E_r(\tau)=\prod_{j=0}^5\eta(3^j\tau)^{r_j}.
\]
The weight and character conditions in the eta-quotient criterion are
\begin{equation}\label{eq:Ceta}
 \sum_{j=0}^5r_j=6,\qquad
 \sum_{j=0}^5 3^jr_j\equiv
 \sum_{j=0}^5 3^{5-j}r_j\equiv0\pmod{24},
 \qquad
 \sum_{j=0}^5jr_j\equiv1\pmod2.
\end{equation}
At a cusp of denominator $3^k$ the order is
\[
 v_k=
 \frac{243}{24}
 \sum_{j=0}^5
 \frac{\gcd(3^k,3^j)^2r_j}
      {\gcd(3^{2k},243)3^j}.
\]

The standard dimension formula gives
\[
 \dim S_3(\Gamma_0(243),\chi_{-3})=45,
\]
and the Sturm bound is $81$ \cite{Sturm}.  Enumerating positive integral
cusp orders subject to
\[
 v_0+2v_1+6v_2+6v_3+2v_4+v_5=81
\]
and retaining the integral exponent vectors satisfying \eqref{eq:Ceta}
gives $96$ eta quotients.  Their Fourier expansions through the Sturm
bound have rank $45$, and hence they span the full cusp space.
Expansions through degree $567=7\cdot81$ determine the matrices of
$T_2$ and $T_7$ exactly through that bound.

After extending scalars to $\Q(i)$, the simultaneous eigenspace
\[
 T_2=3i,\qquad T_7=11
\]
is one-dimensional.  Since the Hecke operators commute, this line is
Hecke-stable.  Its normalized generator $h_C$ has expansion
\begin{equation}
 \begin{split}
 h_C={}&q+3iq^2-5q^4+6iq^5+11q^7-3iq^8
        -18q^{10}\\
      &\quad+12iq^{11}+5q^{13}+33iq^{14}-11q^{16}
        -18iq^{17}-19q^{19}+O(q^{20}).
 \end{split}
\end{equation}

The newness argument is given in \S\ref{sec:C}. Comparing through
degree $81$ also verifies the inner twist \eqref{eq:Cinnertwist}.

\subsection{An explicit eta expression for the newform}
\label{app:Ceta}

With the notation of Appendix~\ref{app:Cnew} and the coefficients
$c_r$ in the following table, we have
\begin{equation}\label{eq:Cexpliciteta}
 h_C=\sum_r c_rE_r.
\end{equation}

\begin{center}
\renewcommand{\arraystretch}{1.13}
\setlength{\tabcolsep}{8pt}
\begin{tabular}{rrrrrrr}
\toprule
$r_0$&$r_1$&$r_2$&$r_3$&$r_4$&$r_5$&$c_r$\\
\midrule
0&2&2&3&$-1$&0&$7/3$\\
3&$-2$&3&3&$-1$&0&$-1/3$\\
3&1&$-1$&4&$-1$&0&$-5/3$\\
0&5&$-2$&4&$-1$&0&$-4/3$\\
0&$-1$&6&2&$-1$&0&$2$\\
0&$-1$&3&6&$-2$&0&$3i$\\
0&2&$-1$&7&$-2$&0&$-3i$\\
0&1&2&4&$-1$&0&$-5$\\
0&$-2$&6&3&$-1$&0&$-1$\\
0&1&$-1$&8&$-2$&0&$3i$\\
3&1&1&0&1&0&$-2i$\\
0&2&4&$-1$&1&0&$-2i$\\
0&5&0&0&1&0&$-i$\\
3&$-2$&5&$-1$&1&0&$-i$\\
0&$-1$&8&$-2$&1&0&$-3i$\\
3&0&1&1&1&0&$2i$\\
0&1&4&0&1&0&$-6i$\\
0&4&0&1&1&0&$4i$\\
0&0&4&1&1&0&$6i$\\
0&5&$-1$&0&2&0&$-3$\\
\bottomrule
\end{tabular}
\end{center}

Each exponent vector satisfies \eqref{eq:Ceta}, and substitution in
\eqref{eq:cusp-order} gives positive integral orders at every cusp.
Thus the sum in \eqref{eq:Cexpliciteta} belongs to
$S_3(\Gamma_0(243),\chi_{-3})$.
Its coefficients can be calculated entirely in integers before taking
the displayed linear combination.  Write
\[
 q^{-v_\infty(E_r)}E_r=\sum_{n\geq0}e_r(n)q^n,
 \qquad
 v_\infty(E_r)=\frac1{24}\sum_{j=0}^5 3^jr_j.
\]
Logarithmic differentiation gives
\[
 e_r(0)=1,\qquad
 n e_r(n)=\sum_{m=1}^n L_r(m)e_r(n-m),
 \qquad
 L_r(m)=-\sum_{\substack{0\leq j\leq5\\3^j\mid m}}
            r_j3^j\sigma_1(m/3^j),
\]
where $\sigma_1(n)=\sum_{d\mid n}d$.

Expanding through degree $567=7\cdot81$ verifies normalization and the
identities $T_2h_C=3ih_C$ and $T_7h_C=11h_C$ through degree $81$.
The Sturm bound is $81$, so these are identities of modular forms.
Together with the uniqueness of the simultaneous eigenline in
\S\ref{sec:C}, they identify the displayed sum with $h_C$.  The
recurrence also gives every modular coefficient used in the Frobenius
comparison and the rank calculations in \S\ref{sec:C}.

Modulo $1009$, choose $i=469$. The coefficient vectors
of the $96$ admissible level-$243$ eta quotients through degree $81$
have rank $45$, while their images under the combined operator
$(T_2-3i,T_7-11)$ have rank $44$. Since \eqref{eq:Cexpliciteta}
provides an exact eigenvector, the simultaneous eigenspace in
characteristic zero has dimension one. At level $81$ the analogous
enumeration gives $20$ eta quotients spanning a space of dimension
$12$. Their two degeneracy images have rank $21$ over $\Q$;
adjoining $\Re h_C$ and $\Im h_C$ raises the rank to $23$.
These ranks give an independent check of the newness argument
in \S\ref{sec:C}.

Although $r_5=0$ in every row, these eta quotients are being viewed at
level $243$: the second transformation congruence in
\eqref{eq:Ceta} need not hold at level $81$.  The oldspace calculation
above independently confirms that $h_C$ has exact level $243$.

\subsection{Frobenius traces and the residual representations}\label{app:Cres}

Put $E=\Q_2(i)$ and $\varpi=1+i$.  We compare
\[
 W=W_+,\qquad \rho=\rho_{h_C,2},
\]
where the subscript $2$ denotes the unique place of $\Q(i)$ above $2$.
Choose stable lattices over the ring of integers of $E$, and write
$\overline W$ and $\overline\rho$ for their reductions modulo $\varpi$.
Both representations are unramified outside $2$ and $3$, and both have
determinant
\[
 \chi_{-3}\eps_2^2.
\]

The traces on the geometric representation are obtained directly from
the model \eqref{eq:Cf}.  Put
\[
 \mathcal S_p
 =
 \sum_{r,x\in\F_p}
 \left(\frac{f_C(x,r^3)}p\right),
 \qquad
 n_p=\#\{x\in\F_p:x^3=3\}.
\]
At $v=0,1/3,3,\infty$ the cubics $f_C/4$ in the respective charts are
\[
 (X+9)(X+12)^2,\quad X^2(X+16),\quad X^2(X-48),\quad X^2(X+9).
\]
The last chart uses $X/v^2$ and $V/v^3$. The tangent slopes at the
nodes thus involve only rational numbers and $\sqrt{-3}$. All four
fibres are split when $p\equiv1\pmod3$. Resolving the finite singular fibres adds
$(2+6n_p)p$ to the Weierstrass point count, and the $I_9$ fibre at
infinity contributes $9p$.  Hence the resolved surface satisfies
\begin{equation}\label{eq:Ccount}
 \#X_C(\F_p)
 =
 p(p+1)+\mathcal S_p+(11+6n_p)p.
\end{equation}
The Frobenius trace on the characteristic-zero N\'eron--Severi space,
as specialized at $p$, is $(12+6n_p)p$.  Subtracting this algebraic
contribution gives
\begin{equation}\label{eq:Ctrace}
 \Tr R_C^{\rm norm}(\Fr_p)=\mathcal S_p-1.
\end{equation}
Since $p\equiv1\pmod3$, the constituents $W_+$ and $W_-$ have the
same trace, and hence
\[
 \Tr W(\Fr_p)=\frac{\mathcal S_p-1}{2}.
\]

The residual image lies in
\[
 \GL_2(\F_2)\simeq S_3.
\]
Formula \eqref{eq:Ctrace} and the eta-quotient construction give the
same traces for $W$ and $\rho$ at
$p=7,13,19,31$, namely
\begin{equation}\label{eq:Cresidualtraces-supp}
 11,\qquad 5,\qquad -19,\qquad -13.
\end{equation}
An odd trace in $\GL_2(\F_2)$ characterizes a three-cycle.  Thus each
residual image is either $C_3$ or $S_3$.

The cyclic case is impossible.  The unique cyclic cubic extension of
$\Q$ unramified outside $2$ and $3$ is the cubic subfield of
$\Q(\zeta_9)$.  Since $19\equiv1\pmod9$, Frobenius at $19$ is trivial
in this extension, whereas the odd trace in
\eqref{eq:Cresidualtraces-supp} requires an element of order three.

The residual image is therefore $S_3$.  Its quadratic resolvent is
unramified outside $2$ and $3$.  At a prime of odd
trace the residual Frobenius is a three-cycle and hence lies in the
alternating subgroup.  Requiring this at $7$ and $13$ leaves only
\[
 K=\Q(\zeta_3)=\Q(\sqrt{-3})
\]
as the quadratic resolvent.

The remaining cubic extension over $K$ is determined by Kummer theory.
The relevant cube-class space is generated by
\[
 \zeta_3,\qquad 2,\qquad 1-\zeta_3,
\]
and the conjugation-invariant cube classes are generated by $2$ and
$3$.  Conjugation acts by inversion on $\mu_3$, so these classes give
$S_3$-extensions of $\Q$.  The four lines in their two-dimensional
$\F_3$-space are represented by the radicands
\[
 2,\qquad3,\qquad6,\qquad12.
\]
The first, third and fourth possibilities are excluded respectively by
the odd traces at $31$, $7$ and $13$.  Consequently both residual
representations have fixed field
\begin{equation}
 M=\Q(\zeta_3,\sqrt[3]3).
\end{equation}
Thus
\[
 \overline W\simeq\overline\rho
\]
is the standard absolutely irreducible two-dimensional representation
of $\Gal(M/\Q)\simeq S_3$.  Hence $W$ and $\rho$ are absolutely
irreducible, and both restrictions to $G_M$ are trivial modulo $\varpi$.

\subsection{The Livn\'e comparison over \texorpdfstring{$M$}{M}}\label{app:Clivne}

We use \cite[Theorem~10.1]{SW} with base field $M$, coefficient
field $E=\Q_2(i)$ and $S$ the primes of $M$ above $2$ and $3$.
In the case of equal determinants the criterion takes the following
form. Let two continuous two-dimensional $E$-representations of
$G_M$, unramified outside $S$, have residual trace zero modulo
the maximal ideal of $\mathcal O_E$. If their traces agree at
primes outside $S$ whose Frobenius elements form a noncubic set
in $\Gal(M_S/M)$, their semisimplifications are isomorphic.
Here $M_S$ is the compositum of the quadratic extensions of $M$
unramified outside $S$. A set is
noncubic if a homogeneous cubic polynomial on this elementary abelian
$2$-group that vanishes on the set vanishes identically.

For $W|_{G_M}$ and $\rho|_{G_M}$, triviality of the residual
representations gives trace zero modulo $\varpi$ on all of $G_M$, and
both determinants are $\eps_2^2$.  We now construct the required
noncubic set.

Put
\[
 a=\sqrt[3]3,\qquad
 \beta=\frac{1-\zeta_3}{a}.
\]
Then
\[
 \beta^3=-\sqrt{-3},
 \qquad
 \beta^6=-3,
 \qquad
 a=-\zeta_3^2\beta^2.
\]
The polynomial $x^3+\sqrt{-3}$ is Eisenstein at the prime of $K$
above $3$, and its discriminant is $81$, a unit at every other prime.
Consequently
\[
 \mathcal O_M=\mathcal O_K[\beta],
 \qquad
 \disc(M)=-3^{11}.
\]
The unique prime above $3$ is generated by $\beta$, and the three
primes above $2$ are generated by $a-1$, $a-\zeta_3$, and
$a-\zeta_3^2$, each of norm $4$.  The Minkowski bound is
\[
 \left(\frac4\pi\right)^3\frac{6!}{6^6}\sqrt{3^{11}}<14.
\]
The residue degrees above $5$ and $11$ are $2$, whereas those above
$7$ and $13$ are $3$, as follows by factoring $x^3-3$ and
$x^2+x+1$ modulo these primes.  Thus none of these primes contributes
an ideal of norm at most $13$.  Every ideal class is therefore generated
by the displayed principal primes above $2$ and $3$, proving that
$M$ has class number one.

Let $S$ be the four primes of $M$ above $2$ and $3$.  The group of
$S$-unit square classes has dimension seven over $\F_2$.  We use the
basis
\begin{equation}\label{eq:Cunits}
 \mathcal U=
 \bigl(
 -1,\,
 a^2-2,\,
 \zeta_3^2a^2-2,\,
 \beta,\,
 a-1,\,
 a-\zeta_3,\,
 a-\zeta_3^2
 \bigr).
\end{equation}
The first three entries are units.  Rows $1$, $7$, and $13$ of the
table in \S\ref{app:Cprimes} show that their square classes are
independent.  Dirichlet's unit theorem gives unit square-class dimension
$3$, so they form a basis.  The last four entries have independent
valuation-one vectors at the four primes of $S$.  Since the class number is one, these seven
classes account for every quadratic extension of $M$ unramified outside
$S$.  Thus
\begin{equation}\label{eq:Cquadraticgroup}
 \Gal(M_S/M)\simeq\F_2^7,
\end{equation}
where $M_S$ denotes their compositum.

Proposition~\ref{prop:Cnoncubic-set} below gives a noncubic set
of $63$ prime ideals above the fifteen primes
\[
 \mathcal P_C=\{61,67,73,103,151,193,271,307,439,499,547,613,661,757,853\}.
\]
For each $p\in\mathcal P_C$ we have $n_p=3$ since $p$ splits
completely in $M$. Thus $\Tr W(\Fr_p)=(\mathcal S_p-1)/2$ by
\eqref{eq:Ctrace}. The table in Appendix~\ref{app:Cprimes} gives
$\Tr W(\Fr_p)=a_p(h_C)$ at all fifteen primes. These equalities
hold at every prime of $M$ above $p$ since both representations
extend to $G_\Q$. This proves \eqref{eq:CcomparisonM} by Livn\'e's
theorem. The descent to $\Q$ is given in the proof of
Theorem~\ref{thm:Csystem}.

\subsection{The Livn\'e test set}
\label{app:Cprimes}

The first table specifies each prime of $M$ by the rational prime
$p$ below it and the reductions $a\mapsto a_0$ and
$\zeta_3\mapsto z_0$ in $\F_p$. The seven entries of
$\mathbf v(\mathfrak p)$ give the quadratic characters of the
elements of \eqref{eq:Cunits} in the indicated order, with $1$
denoting a nonsquare.

In particular, the first three entries in rows $1$, $7$ and $13$
are $(0,0,1)$, $(1,0,0)$ and $(0,1,0)$, respectively. This proves
the independence of the three unit classes used above.

\begin{proposition}\label{prop:Cnoncubic-set}
The $63$ prime ideals in the table below form a noncubic set in
\[
 \Gal(M_S/M)\simeq\F_2^7.
\]
\end{proposition}

\begin{proof}
As functions on $\F_2^7$, the homogeneous cubic functions are spanned
by the squarefree monomials of degrees one, two, and three.  There are
\[
 7+\binom72+\binom73=63
\]
such monomials.  Evaluating them on the vectors
$\mathbf v(\mathfrak p)$ in the table gives a $63\times63$ matrix over
$\F_2$.  Row reduction over $\F_2$ gives rank $63$.  Thus no nonzero
homogeneous cubic function vanishes on all the listed Frobenius
classes, as required by Livn\'e's criterion.
\end{proof}

\Needspace{12\baselineskip}
\begin{longtable}{rrrrl}
\toprule
Row&$p$&$a_0$&$z_0$&$\mathbf v(\mathfrak p)$\\
\midrule
\endfirsthead
\toprule
Row&$p$&$a_0$&$z_0$&$\mathbf v(\mathfrak p)$\\
\midrule
\endhead
\bottomrule
\endfoot
1&61&4&13&$\mathtt{0010001}$\\
2&61&4&47&$\mathtt{0010010}$\\
3&61&5&13&$\mathtt{0100010}$\\
4&61&5&47&$\mathtt{0110001}$\\
5&61&52&13&$\mathtt{0110100}$\\
6&61&52&47&$\mathtt{0100100}$\\
7&67&18&29&$\mathtt{1001001}$\\
8&67&18&37&$\mathtt{1000010}$\\
9&67&53&29&$\mathtt{1001100}$\\
10&67&53&37&$\mathtt{1000100}$\\
11&67&63&29&$\mathtt{1001010}$\\
12&67&63&37&$\mathtt{1000001}$\\
13&73&25&8&$\mathtt{0101011}$\\
14&73&25&64&$\mathtt{0111011}$\\
15&73&54&8&$\mathtt{0011101}$\\
16&73&54&64&$\mathtt{0011110}$\\
17&73&67&8&$\mathtt{0111110}$\\
18&73&67&64&$\mathtt{0101101}$\\
19&103&44&46&$\mathtt{1101110}$\\
20&103&44&56&$\mathtt{1110101}$\\
21&103&67&46&$\mathtt{1011011}$\\
22&103&67&56&$\mathtt{1010011}$\\
23&103&95&46&$\mathtt{1111101}$\\
24&103&95&56&$\mathtt{1100110}$\\
25&151&56&32&$\mathtt{1110011}$\\
26&151&56&118&$\mathtt{1101011}$\\
27&151&115&32&$\mathtt{1010110}$\\
28&151&115&118&$\mathtt{1011101}$\\
29&151&131&32&$\mathtt{1100101}$\\
30&151&131&118&$\mathtt{1111110}$\\
31&193&48&84&$\mathtt{0010101}$\\
32&193&48&108&$\mathtt{0010110}$\\
33&193&166&84&$\mathtt{0100011}$\\
34&193&166&108&$\mathtt{0110011}$\\
35&193&172&84&$\mathtt{0110110}$\\
36&193&172&108&$\mathtt{0100101}$\\
37&271&24&28&$\mathtt{1011110}$\\
38&271&24&242&$\mathtt{1010101}$\\
39&271&117&28&$\mathtt{1101101}$\\
40&271&117&242&$\mathtt{1110110}$\\
41&271&130&28&$\mathtt{1111011}$\\
42&307&192&17&$\mathtt{1110001}$\\
43&307&192&289&$\mathtt{1101010}$\\
44&307&194&17&$\mathtt{1100100}$\\
45&307&194&289&$\mathtt{1111100}$\\
46&307&228&17&$\mathtt{1010010}$\\
47&307&228&289&$\mathtt{1011001}$\\
48&439&87&171&$\mathtt{1001101}$\\
49&439&87&267&$\mathtt{1000110}$\\
50&439&401&171&$\mathtt{1001011}$\\
51&499&58&139&$\mathtt{1111010}$\\
52&499&78&139&$\mathtt{1101001}$\\
53&499&78&359&$\mathtt{1110010}$\\
54&547&243&40&$\mathtt{1101111}$\\
55&547&243&506&$\mathtt{1110111}$\\
56&547&421&40&$\mathtt{1011111}$\\
57&547&421&506&$\mathtt{1010111}$\\
58&613&336&65&$\mathtt{0100111}$\\
59&613&336&547&$\mathtt{0110111}$\\
60&613&385&65&$\mathtt{0010111}$\\
61&661&261&296&$\mathtt{0000111}$\\
62&757&100&27&$\mathtt{0111001}$\\
63&853&145&220&$\mathtt{0100001}$\\
\end{longtable}

\Needspace{22\baselineskip}
For the fifteen rational primes below these ideals, \eqref{eq:Ccount}
gives $\#X_C(\F_p)=p^2+30p+1+2\Tr W(\Fr_p)$. The last two columns
compare the resulting traces with the Fourier coefficients of $h_C$.
\[
\begin{array}{r|r|r|r}
p&\#X_C(\F_p)&\Tr W(\Fr_p)&a_p(h_C)\\ \hline
61&5508&-22&-22\\
67&6696&98&98\\
73&7596&38&38\\
103&13392&-154&-154\\
151&27216&-58&-58\\
193&42876&-82&-82\\
271&81792&110&110\\
307&103176&-142&-142\\
439&206928&518&518\\
499&262872&-550&-550\\
547&315792&86&86\\
613&392508&-826&-826\\
661&458460&854&854\\
757&595332&-214&-214\\
853&754164&482&482\\
\end{array}
\]

\section{The Galois comparison over \texorpdfstring{$\Q(i)$}{Q(i)}}\label{sup:E}

We prove the isomorphism \eqref{eq:EoverI} used in the descent in
\S\ref{sec:Emodel}. Write $I=\Q(i)$, $K=\Q(\sqrt{-3})$ and $J=IK$.
Traces at primes above $5$, $13$ and $109$ identify the common
residual field. To lift the residual isomorphism it suffices to
compare traces at the primes above $5$ and $13$.

\subsection{An independent check of the newform}\label{app:Eeigen}
For completeness we verify the level and the newness of the form
$h_E$ in \eqref{eq:Enewform} independently of the Galois comparison.
Write $d=\sqrt{-3}$. After dilation by $12$, the four eta quotients,
in order of their leading powers $q,q^5,q^7,q^{11}$, have the following
exponents and cusp orders at level $432$.
\[
\begin{array}{c|rrrr|c|c}
 &\eta_{12}&\eta_{24}&\eta_{36}&\eta_{72}
 &\text{weight}&\text{possible orders}\\ \hline
 1 &-1&3&1&-1&1&1,7\\
 5 &1&3&3&-1&3&5,11\\
 7 &1&-1&-1&3&1&1,7\\
 11&3&-1&1&3&3&5,11
\end{array}
\]
Both transformation congruences hold, and all four have character
$\chi_{-4}$. The two weight-one quotients are multiplied by
$(3E_2(36\tau)-E_2(12\tau))/2$, where $E_2$ is the usual
quasimodular Eisenstein series. This factor is holomorphic of weight
two on $\Gamma_0(36)$. Thus $h_E$ is cuspidal of weight three
and level dividing $432$.

The index at level $432$ is $864$, so the bound for equality is
$216$. Expanding through $7\cdot216=1512$ gives
\[
 T_5h_E=6\sqrt2\,h_E,\qquad T_7h_E=d\,h_E
\]
through that bound. To check uniqueness, impose both equations in
the symbol presentation of \S\ref{app:Fmanin}, now with character
$\chi_{-4}$ and level $432$. Reducing at the prime above $1009$
given by $\sqrt2\mapsto439$, $d\mapsto260$, we obtain a matrix
with $2592$ rows, $432$ columns and rank $431$. The rank can only
increase in characteristic zero. The nonzero form above therefore
spans the simultaneous eigenspace. Since the Hecke operators commute,
this is an eigenline. A form of proper lower level giving these
eigenvalues would have at least two independent degeneracy images at
level $432$, as $5$ and $7$ are prime to the level. This proves
newness. The coefficients at $5,7$ generate $\Q(\sqrt2,d)$.
The program \texttt{Enew.py} verifies the expansions and the rank.

\subsection{The isogeny and the two representations}\label{app:Eisogeny}

Consider the family
\[
 \mathcal E(T):\quad y^2+4xy+4T^2y=x^3+T^2x^2,
 \qquad T=a r_a^3-1,\qquad a=4,8.
\]
Write $W_{2,a}$ for the parabolic cohomology of the pullback with
$\Q_2$ coefficients. We use arithmetic Frobenius on the dual and
geometric Frobenius on cohomology. If $\delta$ sends
$r_a$ to $\zeta_3 r_a$, put
\[
 R_{a,j}=(W_{2,a}^{(3-j)})^\vee,\qquad j=1,2,
\]
where the superscript on $W_{2,a}$ denotes the exponent of the
$\delta^*$-eigenvalue. We extend coefficients for the eigenspace
decompositions.

For $a=4$ the involution $T\mapsto T'=(1-T)/(1+T)$ lifts to
$r_4\mapsto1/(2r_4)$. We give the degree-eight isogeny above
this involution as a composite of three quotients by points of
order two, to keep track of the differential and its field of
definition. Compare \cite[\S\S3.4--3.5, Proposition~1]{HLV}.

Write $[a,b]$ for $y^2=x(x^2+ax+b)$ with differential $dx/(2y)$.
The quotient by $(0,0)$ sends $[a,b]$ to $[-2a,a^2-4b]$
and preserves the differential under pullback, as follows from
$x'=x+a+b/x$, $y'=y(1-b/x^2)$. Starting with
$[4-2T^2,T^4]$ in \eqref{eq:Ecompleted}, the first quotient and
division of the coordinates by $4,8$ give \eqref{eq:ELegendre}.
Translating the root $1$ to zero gives $[1+T^2,T^2]$. The second
quotient has roots $0,(1+T)^2,(1-T)^2$. Translate $(1+T)^2$ to
zero and take the third quotient. This gives
\[
 [-2(1+6T+T^2),(1-T)^4].
\]
Dividing the coordinates by $h^2,h^3$ for $h=i(1+T)$ gives
$[4-2(T')^2,(T')^4]$. The pullback multiplier is $2i(1+T)$,
and its product with the multiplier at $T'$ is $-8$. Thus the
composite with the returning isogeny is $[-8]$ on the generic
fibre, since in characteristic zero the differential determines
an endomorphism. Conjugating $i$ to $-i$ negates the isogeny.

Let $A$ and $D$ be the transposes on $W_{2,4}^\vee$ of the
induced pullback and of $\delta^*-(\delta^*)^2$, respectively.
The lift inverts the deck generator. Together with the calculation
above this gives the relations of \cite[Proposition~3]{HLV},
\[
 A^2=-8,\qquad D^2=-3,\qquad AD=-DA,\qquad
 gAg^{-1}=\chi_{-4}(g)A,\quad gDg^{-1}=\chi_{-3}(g)D.
\]
Here $g\in G_\Q$ acts trivially on the coefficient field.
The two $A$-eigenspaces are interchanged by $D$ and hence have
dimension two. Fix one of them, denoted by $\Sigma_4$. It is a
representation of $G_I$ over $E_2=\Q_2(\sqrt{-2})$. The other is
$\Sigma_4\otimes\chi_{I,3}$, where $\chi_{I,3}=\chi_{-3}|_{G_I}$
cuts out $J/I$.

The cup product induces a symmetric pairing on the dual of multiplier
$\eps_2^2$. Both operators are skew-adjoint. Indeed the deck map is an
isometry, and the degree-eight isogeny multiplies the pairing by eight
on parabolic cohomology, by the Weil pairing on the smooth fibres
and invariance of the base pairing under the involution. Thus the
adjoint of $A$ is $8A^{-1}=-A$. The two eigenspaces are isotropic
and pair perfectly with one another. On $\Sigma_4$ the alternating
form $\langle v,Dw\rangle$ is therefore nondegenerate, giving
\[
 \det\Sigma_4=\chi_{I,3}\eps_2^2.
\]

Write $\rho=\rho_{h_E,2}$, with the choice of conjugate
$h_E=\sum c_nq^n$ in \eqref{eq:Enewform}.

\begin{theorem}\label{thm:gaussian}
For either choice of $\Sigma_4$ there is a faithful character
$\xi_E$ of $\Gal(I(\sqrt[4]{12})/I)$ such that, after extending
coefficients,
\begin{equation}\label{eq:sup-EoverI}
 \Sigma_4\simeq\rho|_{G_I}\otimes\xi_E.
\end{equation}
The other eigenspace corresponds to $\xi_E^{-1}$.
\end{theorem}

It suffices to prove \eqref{eq:sup-EoverI} for one eigenspace,
since $\xi_E^2=\chi_{I,3}$. This identity also gives equality of
the determinants, as $\det\rho=\chi_{-4}\eps_2^2$.
Both representations are unramified outside the
primes over $2,3$. For the geometric representation, the original
multiplicative fibres at $0,1,-1,\infty$ have types $I_8,I_1,I_1,I_2$.
Away from $2,3$ the cubic cover is tame, the inverse images of the
four cusps remain disjoint, and the multiplicative fibres admit
simultaneous resolution after unramified base change.

\subsection{Frobenius traces and the quartic character}\label{app:Etraces}

Put $u=x+T^2$ and $v=y+2x+2T^2$. The equation becomes
$v^2=u(u^2+(4-2T^2)u+T^4)$. For a finite field $\F_q$ of
characteristic greater than three let $\lambda_q$ denote its
quadratic character, extended by zero. Define
\begin{equation}\label{eq:Efibretrace}
 a_q(T)=-\sum_{u\in\F_q}\lambda_q\bigl(u(u^2+(4-2T^2)u+T^4)\bigr).
\end{equation}
At $T=0,1,-1$ this gives $1,\lambda_q(-1),\lambda_q(-1)$,
respectively, just the traces on the inertia-invariant lines. The
fibre at infinity is split multiplicative. The trace formula gives
\begin{equation}\label{eq:Efulltrace}
 \Tr(\operatorname{Frob}_q\mid W_{2,4})
 =-\sum_{r\in\F_q}a_q(4r^3-1)-1.
\end{equation}
Here and below $\operatorname{Frob}$ denotes geometric Frobenius.
The constant term $-1$ comes from infinity. The local system and
its dual have no geometric fixed vectors, so only degree one
contributes to the trace formula.

For a degree-one prime $\mathfrak p\mid p$ of $K$ with $p>3$ let
$\chi_{\mathfrak p}(x)\in\mu_3$ be congruent to
$x^{(p-1)/3}$ modulo $\mathfrak p$ for $x\ne0$, and put
$\chi_{\mathfrak p}(0)=0$. On a fibre $r_a^3=(T+1)/a$ off the
branch locus the $p$th power map sends $r_a$ to
$\chi_{\mathfrak p}((T+1)/a)r_a$. Pullback on functions gives the
corresponding power of this character on each deck eigenspace.
The two branch stalks have trivial deck action. Thus
\begin{equation}\label{eq:Edecktrace}
 A_{a,\mathfrak p}^{(3-j)}
 :=\Tr R_{a,j}(\Fr_{\mathfrak p})
 =-\sum_{T\in\F_p}
 \chi_{\mathfrak p}\!\left(\frac{T+1}{a}\right)^{3-j}a_p(T).
\end{equation}

The sums in \eqref{eq:Efulltrace} give
\[
\begin{array}{c|rrrr}
 q&5&25&13&109\\ \hline
 -\sum_r a_q(4r^3-1)&1&-43&-25&293\\
 \Tr(\operatorname{Frob}_q\mid W_{2,4})&0&-44&-26&292 .
\end{array}
\]
For $q=25$ one can use $\F_5[w]/(w^2-2)$. The corresponding
coefficients of the newform, together with two needed below, are
\[
\begin{array}{c|rrrrr}
 p&5&7&13&29&109\\ \hline
 c_p&6\sqrt2&d&13&-24\sqrt2&-146 .
\end{array}
\]

Both $13$ and $109$ split completely in $J$, so each constituent has
half the total trace. At $13$ one can see the sign directly from
\[
\begin{array}{c|rrrrr}
 T&12&3&6&5&8\\\hline
 \#\{r:4r^3-1=T\}&1&3&3&3&3\\
 a_{13}(T)&1&-2&-2&6&6 .
\end{array}
\]
Thus each eigenspace has trace $-13$, whereas $c_{13}=13$.
This is also the discrepancy visible in \cite[Table~2]{HLV}.
For precision, we refer here to arXiv:1003.3808v3, Theorem~3,
for $(\sigma_{\lambda,4,-1})^\vee$ and the newform in (7) of
that version. Its auxiliary model is $T=4r_4^3-1$ up to the
irrelevant replacement of $T$ by $-T$ in \eqref{eq:E8}.
At both primes of $I$ over $13$ every faithful quartic character
of $I(\sqrt[4]3)/I$ has value $1$, since $3^3\equiv1\pmod{13}$.
For $I(\sqrt[4]{12})/I$ the value is $-1$, since
$12^3\equiv-1\pmod{13}$. Neither inverting the character nor
interchanging the eigenspaces changes this test. With compatible
orientations the correction is a quadratic twist,
\begin{equation}\label{eq:Equartic-correction}
 \xi_E=\chi_3^{(4)}\chi_8|_{G_I},
 \qquad \sqrt[4]{12}=\sqrt2\,\sqrt[4]3,
\end{equation}
where $\chi_8$ is the quadratic character of $\Q(\sqrt2)$.
At $v\mid109$ we likewise obtain $\xi_E(\Fr_v)=-1$ from
$12^{27}\equiv-1\pmod{109}$, so both traces are $146$.

The two primes of $I$ over $5$ are inert in $J$. At either prime the
two geometric constituents have traces
$t,-t$ and determinant $-25$. Squaring Frobenius gives
\[
 2(t^2+50)=-44,\qquad t=\pm6\sqrt{-2}.
\]
Conjugation over $\Q$ exchanges the primes and the $A$-eigenspaces,
so the two traces of $\Sigma_4$ are opposite. The values of $\xi_E$ at
these primes are $i,-i$ in some order. We may therefore choose the
orientation of $\xi_E$ to match the traces at both primes. This choice
does not affect the comparisons at $13$ and $109$.

\subsection{The common residual field}\label{app:Eresidual}

We first realize $\rho|_{G_I}\otimes\xi_E$ over $E_2$. At degree-one
primes over $p\equiv1\pmod{12}$ its traces are rational. At those over
$p\equiv5\pmod{12}$ they belong to $\sqrt{-2}\,\Q$, by the supports of
the four eta components of $h_E$. Chebotarev and continuity put all
traces in $E_2$, since primes of higher degree have density zero.

To descend the matrices as well, note that $\rho$ is absolutely
irreducible and remains so over $I$. Indeed, if an index-two subgroup
preserves a line in an irreducible two-dimensional representation over an
algebraic closure, its other coset exchanges that line with a distinct
one. The trace would vanish on this coset, contrary here to $c_7=d$.
For $v\mid29$ the twisted Frobenius polynomial has discriminant
\[
 (24\sqrt{-2})^2+4\cdot29^2=4\cdot553,
\]
a nonzero square in $\Q_2$ since $553\equiv1\pmod8$. Diagonalize this
Frobenius, say with matrix $P$. The traces of $g$ and $Pg$ determine
the diagonal entries of every image matrix $g$ over $E_2$. By
irreducibility we may rescale the basis so that some matrix $g_0$
has upper-right entry $1$. The upper-left entries of $g_0g$ recover
all lower-left entries. Using any nonzero one in the same way recovers
the upper-right entries. This proves the descent.

Choose stable lattices over the ring of integers $\mathcal O$ of
$E_2$, with uniformizer $\varpi=\sqrt{-2}$ and residue field $\F_2$.
Let $S$ denote the primes above $2$ and $3$ in each field considered,
and $G_{I,S}$ the Galois group of the maximal extension of $I$
unramified outside $S$.

\begin{lemma}\label{lem:Ecommonresidual}
Both reductions are surjective onto $\GL_2(\F_2)\simeq S_3$,
with fixed field $J(\sqrt[3]2)$.
\end{lemma}
\begin{proof}
The following argument applies to either reduction. The odd trace at
$13$ gives an element of order three. If the image were cyclic of
order three, there would be no ramification at $1+i$, since the
residue field has trivial unit group and wild inertia is pro-$2$.
At the prime over $3$, cubing takes $1+3\mathcal O_{I,3}$ onto
$1+9\mathcal O_{I,3}$ by the local logarithm. The ray class sequence
\cite[Ch.~V, \S1]{MilneCFT}, class number one and the fact that
all four global units are cubes give the maximal elementary cubic
quotient of the ray class group modulo $9$ as
\[
 (\Z[i]/9)^\times/\big((\Z[i]/9)^\times\big)^3
 \ \xrightarrow{\ \sim\ }\ (\F_9,+),\qquad
 u\longmapsto (u^8-1)/3\bmod 3 .
\]
Indeed the map is an isomorphism on the principal units modulo $9$.
The generators $2\pm i$ of the primes over $5$ map to $1\pm2i$,
independent over $\F_3$. The even traces at both primes would force
both Frobenius elements to be trivial in a cyclic group of order three.
This excludes the cyclic case.

For an $S_3$ image the quadratic subfield splits at both primes over
$13$. The square classes in $I$ with even valuation outside $S$ have
basis $i,1+i,3$, since $\Z[i]$ is principal. Their quadratic residues
at the two primes are
\begin{equation}\label{eq:Eresidues13}
\begin{array}{c|rrr}
 &i&1+i&3\\\hline
 i\mapsto5&-1&-1&1\\
 i\mapsto8&-1& 1&1 .
\end{array}
\end{equation}
Hence the quadratic subfield is $I(\sqrt3)=J$.

The remaining cyclic cubic extension of $J$ is Kummer. The involution
of $J/I$ acts by inversion both on $\mu_3$ and on the cyclic subgroup
of $S_3$. The Kummer pairing therefore makes the radicand class
invariant. It is represented in $I^\times$ since taking the norm to
$I$ squares this class and squaring is invertible modulo cubes.
The valuations outside $S$ are multiples of three. As the Gaussian
units are cubes, the classes are generated by $1+i$ and $3$, or
equivalently by $2$ and $3$. The four possible lines have representatives
$2,3,6,12$.

At $109$ the residual Frobenius lies in $A_3$ and has trace zero, so
it is trivial. The $36$th powers of $2,3,6,12$ modulo $109$ are
$1,63,63,63$, respectively. Only the line of $2$ remains.
\end{proof}
All automorphisms of $S_3$ are inner. After a change of basis the two
reductions thus coincide. Write $\bar\rho$ for this common reduction.

\subsection{Lifting the comparison over \texorpdfstring{$I$}{I}}\label{app:Elift}

We give the lifting argument explicitly, following the method of
Faltings--Serre \cite[Theorem~6.1 and its proof]{LLY}. Working over $I$
allows us to test the two primes over $5$ separately.

Let $\rho_1,\rho_2$ be the two integral representations in
\eqref{eq:sup-EoverI}, and suppose they agree modulo $\varpi^n$,
$n\ge1$. Write
\[
 \rho_1(g)\rho_2(g)^{-1}
   \equiv 1+\varpi^n B(g)\pmod{\varpi^{n+1}}.
\]
The equality of determinants makes $B(g)$ trace zero. Multiplying
matrices shows that $B$ is a cocycle for the conjugation action of
$\bar\rho$ on $\mathfrak{sl}_2(\F_2)$. Moreover
\begin{equation}\label{eq:Ediscrepancy}
 \frac{\Tr\rho_1(g)-\Tr\rho_2(g)}{\varpi^n}
 \equiv\Tr\bigl(B(g)\bar\rho(g)\bigr)\pmod\varpi .
\end{equation}
To improve the agreement by one power of $\varpi$, it suffices to show
that $B$ is a coboundary in $M_2(\F_2)$.

Let $\mathcal T$ be the set of transpositions in
$\GL_2(\F_2)\simeq S_3$ and fix a three-cycle $P$.
Put $V=\{(x_\tau)_{\tau\in\mathcal T}:\sum_\tau x_\tau=0\}$.
There is an equivariant isomorphism
\begin{equation}\label{eq:Edecomposition}
 \mathfrak{sl}_2(\F_2)\longrightarrow \F_2\oplus V,\qquad
 X\longmapsto
 \left(\Tr(XP),\big(\Tr(X\tau)\big)_{\tau\in\mathcal T}\right).
\end{equation}
Indeed $P+P^{-1}=1$, so the first coordinate is independent of the
choice of $P$. For $X=\left(\begin{smallmatrix}a&b\\c&a\end{smallmatrix}\right)$
the coordinates, in a suitable order, are $a+b+c$ and $(b,c,b+c)$.
The group acts by conjugation on the indexing set $\mathcal T$.

\paragraph{The scalar coordinate.}
This component of $B$ is an additive character. At both primes over
$13$ it vanishes by \eqref{eq:Ediscrepancy}, since the traces agree
and residual Frobenius has order three. By \eqref{eq:Eresidues13}
the character is trivial or the sign of $\bar\rho$, written additively.
The scalar matrix cocycle attached to the latter is
\[
 g\longmapsto P-\bar\rho(g)P\bar\rho(g)^{-1}.
\]
Indeed even permutations centralize $P$ and odd ones send it to
$P^{-1}$. Thus the scalar part is a coboundary in $M_2(\F_2)$.

\paragraph{The sum-zero coordinate.}
Put $L=I(\beta)$ with $\beta=\sqrt[3]2$. Identify $\mathcal T$ with the
three roots of $X^3-2$ by assigning to a transposition its fixed root.
For a number field $F$, write $F(S,2)$ for the square classes of
even valuation outside $S$. We have
\begin{equation}\label{eq:Enormkernel}
 H^1(G_{I,S},V)\simeq
 \ker\bigl(N_{L/I}:L(S,2)\longrightarrow I(S,2)\bigr).
\end{equation}
Indeed the permutation module $\F_2^{\mathcal T}$ splits as the
constants and $V$. By Shapiro's lemma its first cohomology is
$H^1(G_{L,S},\F_2)=L(S,2)$, where the last equality is Kummer theory
and $S$ contains the dyadic primes. The sum of the coordinates induces
corestriction, which is the norm on square classes.

We compute the kernel. The prime over $2$ is totally and tamely
ramified in $L/I$, as $v_{1+i}(2)=2$. At $3$ we have unramified
base change of the pure cubic field, where $\beta+1$ satisfies an
Eisenstein polynomial and the discriminant exponent is three.
Thus $|D_L|=4^3\cdot2^2\cdot9^3=2^8 3^6$. The Minkowski bound is
\[
 (4/\pi)^3\,\frac{6!}{6^6}\sqrt{|D_L|}<14.
\]
The only prime ideals of norm below $14$ have norms $2,9,5,5$.
Indeed $7$ and $11$ are inert in $I$, and $X^3-2$ is irreducible
modulo $13$ and has one simple linear factor modulo $5$.
Generators of the four ideals are
\[
 (1+i)/\beta,\qquad 1+\beta,\qquad \beta+i,\qquad \beta-i,
\]
as is seen from their norms. The first is integral since at the prime
above $2$ the valuations of $1+i$ and $\beta$ are $3$ and $2$.
Hence $L$ has class number one.

By the unit theorem the square-class spaces for $L$ and $I$ have
dimensions five and three, respectively. In each field there are two
primes in $S$, the unit ranks are two and zero, and the roots of
unity contribute one dimension. The norm is surjective by odd degree,
so the kernel has dimension two. The classes
\[
 b_1=\beta-1,\qquad b_2=2i(1+i+\beta)
\]
belong to it, with relative norms $1$ and $(2i)^4$.
At each prime above $5$ take the unique degree-one prime of $L$
above it, given by $\beta\mapsto3$. The quadratic residues are
\begin{equation}\label{eq:Eresidues5}
\begin{array}{c|rr}
 &b_1&b_2\\\hline
 i\mapsto2&-1& 1\\
 i\mapsto3&-1&-1 .
\end{array}
\end{equation}
Thus $b_1,b_2$ form a basis, and these two local tests detect every
nonzero class in \eqref{eq:Enormkernel}.

To see precisely what these tests measure, take Frobenius $g$ at one
of the primes over $5$. Its reduction $\tau=\bar\rho(g)$ is a
transposition, since $X^3-2$ has just one root modulo $5$. In the
permutation module the coordinate indexed by that root is the
$\tau$-coordinate. Evaluation at the fixed coordinate on the
stabilizer is the Shapiro map. Consequently the value of the
quadratic character at the degree-one prime of $L$ is, in additive
notation, $\Tr(B(g)\tau)$. This vanishes at both primes by
\eqref{eq:Ediscrepancy} and the trace comparison at $5$.
By \eqref{eq:Eresidues5} the $V$-component is a coboundary.

Combining the two coordinates, write
$B(g)=X-\bar\rho(g)X\bar\rho(g)^{-1}$ with $X\in M_2(\F_2)$.
Conjugating $\rho_2$ by $1+\varpi^n\widetilde X$, for any integral lift
$\widetilde X$ of $X$, makes the representations agree modulo
$\varpi^{n+1}$. The successive changes of basis converge in
$\GL_2(\mathcal O)$ and give the isomorphism \eqref{eq:sup-EoverI}.
This completes the proof of Theorem~\ref{thm:gaussian}.\qed

\section{Conductor bounds and Hecke calculations in Case F}
\label{sup:F}

Write $R_{24}$ for the dual primitive representation of $S_{24}$.
The projectors $e_\pm=(1\pm C_F/\alpha)/2$, where $C_F=JB/3$ and
$\alpha^2=-2$, cut out the two modular representations of \eqref{eq:Funspecified}.  Their common determinant is $\chi_{-3}\eps_\ell^2$.
The point count at $7$ supplies the eigenvalue used in the
Hecke calculation. We include the count over $\F_{25}$ as a
check on the resulting forms.

\paragraph{Point counts over $\F_7$ and $\F_{25}$.}
For $q=7,25$, write $\chi_q$ for the quadratic character of $\F_q$,
extended by zero at zero.  With $D=9+24r^3$ put
\[
 f_D(x)=\bigl((D+1)x+D(D-1)\bigr)^2+4x^2(x+D-1).
\]
Completing the square gives $q+1+\sum_x\chi_q(f_D(x))$ points on
the projective Weierstrass fibre at $r$.  The singular fibres above
rational base points are split.  Indeed, $-3$ is a square in both
fields, and at $D=0,1,9$ the cubics $f_D/4$ are respectively
$x^2(x-3/4)$, $x^2(x+1)$ and $(x+12)^2(x+9)$.
At infinity the node has tangent cone $y(y+x)$.
Each split $I_n$ fibre contributes an additional $(n-1)q$ points
upon resolution, and the fibre at infinity contributes $18q$.

Let $b_q$ be the sum of $n-1$ over the singular fibres with finite
rational base point.  In $\F_7$ only $r=0$ occurs.  In $\F_{25}$
both $r^3=-1/3$ and $r^3=-3/8$ have three solutions, giving the
additional fibres $3I_3$ and $3I_2$.  Direct summation gives
\[
\begin{array}{c|r|r|r|r|r}
 q& b_q& \sum_{r,x}\chi_q(f_D(x))&
 \#S_{24}(\F_q)&\Tr_{\rm alg}/q&\Tr_{\rm prim}\\ \hline
 7 & 2&-13&183&21&-14\\
 25&11& 65&1440&30&64
\end{array}
\]
where one may take $\F_{25}=\F_5[u]/(u^2-2)$.
The algebraic trace divided by $q$ is $2+17+b_q$, counting the
fibre, the zero section and the nonidentity components fixed by
Frobenius. As a check, the two traces at $5$ are opposite,
and the determinant of each constituent is $-25$. The trace
at $\Fr_5^2$ is thus $2(a_5(h_F)^2+50)=64$, in agreement
with $a_5(h_F)=3\alpha$.

\subsection{The semistable model at \texorpdfstring{$2$}{2}}\label{sup:F2}

We work over a finite unramified extension of $\Z_2$, so the inertia
group is unchanged.  In the affine $r$-chart of $S_{24}$ make the change
\[
 X=4x_0,\qquad Y=8y_0.
\]
The resulting Weierstrass coefficients are
\[
 a_1=5+12r^3,\qquad
 a_2=2+6r^3,\qquad
 a_3=9+51r^3+72r^6,
\]
with $a_4=a_6=0$, and
\[
 \Delta_{\rm in}
 =
 3(9+24r^3)^2r^3(1+3r^3)^3.
\]

Blow up the base $\mathbf P^1_{\Z_2}$ at the point
$(2,r^{-1})$.  On the nodal chart put
\[
 v=\frac1r,\qquad R=2r,
 \qquad vR=2.
\]
After $X=R^2x$, $Y=R^3y$, the equation becomes
\begin{equation}\label{eq:Fnode2}
 y^2+(5v+3R^2)xy+(9v^3+51+9R^3)y
 =
 x^3+(2v^2+3R)x^2.
\end{equation}
Its discriminant is
\[
 \Delta=27(3+R^3)^2(3+v^3)^3.
\]

The outer chart $w=1/R$, $v=2w$, with
$x_\infty=w^4x$, $y_\infty=w^6y$, has coefficients
\begin{align*}
 a_1&=3+10w^3,& a_2&=3w^3+8w^6,\\
 a_3&=9w^3+51w^6+72w^9,& a_4&=a_6=0,
\end{align*}
and discriminant
\[
 \Delta_\infty
 =27w^{18}(1+3w^3)^2(3+8w^3)^3.
\]
On the overlap with the inner chart,
$x=v^2x_0$ and $y=v^3y_0$.  The resulting Weierstrass models glue
over the blown-up base with fundamental line bundle
\[
 \mathcal L=\pi^*\mathcal O_{\mathbf P^1}(3)
            \otimes\mathcal O(-2E_{\rm exc}),
\]
whose degrees on the strict and exceptional components are $1$ and $2$.

The two irreducible components of the special fibre are
\begin{align}
 Y_{\rm in}:&\quad
 y^2+vxy+(v^3+1)y=x^3,
 \label{eq:Finner2}\\
 Y_{\rm out}:&\quad
 y^2+R^2xy+(R^3+1)y=x^3+Rx^2.
 \label{eq:Fouter2}
\end{align}
Their $(c_4,\Delta)$ pairs on this chart are
\[
 \bigl(v^4,(v^3+1)^3\bigr),\qquad
 \bigl(R^8,(R^3+1)^2\bigr).
\]
At $v=R=0$ they meet along the smooth elliptic curve
\[
 E_0:\qquad y^2+y=x^3.
\]
The discriminant of \eqref{eq:Fnode2} is a unit there.  Thus the
Weierstrass model is smooth over the nodal base near $E_0$, and the
two components meet with an ordinary normal crossing along this curve.

The horizontal bad divisors are $r=0$, $w=0$, $v^3+3=0$, and
$R^3+3=0$, with discriminant orders $3,18,3,2$, respectively.
Their closures are disjoint after the base blowup.  The cubic divisors
are \'etale at $2$, and $c_4$ is a unit on every bad divisor.
We resolve only the horizontal singularities. At each stage
we blow up the reduced closure of the singular points of the
current generic surface over the valuation ring. These centres
are disjoint from $E_0$, where the model is already strictly
semistable.

To justify the local equations, complete the base at a closed
point of one of the horizontal divisors and let $t$ be a local
equation of that divisor. Enlarge the unramified extension so
that the nodes and their tangent directions split. The affine
Weierstrass equation has a critical point lifting the node.
Indeed, the Jacobian of its two partial derivatives has determinant
$-a_1^2$ in the residue field, a unit since $c_4\equiv a_1^4$
there. Hensel's lemma applies. Translating this critical point to
the origin makes $a_3=a_4=0$. In the translated coordinates,
\[
 y^2+a_1xy-x^2(a_2+x)=a_6,\qquad
 \Delta=-a_6(b_2^3+432a_6),\qquad b_2=a_1^2+4a_2.
\]
Here $a_6$ vanishes at the closed point and $b_2$ is a unit.
Thus $a_6=t^n u$ for a unit $u$, with $n=2,3$ or $18$.
The two distinct roots of $U^2+a_1U-(a_2+x)$ in the residue
field at $x=0$ lift to power series $U_1,U_2$ in $x$ over
the completed base. The factors $y-xU_1,y-xU_2$ give formal
coordinates since $U_1-U_2$ is a unit. Absorbing $u$ in one
coordinate gives $\xi\eta=t^n$.

For $n\ge2$ the horizontal centre has ideal $(\xi,\eta,t)$.
In the $\xi$-chart the equation becomes
$\eta_1=\xi^{n-2}t_1^n$, which is smooth over the valuation
ring, and likewise in the $\eta$-chart. In the $t$-chart it
becomes $\xi_1\eta_1=t^{n-2}$. Repetition ends with exponent
zero or one. These computations show that the intrinsic centres
above are disjoint horizontal sections at each stage and every
exceptional divisor dominates the valuation ring. The resulting
proper regular model is strictly semistable, with the two
resolved components meeting along $E_0$ and no triple intersections.

The inner component is a rational elliptic surface with four fibres of
type $I_3$, hence
\[
 b_2(Y_{\rm in})=10,
 \qquad H^1(Y_{\rm in})=H^3(Y_{\rm in})=0.
\]
The outer component is an elliptic K3 surface with fibres
$3I_2+I_{18}$, so
\[
 b_2(Y_{\rm out})=22,
 \qquad H^1(Y_{\rm out})=H^3(Y_{\rm out})=0.
\]

For the Rapoport--Zink weight spectral sequence
\cite[Satz 2.10]{RZ}, the terms contributing to $H^2$ are
\[
 E_1^{-1,3}=H^1(E_0)(-1),\qquad
 E_1^{0,2}=H^2(Y_{\rm in})\oplus H^2(Y_{\rm out}),
 \qquad
 E_1^{1,1}=H^1(E_0),
\]
together with the middle-row maps
\[
 H^0(E_0)(-1)
 \xrightarrow{\gamma}
 H^2(Y_{\rm in})\oplus H^2(Y_{\rm out})
 \xrightarrow{\rho}
 H^2(E_0).
\]
The first map sends the generator to the difference of the two fibre
classes and has rank one.  The second is the difference of the two
restriction maps and is surjective, since a section of either elliptic
surface meets $E_0$ in degree one.  Hence
\[
 \dim E_2^{0,2}=10+22-1-1=30,
\]
while
\[
 E_2^{-1,3}=H^1(E_0)(-1),
 \qquad
 E_2^{1,1}=H^1(E_0).
\]

Over the finite residue field, $E_1^{i,j}$ and hence $E_2^{i,j}$ are
pure of weight $j$.  Every higher differential joins terms of different
weights, so the spectral sequence degenerates at $E_2$.  On the first page monodromy is the identity between the two
copies of $H^1(E_0)$ up to twist.  Since both survive intact, we get
\[
 N:E_2^{-1,3}
   \xrightarrow{\sim}
   E_2^{1,1}(-1).
\]
Since $H^1(E_0)$ has dimension two,
\[
 N^2=0,\qquad \rank N=2.
\]

Strict semistability implies that inertia is tame and unipotent, so the
Swan conductor is zero.  The characteristic-zero N\'eron--Severi
representation has finite image, and a finite unipotent action is
trivial.  Thus the monodromy lies entirely on the four-dimensional
primitive part, whose conductor exponent is therefore $2$.

The projectors $e_\pm$ split the primitive representation.  Its two summands differ by $\chi_{-3}$, which is
unramified at $2$.  Their conductor exponents are therefore equal
and add to $2$, so each is $1$.

\subsection{The wild conductor at \texorpdfstring{$3$}{3}}\label{sup:F3}

At the auxiliary prime $5$ take either of the summands cut out
by $e_\pm$ in $R_{24,5}\otimes\Q_5(\alpha)$. By
\eqref{eq:Funspecified} this realizes a modular representation
$\rho_g$ or $\rho_{g'}$. Choose a stable lattice over the integers
of $\Q_5(\alpha)$, whose residue field is $\F_{25}$.

The determinant is trivial on wild inertia at $3$ since
$\chi_{-3}$ is tame there and the $5$-adic cyclotomic character is
unramified.  The image of wild inertia is pro-$3$ and reduction on
a stable lattice has pro-$5$ kernel.  Thus the wild image embeds in
\[
 \SL_2(\F_{25}),
 \qquad
 |\SL_2(\F_{25})|
 =25(25^2-1)=15600.
\]
Since $3$ divides this order only once, the wild image is either trivial
or cyclic of order three.

If the wild image is trivial, the conductor exponent is at most two.
Otherwise its two eigencharacters are distinct.  The monodromy operator
commutes with wild inertia and is nilpotent, so it vanishes on each
eigenline.  The Weil group either preserves both lines or exchanges
them.  Accordingly, its representation is a sum of two characters or
is induced from a character of a quadratic extension $L/\Q_3$.

Write $L=\Q_3$ in the split case and retain the quadratic field $L$
in the induced case.  Since $L/\Q_3$ is at most tamely ramified,
its wild inertia agrees with that of $\Q_3$.  By local reciprocity
the characters on $W_L$ thus have order dividing three on principal
units.  Put $U_L^j=1+\mathfrak p_L^j$, and normalize $v_L$
by $v_L(\mathfrak p_L)=1$, so that $v_L(3)=e_L\in\{1,2\}$.
For $j>e_L/2$, logarithm and exponential give inverse isomorphisms
\[
 \log:U_L^j\xrightarrow{\sim}\mathfrak p_L^j.
\]
Indeed, all higher terms of either series have valuation strictly
larger than that of the leading term at this depth.  The formal
composition identities then apply.  Cubing corresponds to multiplication
by $3$, and therefore
\[
 (U_L^1)^3=U_L^2\quad(e_L=1),\qquad
 (U_L^2)^3=U_L^4\quad(e_L=2).
\]
These characters are trivial on cubes of principal units.  Local reciprocity
therefore gives conductor at most $2$ in the unramified case and at
most $4$ in the ramified quadratic case.  For the induced case, the
conductor induction formula is \cite[Ch.~VI]{Serre}
\[
 a_{\Q_3}(\Ind_{W_L}^{W_{\Q_3}}\theta)
 =
 v_3(\mathfrak d_{L/\Q_3})
 +f(L/\Q_3)a_L(\theta).
\]
A ramified quadratic extension of $\Q_3$ is tame and has discriminant
exponent one.  Thus the conductor exponents in the split, unramified
quadratic, and ramified quadratic cases are at most
\[
 4,\qquad4,\qquad5,
\]
respectively.

By local--global compatibility \cite[Theorem~(A)]{Carayol}, the
bound at $3$, the calculation at $2$ and good reduction elsewhere
give $N_g=2\cdot3^b$ with $b\le5$.

\subsection{Hecke bounds and the signs of the coefficients}
\label{app:Fmanin}

We describe the calculation for an odd quadratic character $\chi$
modulo $N$ so that it applies also to the newform in Case E.  Use
weight-three Manin symbols $[P,(u,v)]$ with $P=X,Y$ and
$\gcd(u,v,N)=1$.  Choose one representative of each class in
$\mathbf P^1(\Z/N\Z)$ and impose
\[
 [P,(au,av)]=\chi(a)[P,(u,v)]
 \qquad(a\in(\Z/N\Z)^\times).
\]
For $A=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$ put
\[
 [P,(u,v)]\mid A
   =[P(aX+bY,cX+dY),(au+cv,bu+dv)].
\]
A term with nonprimitive resulting pair is zero.  Impose the
relations $1+S$, $1+R_0+R_0^2$, and $1-I$, where
\[
 S=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 R_0=\begin{pmatrix}0&-1\\1&-1\end{pmatrix},\qquad
 I=\begin{pmatrix}-1&0\\0&1\end{pmatrix}.
\]
The action of $I$ is the negative of the star involution in
\cite[(8.5.8)]{Stein}. We take the sign fixed by $I$.
The $S$- and $I$-relations identify generators up to
sign.  We eliminate these relations over $\Z[1/2]$, setting a generator
to zero if it is identified with its negative.

For a prime $l$ use the Heilbronn--Merel sum
\[
 \mathcal H_l=
 \left\{
 \begin{pmatrix}a&b\\c&d\end{pmatrix}\in M_2(\Z):
 ad-bc=l,\ a>b\geq0,\ d>c\geq0
 \right\}.
\]
The action on symbols is
\[
 [P,(u,v)]\longmapsto
 \sum_{A\in\mathcal H_l}[P,(u,v)]\mid A .
\]
This gives $T_l$ for $l\nmid N$ and $U_l$ for $l\mid N$ with
the convention on nonprimitive pairs above
\cite[Theorem~2]{Merel}, \cite[\S8.3.2]{Stein}.
For instance, $\mathcal H_7$ has $25$ elements.  For each of the
eight index-seven column lattices the matrices with that lattice
satisfy $\sum_A([A\infty]-[A0])=[\infty]-[0]$.

Write the three-term relations as rows in the retained generators
and append the rows $(T_l-c_l)e_j$ for each prescribed eigenvalue
and each retained generator $e_j$.  The right kernel consists of
linear functionals on the symbol space satisfying the specified
Hecke equations. Integration gives a Hecke-equivariant map
from the corresponding space of cusp forms to this kernel.
To see injectivity, restrict first to cuspidal symbols. Over
$\C$ their dual is the direct sum of the holomorphic and
antiholomorphic contributions under the integration pairing
\cite[Theorems~8.21 and~8.23]{Stein}. Since the character is
real, $I$ interchanges these two summands. Projection onto
either sign is therefore injective on the holomorphic summand.
It follows that the nullity for the chosen sign of the full
symbol space bounds the dimension of the cuspidal eigenspace,
even if boundary classes survive. Reduction at a prime where
the matrix is integral can only increase the nullity.

\paragraph{The level.}
In Case F take $\chi=\chi_{-3}$ and the single equation $T_7=-7$.
For the resulting integer matrices $A_N$ we obtain
\[
\begin{array}{c|rrrrr}
N&\text{initial}&\text{retained}&\text{rows}
 &\rank_{\F_{1009}}A_N&\text{bound}\\ \hline
162&648&162&810&162&0\\
243&648&162&810&162&0\\
486&1944&486&2430&484&2
\end{array}
\]
The verification files contain the integer matrices, projective
representatives and row and column selections for minors of the
displayed ranks.  In the recorded ordering, the minor determinants
are $116$, $702$ and $206$ modulo $1009$, respectively.

\paragraph{The Fourier coefficients.}
The point count at $7$ and the conductor bounds place two distinct
newforms $g,\overline g$ in the last eigenspace.  Hence the rational
right kernel of $A_{486}$ has dimension two.  Its intersection with
$\Z_{1009}^{486}$ after scalar extension to $\Q_{1009}$ is a
saturated lattice.  Its reduction is the entire right kernel modulo
$1009$, since that kernel too has dimension two.

On this reduced kernel the same matrix rule gives
\[
 U_2^2=-2,\qquad U_3=0,\qquad
 T_5=-3U_2,\qquad T_{11}=3U_2,\qquad T_{13}=5.
\]
For a direct check, let $W$ have as columns a basis of the right
kernel and let $M_l$ have as rows the images of the retained
generators under the Heilbronn--Merel sum.  The identities amount to
$M_2^2W=-2W$, $M_3W=0$, $M_5W=-3M_2W$, $M_{11}W=3M_2W$ and
$M_{13}W=5W$, all modulo $1009$.

We explain why these calculations fix the signs in characteristic
zero.  Since $a_2(g)=\pm\alpha$ and $\overline g=g\otimes\chi_{-3}$,
the ratios $d_l=a_l(g)/a_2(g)$ for $l=5,11$ are rational integers.
Indeed $a_l(g)$ is an algebraic integer of trace zero in
$\Q(\sqrt{-2})$, and hence is in $\alpha\Z$.  Both eigenforms have
the same $d_l$, so $T_l=d_l U_2$ on the characteristic-zero kernel.
Reducing on the lattice and using invertibility of $U_2$ gives
$d_5\equiv-3$ and $d_{11}\equiv3$ modulo $1009$.  The bounds
$|d_l|\le 2l/\sqrt2$ force equality with these representatives.
Similarly $a_{13}(g)$ is a rational integer of absolute value at
most $26$, hence equals $5$.  Finally $a_3(g)=0$ by the local
newform relation since $3^2\mid486$ and $\chi_{-3}$ factors
modulo $486/3$.  Multiplicativity and the $U_2$ eigenvalue now give
all coefficients through degree $13$.

\clearpage
\section{A direct proof of the congruences modulo \texorpdfstring{$p$}{p}}
\label{app:direct}

Once we know the Galois representations of the covers in C, E and F,
we can prove the congruences modulo $p$ without the integral comparison
of \S\ref{sec:kummer-comparison}. The key observation is that a cubic
character sum which computes a Frobenius trace also extracts a single
coefficient of the Hasse polynomial. The two nontrivial characters
give the two indices in \eqref{eq:second-main}.

\subsection{The two character sums}

Fix $p>3$ with $p\equiv1\pmod3$, a prime $\mathfrak p\mid p$ of
$K$, and put $m=(p-1)/3$, $e=(p-1)/2$. For $x\in\F_p^\times$, let
$\chi_{\mathfrak p}(x)\in\mu_3$ reduce to $x^m$ at $\mathfrak p$.
The coordinates and normalized periods are as follows.
\[
\begin{array}{c|ccc}
 X&C&E&F\\ \hline
 t&t_C&(T+1)/8&-t_F\\
 G_X(t)&F_C(t)&F_E(t)&F_F(-t)
\end{array}
\]
Since $m$ is even, $[t^{jm}]G_X=u_X(jm)$ in all three cases.

Let $a_X(x)$ be the trace on the fibre at $t=x$ of the elliptic
family before the cubic base change. At a multiplicative fibre we
take the trace on the inertia invariants, namely $1$ in the split case
and $-1$ otherwise. Write $L_{X,j}$ for the trace of arithmetic
Frobenius at $\mathfrak p$ on the dual of the cohomological
$(3-j)$-eigenspace of the cover $s^3=t$. As in \eqref{eq:Edecktrace},
\begin{equation}\label{eq:direct-sum}
 L_{X,j}=-\sum_{x\in\F_p^\times}
          \chi_{\mathfrak p}(x)^{3-j}a_X(x),\qquad j=1,2.
\end{equation}
Indeed, over $x\ne0,\infty$ the $p$th power map sends $s$ to
$\chi_{\mathfrak p}(x)s$. The two branch fibres contribute only
to the invariant part, and the minus sign comes from degree one
in the trace formula for parabolic cohomology. For the corresponding
formula on the modular local system see \cite[Proposition~5.6(3)]{KSl}.

Put $w_C=w_F=1$ and $w_E=\chi_{-4}(p)$. We shall
exhibit polynomials $P_X\in\F_p[t]$ of degree at most $p-1$ satisfying
\begin{equation}\label{eq:direct-period}
 P_X(t)\equiv G_X(t)\pmod{t^p},\qquad
 a_X(x)\equiv w_X P_X(x)\pmod p.
\end{equation}
For $0\le n\le p-1$, the sum of $x^{(3-j)m+n}$ over
$\F_p^\times$ vanishes in $\F_p$ for $n\ne jm$ and equals $-1$ for $n=jm$.
Reducing \eqref{eq:direct-sum} therefore gives
\begin{equation}\label{eq:direct-indices}
 w_X L_{X,j}\equiv[t^{jm}]P_X\equiv u_X(jm)\pmod{\mathfrak p}.
\end{equation}
By \S\ref{sec:Ccongruence}, Theorem~\ref{thm:Ecomparison} and
\eqref{eq:Fdeck-system}, respectively, the traces are
\[
 L_{C,j}=\kappa_3^j a_p(h_C),\qquad
 L_{E,j}=\theta_d\chi_{-4}(p)^{j-1}\kappa_2^j c_p,\qquad
 L_{F,j}=\kappa_3^j a_p(h_F),
\]
where the characters are evaluated at $\Fr_{\mathfrak p}$. Since
$\kappa_a\equiv a^m\pmod{\mathfrak p}$ for $a=2,3$, taking $j=1$
gives the formulas in C and F and the character expression
\eqref{eq:Echaracterformula} in E. Taking $j=2$ gives the corresponding
second-index congruences in \eqref{eq:second-main}.

\subsection{The Tate curve in C and F}

In \eqref{eq:Cglobal} put $v=3t$, and in \eqref{eq:Fglobal} put
$D_k=9+72t$. Complete the square in each equation to obtain
$W^2=f_X(x,t)$ with invariant differential $\omega_X=dx/W$.
Set
\[
 P_X(t)=[x^{p-1}]f_X(x,t)^e.
\]
The coefficient of $x^{3-i}$ in $f_X$ has degree at most $2i$ in
$t$. Hence $\deg P_X\le2(3e-(p-1))=p-1$. The sum
$-\sum_{x\in\F_p} f_X(x,t)^e$ equals $P_X(t)$ in $\F_p$,
since $3e<2(p-1)$. Counting points gives the trace assertion in
\eqref{eq:direct-period}, also at a node, where the count depends
on whether the two tangent directions are rational.

It remains to identify the polynomial with the truncated period.
Over a perfect field of characteristic $p$, the Cartier operator gives
\[
 \mathcal C(\omega_X)
 =\frac{1}{W}\mathcal C\bigl(f_X(x,t)^e\,dx\bigr)
 =P_X(t)^{1/p}\omega_X.
\]
Thus $P_X$ is the Hasse invariant for $\omega_X$. Replacing $\omega_X$
by $u\omega_X$ multiplies this invariant by $u^{1-p}$.

At the cusp $t=t(q)=q+O(q^2)$ put $\Phi_X=G_X(t(q))$.
Proposition~\ref{prop:CFnormalization} identifies the curve with
differential $2\sqrt{-3}\,\omega_X$ with the Tate curve with
differential $\Phi_X\,dz/z$. The identities of invariants hold
over $\F_p((q))$ since $p>3$ and all the changes of scale are units.
We may compute Cartier over the perfect closure. As
$2\sqrt{-3}\in\F_p^\times$ and $\mathcal C(dz/z)=dz/z$, we obtain
\[
 P_X(t(q))=\Phi_X^{1-p}\equiv\Phi_X\pmod{q^p}.
\]
Here $\Phi_X^p=1+O(q^p)$. Inverting $t(q)$ proves
\eqref{eq:direct-period}.

\subsection{The Legendre family in E}

Put $\lambda=1-T^2=16t(1-4t)$ and
\[
 P_E(t)=\sum_{k=0}^e\binom ek^2\lambda^k.
\]
Its degree is at most $2e=p-1$. In \eqref{eq:Ehypergeom} the
coefficients $(1/2)_k/k!$ reduce to $(-1)^k\binom ek$ for
$0\le k\le e$ and vanish modulo $p$ for $e<k<p$. Since $\lambda$
has order one at $t=0$, this proves the first assertion of
\eqref{eq:direct-period}.

The $2$-isogeny of \S\ref{sec:Eextraction} preserves the traces
of the smooth fibres. On its Legendre target the same point count
as above gives
\[
 [x^{p-1}]\bigl(x(x-1)(x-\lambda)\bigr)^e
 =(-1)^e P_E(t)=\chi_{-4}(p)P_E(t).
\]
At $T=0,1,-1$ the traces read off from the tangents in
\eqref{eq:Ecompleted} are $1,\chi_{-4}(p),\chi_{-4}(p)$.
At $\lambda=1$ the sum defining $P_E$ is
$\binom{2e}e\equiv(-1)^e\pmod p$, and at $\lambda=0$ it is $1$.
This proves the trace assertion at the three singular parameters
as well, completing the proof of \eqref{eq:direct-period}.

\begin{remark}
In F the relation between the two coefficients can also be seen
directly on the surface $S_{24}$. Write $P_{24}(v)$ for the Hasse
polynomial obtained with $D=9+24v$, so $P_F(t)=P_{24}(3t)$.
In the basis $\Omega_0,\Omega_1$ of \eqref{eq:Fmatrix}, the Cartier
operator is diagonal with entries
$[v^m]P_{24}$ and $[v^{2m}]P_{24}$. Indeed, substituting $v=r^3$
in the two-variable Cartier formula selects the coefficients of
$r^{p-1}$ and $r^{2p-2}$, while those of $r^{p-2}$ and $r^{2p-1}$
vanish. Cartier commutes with the pullbacks defining $C_F=JB/3$
by functoriality on differentials \cite[Theorem~7.2]{KatzCartier}.
The matrix in \eqref{eq:Fmatrix} therefore forces the two entries
to agree. Rescaling gives $u_F(2m)\equiv3^m u_F(m)\pmod p$.
\end{remark}

\bigskip
\begin{flushleft}
\small
\textsc{Department of Mathematics, Faculty of Science, University of Zagreb}\\
Bijeni\v{c}ka cesta 30, 10000 Zagreb, Croatia\\
\href{mailto:matija.kazalicki@math.hr}{\texttt{matija.kazalicki@math.hr}}
\end{flushleft}
\end{document}